\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amssymb,amsmath,mathtools,amsthm,microtype}
\usepackage{graphicx,booktabs,xcolor}
\definecolor{linkblue}{RGB}{17,82,139}
\usepackage[colorlinks,allcolors=linkblue,bookmarksnumbered,bookmarksdepth=2,hypertexnames=false]{hyperref}
\usepackage[figure]{hypcap}
\hypersetup{pdfauthor={Haibo Lu},pdftitle={Sharp Bloch stability boundaries for periodic spatial canards}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ep}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pa}{\partial}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm I}

\newcommand{\vol}{\mathcal V}
\newcommand{\mcL}{\mathcal L}
\newcommand{\mcA}{\mathcal A}
\newcommand{\mcB}{\mathcal B}

\newcommand{\mcH}{\mathcal H}

\newcommand{\wt}{\widetilde}
\newcommand{\uf}{u_{\rm f}}
\newcommand{\nuF}{\nu_{\rm F}}
\newcommand{\nuE}{\nu_{\rm E}}
\newcommand{\nuP}{\nu_{\pi}}
\newcommand{\lF}{\ell_{\rm F}}
\newcommand{\lE}{\ell_{\rm E}}
\newcommand{\lP}{\ell_{\pi}}
\newcommand{\Dph}{D_{\rm ph}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\step}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}
\newcommand{\Ol}{O_{\log}}
\newcommand{\rh}{\rho_*}
\newcommand{\DF}{\mathscr D}
\newcommand{\U}{\mathcal U}
\newcommand{\Sc}{\mathcal S}
\newcommand{\eqs}[2]{\eqref{#1}--\eqref{#2}}

\title{Sharp Bloch stability boundaries for periodic spatial canards}
\author{Haibo Lu\\[2pt]\small Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
When does a spike train lose stability? For the Brusselator with
diffusivities $\ep^2$ and $1$, fix $A>0$ and take $B$ in a compact
subinterval of $(1,1.2]$.
We construct a local branch of single-spike spatial canards through
its maximum wavelength $L_{\rm F}$ and count temporal eigenvalues in
$\re\lambda\ge0$ at every Bloch angle.
As wavelength increases, phase diffusion vanishes at $L_{\rm E}$,
where $L_{\rm F}-L_{\rm E}\asymp\ep^{4/3}/|\log\ep|$.
The gap to the antiperiodic threshold,
$\Delta L=L_\pi-L_{\rm E}>0$, is exponentially small.
We compute both gaps with vanishing relative errors as $\ep\to0$.
The fastest growing angle first reaches $\pi$ at
$L_{\rm E}+(2+o(1))\Delta L$.
At phase loss, small localized perturbations have a nonlinear
displacement profile. For fixed small $\ep$, their $O(t^{-1/4})$
decay is sharp for nonzero effective mass.
The results persist under small independent changes to both
reactions near the folded saddle.
\end{abstract}

\section{Introduction}

The largest wavelength of a stationary pattern need not be the
largest wavelength observed in a stable train of pulses. In the
Brusselator, Jencks, Doelman, Kaper and Vo \cite[Section 11.3]{JDKV}
ask for a stability theory for single-pulse periodic spatial canards.
They suggest that the sideband and period-doubling boundaries
may lie close together \cite[Section 10, after Figure 26]{JDKV}.
Such a pattern follows a saddle slow manifold on long parts of each
spatial orbit and passes near a fold where the fast rates vanish
\cite{VDK,JDKV}. Its stability in time depends on perturbations
which may shift neighbouring pulses by different amounts.

We consider the system on the line
\begin{equation}\label{eq:pde}
 \begin{aligned}
 u_t&=\ep^2 u_{xx}+ f(u,v),& f&=A-bu+u^2v+\psi(u,v),\\
 v_t&=v_{xx}+g_{\rm r}(u,v),&
 g_{\rm r}&=Bu-u^2v+\widetilde\psi(u,v),\qquad b=1+B .
 \end{aligned}
\end{equation}
The Brusselator corresponds to $\psi=\widetilde\psi=0$. We also
allow small smooth changes in both reactions supported away from
the homogeneous state and the coordinate axes. Take $A>0$,
$1<B\le1.2$ fixed and $\ep\downarrow0$. Our family has
one spike of height comparable to $\ep^{-1}$ per physical period
$L$ and a second, bounded maximum midway between spikes.
As $L$ increases from the stable side, three different wavelengths
occur in the following order.

\begin{itemize}
\item At $L_{\rm E}$ the coefficient of phase diffusion vanishes.
Perturbations that vary slowly from cell to cell grow just beyond it.
\item At $L_\pi$ a perturbation that changes sign over one period
becomes neutral. Every intermediate phase shift already gives growth.
\item At $L_{\rm F}$ the stationary family turns. A second
periodic perturbation becomes neutral alongside translation.
\end{itemize}
In Theorem~\ref{thm:angles} we prove
\[
 L_{\rm F}-L_{\rm E}\sim C_1\frac{\ep^{4/3}}{|\log\ep|},\qquad
 \Delta L=L_\pi-L_{\rm E}\sim C_2\ep^{4/3}\exp(-2\Sc/\ep)
\]
with action $\Sc$ given by \eqref{eq:actions}. The constants
$C_1,C_2$ follow by doubling the half-period gaps
\eqs{eq:alg}{eq:exp} and using $N=\tfrac23|\log\ep|$.
On the incoming branch let
$r=(L-L_{\rm E})/\Delta L$. The two fastest growing angles
merge at $\pi$ when $r=r_{\rm m}=2+o(1)$. For $0<r\le r_{\rm m}$,
\eqref{eq:deficit} gives a relative estimate of the growth
deficit centred at the true maximizer. On a circle of $n\ge2$
cells the fastest mode switches successively to the next larger
absolute Bloch angle, at the locations in \eqref{eq:grid}.

After the turn the phase coefficient is again positive, although
there is an unstable periodic eigenfunction. For each wave in
the midpoint window \eqref{eq:pin} about the turn we determine
the temporal spectrum with nonnegative real part at every angle,
including multiplicities at zero.

\subsection{The two spatial scales in one cell}

For the unperturbed system the homogeneous state is $(A,B/A)$.
The determinant of its temporal Fourier matrix at physical wavenumber
$k=2\pi/L$ is $A^2+(1-B+\ep^2A^2)k^2+\ep^2 k^4$ and its trace is
$B-1-A^2-(1+\ep^2)k^2$. Hence for fixed $A$ and small $\ep$
the Turing threshold is $B_T=(1+\ep A)^2$, $k_T=\sqrt{A/\ep}$.
The small-amplitude diffusive stability analysis in
\cite[Theorems 1.2 and 1.3]{SZJV} concerns supercritical onset
at fixed diffusivities. Here $L$ has a positive limit and the
period in the fast variable $x/\ep$ diverges.

In Figure~\ref{fig:cell}, $x$ measures distance from the spike
and $s=L/2-x$ measures distance from the midpoint. We use $s$
as the half-cell coordinate in the construction below.
Panel (a) compares $\ep u$ with the limiting spike $P_0$ in
$x/\ep$. The unscaled peak is about $66.78$.
The slow arc in (b) reaches the midpoint near $(0.92395,1.21033)$
(square in (c)), just beyond the kinetic fold
$(2/b,m)$ with $m=b^2/4$ (open circle).
Even this small overshoot in $v$ precludes following a real root
of $f=0$ up to the midpoint. The branch construction resolves
the overshoot on a spatial scale $\ep^{2/3}$ and the spike on
the shorter scale $\ep$.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/folded-profile.pdf}
\caption{Computed half-cell for $A=1$, $B=1.2$, $\ep=0.01$ and $L=6$.}
\label{fig:cell}
\end{figure}

The spatial theory of Jencks, Kaper and Vo
\cite[Theorems 1.1 and 1.2]{JKV} gives existence results at the
reversible folded saddle and in the singular Turing transition.
Gai, Villar-Sep\'ulveda, Champneys and Ward \cite[Section 3]{GVCW}
derive the limiting Brusselator spike and its even eigenproblem,
including the intercept correction in matching to the slow orbit.
The midpoint equation and its scalar minimum occur in the
analysis of replicating mesas \cite[(2.26), Theorem 2]{KWW}.
We need the response of
\emph{both} ends of the half-cell, with their relative normalization
at the same temporal growth rate.

\subsection{Temporal modes and spatial transmission}

For a stationary wave $\U=(u,v)$ and an angle $-\pi\le\theta\le\pi$,
the Bloch operator is
\begin{equation}\label{eq:operator}
 \mcL_\theta=\diag(\ep^2,1)(\pa_x+\ii\theta/L)^2+
                 D(f,g_{\rm r})(\U)
 \quad\text{on } L^2_{\rm per}(0,L;\C^2),\qquad
 \mathop{\rm dom}\mcL_\theta=H^2_{\rm per}.
\end{equation}
The spectral parameter $\lambda$ in this paper is the exponent
in $\e^{\lambda t}$. Equivalently we use the unshifted derivative
and impose the multiplier $\e^{\ii\theta}$ on the eigenfunction
and its first derivative. Translation gives $\mcL_0\U'=0$.
The spectrum on $L^2(\R;\C^2)$ is the union of the fiber spectra.
Indeed Fourier transformation in the cell index followed by removal
of the phase gives the direct integral. Off the union the fiber
inverses are uniformly bounded by continuity on the compact angle
interval. Conversely, cutting off a Bloch eigenfunction over
increasingly many cells gives approximate eigenfunctions on the
line. Each fiber has compact resolvent by ellipticity.

For singular periodic pulses the factorization in
\cite[Theorems 3.10 and 3.11]{dRDR} uses normal hyperbolicity.
Hypothesis (S2) there requires a positive definite Hermitian
part of the fast restoring matrix along the slow arc.
For a simple fast zero,
de Rijk \cite[Theorem 3.14]{dR18} calculates the critical curve
away from exceptional angles where the slow Evans function
vanishes at zero. For one fast and one slow component,
\cite[Proposition 4.6 and Figure 8]{dR18} gives a sideband or
spatial period-doubling alternative under (D3). In the notation
of that paper, $a$ crosses zero transversely, $bw>0$ and the
slow Evans function has no nonzero roots in $\re\lambda\ge0$
for any multiplier of modulus one.

Here the fast restoring coefficient vanishes linearly with
distance $s$ from the midpoint. The slow variation $J$ with
$J(0)=0$, $J'(0)=1$ is regular. For the variation $T$ with
$T(0)=1$, $T'(s)$ diverges logarithmically as $s\downarrow0$
by \eqref{eq:T}. Matching this derivative in \eqref{eq:tracearc} accounts
for the logarithm in $L_{\rm F}-L_{\rm E}$. We retain a mode
localized at the midpoint along with translation of the spike.

For these two modes the characteristic determinant is quadratic
in $\sin^2(\theta/2)$ by reflection. Translation removes its
constant term at $\lambda=0$. With the normalization in
\eqs{eq:pal}{eq:C} and \eqref{eq:hat}, the positive quadratic coefficient
in \eqref{eq:AB} measures transmission across the slow arcs.
Its size follows from \eqref{eq:transmit} and determines the
exponentially small gap $\Delta L$. We match growing solutions to the
decaying eigenfunction at the midpoint. An energy estimate and a
verified half-line spectral bound exclude all other instabilities.

At $L_{\rm E}$ the translation band begins with a negative fourth
power of $\theta$. For the real Ginzburg--Landau equation,
Guillod et al.\ \cite[Theorem 1.1]{GSWZ} prove $O(t^{-1/4})$
decay for small Fourier data. Their formal derivation and
profile analysis \cite[Section 2 and Appendix A]{GSWZ} include
the marginal derivative of the squared phase gradient.
For \eqref{eq:pde} we derive the physical coefficients and prove
convergence to a nonlinear self-similar displacement for small
localized data, with sharp decay for nonzero effective mass
(Theorem~\ref{thm:critical}).
Equation~\eqref{eq:alpha} relates the ratio of the fourth-order
and nonlinear coefficients to the slope of the neutral wavelength
as a function of $\sin^2(\theta/2)$ at zero.
On the unstable side we ask how soon such
data can move the solution a fixed small distance from all
translates. At the merger of the two fastest angles the
coefficient of the second logarithm in the departure time
changes from $1/2$ to $1/4$ in units of the inverse growth rate
(Theorem~\ref{thm:departure}).

\paragraph{Organization.}
Section~\ref{sec:main} states the results. We solve the midpoint
and spike problems in Sections~\ref{sec:fold} and \ref{sec:spike}
and join them in Section~\ref{sec:waves}. Section~\ref{sec:local}
localizes possible growth near $\lambda=0$. We derive the
two-mode determinant in Section~\ref{sec:disp} and use it in
Section~\ref{sec:angles} to count eigenvalues and locate the
maximizer. Sections~\ref{sec:evolution} and \ref{sec:comparison}
treat nonlinear evolution and numerical comparisons. The appendices
give the midpoint correction, the transmission coefficient and
the interval proof at the spike.

\paragraph{Conventions and notation.}
Uniform estimates use $B$ in compact subintervals of $(1,1.2]$.
We write $h=\ep^{2/3}$, $N=\log(1/h)$ and $\Ol(r)$ for a quantity
bounded by $C_0(1+N)^p|r|$ with fixed $C_0,p$.
Constants in estimates may change. We use $\ell=L/2$ and
$\omega=\sin^2(\theta/2)$. A co-periodic perturbation has
$\theta=0$, an antiperiodic one $\theta=\pi$. Multiplicities
are algebraic unless otherwise specified.

\section{The family and its stability boundaries}\label{sec:main}

The activator value halfway between spikes selects a wave even
where the period ceases to be a coordinate. We describe that
selection first, then specify the data that enter the temporal
growth rates. They involve a slow orbit and two boundary value
problems on the half-line.

\subsection{The slow orbit and the midpoint value}

Let the two perturbations in \eqref{eq:pde} be independent smooth
real functions, sufficiently small in $C^6$, supported in a fixed
compact part of the open positive quadrant disjoint from the
homogeneous state $(A,B/A)$. The required smallness may depend
on the support and on the compact parameter range. Put
\[
     \DF=-f-g_{\rm r},\qquad w=v+\ep^2u .
\]
Thus $w''=\DF(u,v)$ on a stationary wave. Let $(\uf,m)$ be the
fold $f=f_u=0$ near $(2A/b,b^2/(4A))$ and $H_-(v)$ the root of
$f=0$ with $f_u<0$ continuing from $u=A/b$ at $v=0$. Evaluate
the derivatives and function values in \eqref{eq:constants} at the fold.
\begin{equation}\label{eq:constants}
 \begin{gathered}
 M=f_{uu}/2,\quad C=f_v,\quad d=-\DF,\quad \rh=\DF_u,\qquad
 \sigma=\sqrt{Cd/(2M)},\quad \kappa=\frac{C}{2M\sigma}.
 \end{gathered}
\end{equation}
All are positive. Indeed in the Brusselator $M=m$, $C=\uf^2$,
$d=A-\uf>0$, $\rh=1$, and the fold and regular graph persist
by the implicit function theorem. On $0\le v<m$ we have
$H_-'(v)>0$ and $-\DF(H_-(v),v)$ is bounded below by a
positive constant.

Use physical distance $s$ from the midpoint and set
\begin{equation}\label{eq:slow}
 w_0''=\DF(U,w_0),\quad U=H_-(w_0),\quad
 w_0(0)=m,\quad w_0'(0)=0,\quad w_0(\ell_0)=0 .
\end{equation}
The decreasing arc is unique by the energy integral
\begin{equation}\label{eq:slowintegral}
 -w_0'(s)=\left(-2\int_{w_0(s)}^m\DF(H_-(v),v)\dd v\right)^{1/2},
 \qquad J=-w_0'/d,\quad q=-w_0'(\ell_0),\quad j=q/d .
\end{equation}
Define $a_0=-f_u$, $c_0=f_v$, $R_0=\DF_u$, $V_0=\DF_v$ on this
arc. At its left endpoint $U=\uf-\sigma s+O(s^2)$ and
$a_0=A_1s+O(s^2)$, $A_1=2M\sigma$, by Taylor expansion of $f$.
In particular the integral
\begin{equation}\label{eq:actions}
 \Sc=\int_0^{\ell_0}\sqrt{a_0}\dd s
\end{equation}
is finite and positive.

The following midpoint problem determines the range of activator
values we use. With $\xi=s/h$ solve
\begin{equation}\label{eq:fold}
 -Y''+MY^2=C(t+d\xi^2/2),\quad
 Y(0)=a,\quad Y'(0)=0,\quad Y-\sigma\xi\longrightarrow0 .
\end{equation}
Here $t=t(a)$ is a scalar, distinct from evolution time. Start
with the positive solution at $t=0$, decrease $t$ until the first
zero of the Neumann ground eigenvalue of $-\pa_\xi^2+2MY$ and
continue locally in $a$. At the zero write
\begin{equation}\label{eq:foldnumbers}
 a=a_*,\quad t=t_*,\quad \phi=Y_a(\cdot;a_*),\quad
 I=\int_0^\infty\phi\dd\xi,\quad \tau=t''(a_*).
\end{equation}
Lemma~\ref{lem:fold} gives $a_*,t_*<0$, $I,\tau>0$. At $s=0$ we prescribe
\begin{equation}\label{eq:pin}
       u(0)=\uf-ha,\qquad
       a=a_*+\nu/N,\qquad |\nu|\le K_0,\qquad K_0>I/(\kappa\tau)
\end{equation}
with $K_0$ fixed, larger than the supremum for a uniform family.

At the spike use $y=(\ell-s)/\ep$. For the Brusselator we take
the even spike of Lemma~\ref{lem:core}. For perturbed reactions
we take its \hyperlink{spike.cont}{local continuation in $(b,q)$}
proved after that lemma, with $q$ from \eqref{eq:slowintegral}.
In both cases the spike and its intercept $c(q)$ satisfy
\begin{equation}\label{eq:spike}
 \begin{aligned}
 P_0''&=bP_0-P_0^2W_0+P_0^3,& P_0(+\infty)&=0,\\
 W_0''&=P_0,& W_0(y)&=qy+c(q)+o(1)\quad(y\to+\infty).
 \end{aligned}
\end{equation}
To state the length formula define two finite parts. The function
$T$ solves
\begin{equation}\label{eq:T}
 T''=(R_0c_0/a_0+V_0)T,\qquad
 T(0)=1,\quad T'(s)-\rh\kappa\log s\longrightarrow0 .
\end{equation}
With $Y$ from \eqref{eq:fold}, put
\begin{equation}\label{eq:G}
 G(a)=\lim_{b_1\to\infty}
   \left[-\int_0^{b_1}(Y-\sigma\xi)\dd\xi+\kappa t(a)\log b_1\right].
\end{equation}
The normalization of $T$ follows from the construction at
\eqref{eq:wr}. The tail bounds in Lemma~\ref{lem:fold} give
existence and differentiability of $G$.

\begin{theorem}\label{thm:wave}
For sufficiently small $\ep>0$ there is a smooth family of positive
stationary waves of \eqref{eq:pde} satisfying \eqref{eq:pin} with
zero derivatives at $0,\ell$. They are locally unique in the
construction of Section~\ref{sec:waves}. Even reflection gives
fundamental period $L=2\ell$ with exactly one pulse above a large
fixed activator level. The midpoint is a bounded local maximum
of $u$ with $u(0)>\uf$, $v(0)>m$. On the three spatial scales,
\[
 \begin{aligned}
 ((\uf-u)/h,(m-w)/h^2)&=(Y(\xi;a),t(a)+d\xi^2/2)+o(1),\\
 (u,w)&=(U(s),w_0(s))+o(1),\\
 (\ep u,w/\ep)&=(P_0(y),W_0(y))+o(1).
 \end{aligned}
\]
The limits hold in $C^2$ on bounded inner intervals and in $C^1$
on compact subintervals of $(0,\ell_0)$ in the middle line.
On each such compact interval $(u,\ep u',w,w')$ lies within
$O(\exp(-c_2/\ep))$ of a locally invariant saddle slow manifold
for some $c_2>0$.

As a function of $a$, the half-period satisfies
\begin{align}
 \ell&=\ell_0-\ep c(q)/q+\frac{h^2}d R_N(a)+O(h^{2+1/4}),
       \label{eq:length}\\
 R_N(a)&=\rh G(a)-\left(\rh\kappa N+T(\ell_0)/j\right)t(a),
       \nonumber
\end{align}
with $C^2$ error. In the $\nu$ coordinate, with $\ell_*=\ell(0)$,
\begin{equation}\label{eq:window}
 \ell(\nu)=\ell_*-\frac{h^2\rh}{dN}
   \left(I\nu+\tfrac12\kappa\tau\nu^2+O(N^{-1})\right)
\end{equation}
with $C^2$ error inside the parentheses. There is one critical
point, a nondegenerate maximum at
$\nuF=-I/(\kappa\tau)+O(N^{-1})$.
\end{theorem}

The two arcs abutting the midpoint approach the incoming and
outgoing saddle-sheet separatrices of the reversible folded saddle.
These are the true and faux canard segments in the terminology of
\cite[Sections 4 and 7]{JDKV}. The exponential estimate in
Theorem~\ref{thm:wave} concerns tracking of the perturbed slow
manifold (Section~\ref{sub:matching}). The comparison of $(u,w)$
with the limiting arc $(U,w_0)$ includes algebraic corrections
in \eqs{eq:trialarc}{eq:tracearc}.

\subsection{The temporal thresholds}

For a simple translation eigenvalue, the band with $\lambda(0)=0$
is analytic near zero by the resolvent series on a small circle.
Reflection and conjugation give a real even function of $\theta$.
We use the convention
\begin{equation}\label{eq:phase}
               \lambda(\theta)=-\Dph\theta^2+O_\ep(\theta^4).
\end{equation}
The physical diffusivity is $L^2\Dph$.
We call a wave spectrally stable if all fiber spectra lie in
$\re\lambda\le0$. Diffusive stability requires simple translation,
the remaining co-periodic spectrum strictly to the left, and
$\re\lambda\le-\eta\theta^2$ in every fiber for some $\eta>0$.

We specify the constants for the thresholds. At the spike put
$X=\sqrt b\,y$, $P_0=q\sqrt b\,F$, $W_0=\sqrt b\,H/q$,
$Q=q^2$, $D=Q/b$. For $\Lambda=\lambda/b$ consider
\begin{equation}\label{eq:corelin}
  p_c''=(1+\Lambda-2FH+3QF^2)p_c-F^2 Z_c,\qquad
  Z_c''=(D+Q\Lambda)p_c .
\end{equation}
The primes are in $X$. Let $Y_1,Y_2,Y_3$ denote solutions with
$p_c\to0$ and $Z_c$ asymptotic to $0,1,X$ respectively, up to
$o(1)$. Normalize the first by $p_c\sim\e^{-\rho X}$,
$\rho=\sqrt{1+\Lambda}$ with positive real part.
The \hyperlink{spike.columns}{tail construction} following
Lemma~\ref{lem:core} determines $Y_2,Y_3$ modulo $Y_1$ for
$\re\Lambda>-1/2$.
With $B_oY=(p_c,Z_c)^t(0)$, $B_eY=(p_c',Z_c')^t(0)$, let
\begin{equation}\label{eq:minors}
 \begin{aligned}
 E_i&=d_i\det(B_iY_1,B_iY_2),\qquad
 S_i=d_i\det(B_iY_1,B_iY_3),\\
 d_o&=1,\qquad d_e=1/\rho,\qquad
 g=-E_o'(0)/(\sqrt b\,S_o(0)).
 \end{aligned}
\end{equation}
The prime in $E_o'(0)$ means differentiation in $\Lambda$.
Near $\lambda=0$, $S_o(\lambda/b)\ne0$ by \eqref{eq:test}
and continuity. For the odd solution with unit far intercept,
the slope in $y$ of the affine asymptote is
$a_o(\lambda)=-\sqrt b\,E_o(\lambda/b)/S_o(\lambda/b)$.
Since translation gives $E_o(0)=0$, we have $a_o'(0)=g$.

For the midpoint correction use the decaying solution
$\varphi$ of $-\varphi''+2MY\varphi=0$ with $\varphi(0)=1$.
Write $\langle\cdot\rangle_a$ for the average with weight
$\varphi$ on $[0,\infty)$. Put $\Theta=t(a)+d\xi^2/2$ and
$\vol Y(\xi)=\int_0^\xi(\xi-x)Y(x)\dd x$. With derivatives of
$f$ at $(\uf,m)$, define
\begin{equation}\label{eq:displacement}
 \begin{aligned}
 t_1(a)&=-\uf+\left\langle
      \frac{f_{uv}}C Y\Theta-\frac{f_{uuu}}{6C}Y^3-\rh\vol Y
             \right\rangle_a,\\
 K_m&=\frac1\tau\left[\frac{\rh Y''(0;a_*)}{Cd}-t_1'(a_*)\right].
 \end{aligned}
\end{equation}
In particular the derivative includes variation of the weight.
For transmission we use the tail coefficient $D_\phi$ and set
\begin{align}
 \phi(\xi)&\sim D_\phi(A_1\xi)^{-1/4}
           \exp(-\tfrac23\sqrt{A_1}\xi^{3/2}),\label{eq:tailphi}\\
 K_\pi&=\frac{4D_\phi^2\exp(2\sqrt b\,c(q)/q)}
                 {\tau C I E_e(0)S_o(0)},\label{eq:Kpi}\\
 S_1&=\frac{t_*}{d}\lim_{\delta\downarrow0}
  \left(\int_\delta^{\ell_0}\frac{\sqrt{a_0}}{J^2}\dd s
                         -\frac{2\sqrt{A_1}}{\sqrt\delta}\right).
                     \label{eq:Sone}
\end{align}
The limit exists since $J=s+O(s^2)$. We will prove $g<0$,
$K_m,K_\pi,S_1>0$. In stating the result we use the factor
\[
        \mathcal E_h=\exp(-2\Sc/\ep-2\sqrt h\,S_1).
\]

\begin{theorem}\label{thm:angles}
For the waves of Theorem~\ref{thm:wave} there is a smooth strictly
decreasing function $\nu_c:[0,1]\to(-K_0,K_0)$.
Let $\nuE=\nu_c(0)$, $\nuP=\nu_c(1)$ and
$\ell_i=\ell(\nu_i)$ for $i={\rm E},\pi,{\rm F}$.
The following list gives all eigenvalues of \eqref{eq:operator}
in the closed right half-plane.

At $\theta=0$ translation is simple except at $\nuF$, where
zero is semisimple of multiplicity two. There is also a simple
positive eigenvalue precisely for $\nu<\nuF$.

For $0<|\theta|\le\pi$ there is one simple positive eigenvalue
if $\nu<\nu_c(\omega)$, a simple zero at equality, and no eigenvalue
in the closed right half-plane for $\nu>\nu_c(\omega)$.
Uniformly on the indicated intervals,
\begin{align}
  &\nuF<0<\nuP<\nuE,\qquad
       \nuE=Nh(K_m+O(h^{1/4})),\label{eq:nue}\\
  &\nuE-\nu_c(\omega)=K_\pi N\omega\,\mathcal E_h
                       (1+O(h^{2/3})),\label{eq:nuc}\\
  &\Dph=\frac{\ep}{4N(-g)\rh j^2\kappa}
           \frac{\nu-\nuE}{\nu-\nuF}(1+O(N^{-1})),\quad
                       \nu\ne\nuF .\label{eq:D}
\end{align}
In particular the wave is diffusively stable for $\nu>\nuE$
and unstable for $\nu<\nuE$. At $\nuE$ the wave is spectrally
stable, with
\begin{equation}\label{eq:quartic}
 \lambda(\theta)=-\mathcal Q\theta^4+O_\ep(\theta^6),\qquad
 \mathcal Q=\frac{\ep\tau K_\pi\mathcal E_h}{16(-g)\rh j^2 I}
                      (1+O(h^{2/3})).
\end{equation}
The physical half-periods satisfy
\begin{align}
 \ell_*-\lE&=\frac{\ep^2\rh I K_m}d(1+O(h^{1/4})),\label{eq:pinlength}\\
 \lF-\lE&=\frac{h^2\rh I^2}{2dN\kappa\tau}(1+O(N^{-1})),
                       \label{eq:alg}\\
 \lP-\lE&=\frac{h^2\rh I K_\pi}d\mathcal E_h(1+O(h^{2/3})).
                       \label{eq:exp}
\end{align}
\end{theorem}

In this window $\Dph$ has one zero at $\nuE$ and one pole at
$\nuF$, both simple. Formula~\eqref{eq:D} remains a relative
estimate even on the scale of \eqref{eq:nuc}.
The expansion \eqref{eq:phase} is nonuniform near the turn
and fails at the double zero.
For $\nuP<\nu<\nuE$ precisely the angles
$0<|\theta|<2\arcsin\sqrt{\nu_c^{-1}(\nu)}$ give growth.
At $\nuP$ the unstable interval reaches the antiperiodic angle
but excludes it. The fastest angle at $\nuP$ is still near
$\pi/2$ by \eqref{eq:maxgap}.

Figure~\ref{fig:branch} follows the family as $\nu$ decreases.
On the incoming branch $\nu>\nuF$, $L=2\ell$ increases.
Panel (b) enlarges the interval from phase loss to the length
$L_{\rm m}$ where the fastest angle first reaches $\pi$
(Corollary~\ref{cor:max}). It uses $r=(L-L_{\rm E})/\Delta L$
with $r_{\rm m}=(L_{\rm m}-L_{\rm E})/\Delta L$.
On the return branch $L$ decreases and the positive co-periodic
eigenvalue coexists with $\Dph>0$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/article/branch-orientation.pdf}
\caption{Family and incoming thresholds, drawn on separate schematic
scales. Arrows follow decreasing $\nu$ and dashes indicate instability.}
\label{fig:branch}
\end{figure}

\section{The neutral mode at the midpoint}\label{sec:fold}

To compare the two thresholds in \eqref{eq:alg} we need a
coordinate which remains regular when the midpoint has a neutral
mode of its own. We first find the singularity encountered by a
variation of the slow orbit, then construct the midpoint solution
and its variation with prescribed value at zero.

\subsection{The logarithm in the slow variation}\label{sub:slow}

Dividing $f(\uf+zr,m-z^2)$ by $z^2$ gives a simple root
$r=-\sqrt{C/M}$ at $z=0$. Thus $H_-(m-z^2)$ is smooth for
$z\ge0$ near zero. In $z=\sqrt{m-w_0}$, \eqref{eq:slowintegral}
is regular with $z'(0)=\sqrt{d/2}$. We continue $U,w_0$ a short
distance past $\ell_0$. In the Brusselator
\[
 H_-(v)=\frac A{b/2+\sqrt{A(m-v)}},\qquad
 q^2=b^2/2-2b(1-\log2)
\]
by integration. On $v=V(u)$ given by $f=0$, multiplication
of the reduced vector field by $V'(u)$ gives
$\dot u=z_0$, $\dot z_0=V'(u)\DF(u,V(u))$ for $z_0=v_x$.
The eigenvalues at $(\uf,0)$ are $\pm\sqrt{2Md/C}$, since
$V''(\uf)=-2M/C$. The two reflected arcs are the separatrices
on the sheet with fast spatial rates $\pm\sqrt{a_0}$.

Differentiating \eqref{eq:slow} gives the equation in \eqref{eq:T}
for $J$. Its coefficient satisfies
\[
      \chi=R_0c_0/a_0+V_0=\rh\kappa/s+O(1),\qquad
      J=s+\tfrac12\rh\kappa s^2+O(s^3).
\]
Adding a multiple of $J$ to $J\int_s^{\ell_0}J^{-2}\dd x$ gives
the unique normalization \eqref{eq:T}. In particular
\begin{equation}\label{eq:wr}
 T J'-T'J=1,\qquad
 T=1+\rh\kappa s(\log s-1)+O(s^2(1+|\log s|)).
\end{equation}
We will match the logarithm in $T'$ to a logarithm in the
primitive of the midpoint variation.

\subsection{The minimum of the midpoint parameter}

Balancing $\ep^2\pa_s^2$ against the linear zero of $a_0$ gives
$s=h\xi$. Substitution of $u=\uf-hY$, $w(0)=m-h^2t$ gives
\eqref{eq:fold} at leading order. After rescaling as in
Section~\ref{sub:sign}, this is the scalar problem of
Kolokolnikov, Ward and Wei \cite[(2.26), Theorem 2]{KWW}.
They describe a minimum of the parameter and a positive tangent
there. We construct the local branch up to and through this
minimum, with the differentiated tail bounds needed for matching.

\begin{lemma}\label{lem:fold}
The continuation specified in \eqref{eq:fold}--\eqref{eq:foldnumbers}
reaches $t_*<0$, $a_*<0$ and gives a smooth family near $a_*$.
There $Y'(\xi)>0$ on $\xi>0$ and
$\mcH_a=-\pa_\xi^2+2MY$ has a positive Dirichlet gap on the
half-line. At $a_*$ the even extension has simple ground eigenvalue
zero with eigenfunction $\phi>0$, $\phi(0)=1$. We have
\begin{equation}\label{eq:beta}
 t'(a_*)=0,\qquad \tau=\frac{2M\int_0^\infty\phi^3}{CI},
 \qquad \beta:=\frac{\int_0^\infty\phi^2}{CI}>0 .
\end{equation}
Uniformly with any fixed number of $a$ derivatives on a smaller
interval,
\begin{equation}\label{eq:Ytail}
 Y=\sigma\xi+\kappa t/\xi+O(\xi^{-3}),\qquad G'(a_*)=-I.
\end{equation}
The first spatial derivative of the tail remainder is
$O(\xi^{-5/2})$.
\end{lemma}

\begin{proof}
We continue while the ground eigenvalue is positive, establish
compactness up to its first zero and change parameter there.

\step{1}{Continuation}
At $t=0$, $\sigma|\xi|$ and $\sigma\sqrt{\xi^2+D_1}$ are lower
and upper solutions on $\R$ for large $D_1$. The jump contributes
a negative mass in $-Y''$ for the lower one. On $[-b_1,b_1]$
use the lower boundary values and iterate the inverse of
$-\pa_\xi^2+k_1$ with $k_1Y$ added to the right, taking
$k_1\ge2M\sigma\sqrt{b_1^2+D_1}$. Order preservation and
compactness give an even solution between the barriers as
$b_1\to\infty$. It is positive, including at zero by the
equation and the lower barrier. The difference equation gives
uniqueness among positive solutions with the specified tail.
The confining potential implies compactness of the form domain
in $L^2$ and strict positivity of the first eigenvalue.

For even corrections use the norm
$\sup((1+\xi)|u|+\sqrt{1+\xi}|u'|+|u''|)$ on $\xi\ge0$.
For positive lowest eigenvalue $\mcH_a$ is invertible onto bounded
continuous even sources. Indeed solve with a distant Dirichlet
end and compare on the tail with multiples of $(1+\xi)^{-1}$.
Failure of a bound on the remaining compact interval would,
after normalization, give a nonzero decaying homogeneous solution.
Such solutions decay faster than every fixed exponential by tail
comparison, contradicting positivity. Local interpolation over
length $(1+\xi)^{-1/2}$ and the equation give the derivative
bounds. The same argument works with Dirichlet data at zero
when the Dirichlet gap is positive.

Continue by the implicit function theorem for decreasing $t$.
Then $Y_t>0$ and $Y'>0$ for $\xi>0$. The equations have sources
$C$ and $Cd\xi$, with Neumann and Dirichlet data respectively.
Testing against negative parts on truncations gives positivity
for the first. For the second use $Y'\to\sigma$ so the negative
part is compactly supported. Indeed, subtracting
$\sigma\xi+\kappa t/\xi$ leaves a linear equation with potential
asymptotic to $2M\sigma\xi$ and source $O(\xi^{-2})$.
Comparison with a multiple of $\xi^{-3}$ and a decaying exponential
gives the tail in \eqref{eq:Ytail}, then interpolation gives
the derivative bound.

\step{2}{The first zero}
For a nonzero fourth power $\eta$ of a smooth cutoff, integration
by parts gives
\[
 \frac{M}{2}\int_{\R}Y^2\eta\le
 C\int_{\R}(t+d\xi^2/2)\eta+\frac1{2M}\int_{\R}(\eta'')^2/\eta .
\]
Hence $t$ is bounded below, and $Y$ bounded locally in $L^2$.
The equation bounds $Y''$ locally in $L^1$, giving smooth local
compactness by substitution. On the tail $Y$ lies below its
$t=0$ value and uniformly above $\sigma\xi/4$. Otherwise
$Y(b_1)<\sigma b_1/4$ at large $b_1$ would give
$Y''\le-c b_1^2$ on $[b_1/2,b_1]$ by monotonicity and the lower
bound on $Y(0)$. Since $Y'(b_1)\ge0$, the rise would be of order
at least $b_1^4$. The tail comparison is therefore uniform.
At the endpoint $t_*<0$ we obtain the same tail, and convergence
of the lowest eigenvalues follows by local convergence and
uniform confinement in the variational principle. The limit
is zero by continuation.

\step{3}{The new coordinate}
Minimization with the absolute value and the Wronskian give a
positive simple, hence even, ground state. The lowest odd
eigenvalue is strictly higher. Monotonicity and the zero
eigenvalue imply $Y(0)=a_*<0$. Now
\[
           (v,r)\longmapsto(\mcH_{a_*}v-Cr,v(0))
\]
is invertible on the even correction space times $\R$.
Pairing with the ground state determines $r$. For the resulting
orthogonal source solve first with zero value at the origin.
Integration against the ground state gives zero derivative there.
A multiple of the ground state adjusts the value. Thus the implicit
function theorem applies with $a$ as parameter. Two differentiations
and integration against the ground state give \eqref{eq:beta} and
$\phi=Y_a$ at $a_*$. The Dirichlet gap persists, so the
negative-part test for $Y'$ in Step~1 still gives $Y'>0$.
Differentiated tail bounds follow by
induction from the equation after subtraction. For higher spatial
derivatives one may first continue the expansion to arbitrary
order, cancelling a term of degree $1-n$ in the residual by a
multiple of $\xi^{-n}$ with divisor $2M\sigma$. Comparison gains
one inverse power, and local differentiation costs at most a half
power per derivative. This also proves convergence and
differentiability in \eqref{eq:G}, giving $G'(a_*)=-I$.
\end{proof}

\subsection{The midpoint response to a small spectral shift}

The augmented even operator in Step~3 of Lemma~\ref{lem:fold}
stays invertible under a small complex shift $\mu$. Thus for
$|a-a_*|,|\mu|$ small there is a unique solution in the even
correction space of
\begin{equation}\label{eq:response}
    (\mcH_a+\mu)F_{\rm m}=C Z,\qquad F_{\rm m}(0)=1
\end{equation}
with $Z$ an unknown scalar. Both depend smoothly on $a$ and
analytically on $\mu$. Subtracting $\kappa Z/\xi$ on the tail
leaves source $O(\xi^{-1})$. Comparison with the real part of
the potential gives remainder $O(\xi^{-2})$. Thus
\begin{equation}\label{eq:B0}
 B_0(a,\mu)=\lim_{b_1\to\infty}
       \left(\int_0^{b_1}F_{\rm m}\dd\xi-\kappa Z\log b_1\right)
\end{equation}
exists with the same parameter regularity. At $\mu=0$ we have
$F_{\rm m}=Y_a$, $Z=t'$, $B_0=-G'$. Pairing the $\mu$ derivative
at $(a_*,0)$ with $\phi$ gives $Z_\mu(a_*,0)=\beta$.
The decaying solution $\varphi$ used in \eqref{eq:displacement}
exists by the weighted Dirichlet inverse in Step~1 of
Lemma~\ref{lem:fold} after subtraction of a compactly supported
extension of its boundary value. It is positive by the gap.
It and its first two $a$ derivatives decay faster than every
exponential by comparison on the tail. At $a_*$ it equals $\phi$.

\section{The spike and its odd response}\label{sec:spike}

At the midpoint the prescribed activator removes a singularity
of the even problem. Varying $q$ in the stationary spike gives
an even variation. The translation mode is odd. We determine
the sign of $g=a_o'(0)$ by varying $\lambda$ at unit far
intercept and derive the conditions on a cut a logarithmic
distance from the spike in fast space.

\subsection{The spectral test on the half-line}

With $P=\ep u$, $W=w/\ep$ the stationary equations near the
spike in the variable $y$ are
\begin{equation}\label{eq:fullspike}
 P''=bP-P^2W+P^3-\ep A,\qquad W''=P-\ep A .
\end{equation}
Here $v=\ep(W-P)$ will be small so the perturbations vanish.
With $X=\sqrt b\,y$, $P_0=q\sqrt b\,F$, $W_0=\sqrt b\,H/q$
and $D=Q/b=q^2/b$, \eqref{eq:spike} becomes
\begin{equation}\label{eq:normalized}
 \begin{aligned}
 F''&=F-F^2H+QF^3,& F&\sim a_c\e^{-X},\\
 H''&=DF,& H&=DX+c_c+o(1),
 \end{aligned}
 \qquad c(q)=\sqrt b\,c_c/q .
\end{equation}
For variations $p=\delta u$, $z=\delta w$ with time factor
$\e^{\lambda t}$ put $V=\ep^2p$ and $r_\lambda=1+(1-\ep^2)\lambda$.
The equations in $y$ are
\begin{equation}\label{eq:fullspec}
  V''=(b+\lambda-2PW+3P^2)V-P^2z,\qquad
  z''=r_\lambda V+\ep^2\lambda z .
\end{equation}
At $\ep=0$, $V=q\sqrt b\,p_c$, $z=\sqrt b\,Z_c/q$ and
$\Lambda=\lambda/b$ give \eqref{eq:corelin}. For comparison,
the Brusselator variables of \cite[(1.2), (3.3), (3.5)--(3.8)]{GVCW}
in the same physical space are
\[
\begin{aligned}
 (\text{time},\text{fields})&=(bt,(u/\sqrt b,\sqrt b\,v/B)),&
 (\text{feed},\text{reaction ratio})&=(A/b^{3/2},B/b),\\
 \text{diffusivities}&=(\ep^2/b,1/b),&
 (\text{slope},\text{intercept})&=(q/B,\sqrt b\,c(q)/B).
\end{aligned}
\]
The last pair describes the affine asymptote of their inner field
$\sqrt b(W_0-P_0)/B$ in $X$. The $B$ in \cite[(3.5)]{GVCW}
denotes this slope.

Appendix~\ref{app:verify} verifies the following bounds for
the limiting spike on the one-parameter Brusselator curve.

\begin{lemma}\label{lem:core}
On $2\le b\le2.2$, $Q=b^2/2-2b(1-\log2)$ there is an analytic
family of even solutions of \eqref{eq:normalized}, specified by
\eqref{eq:trial}, with $a_c,c_c>0$, $F>0$, $H-QF>0$,
$F''(0)<0$, $F'<0$ on $X>0$ and $2FH-3QF^2<3$.
On $-1/4\le\re\Lambda\le3$, $|\im\Lambda|\le4$,
\begin{equation}\label{eq:test}
  \re E_e>10^{-3},\qquad \re(E_o/\Lambda)>10^{-3},\qquad
  S_o(0)>0.028
\end{equation}
with the removable value at zero.
\end{lemma}

\hypertarget{spike.columns}{To justify the determinants}, choose a large $X_0$ and prescribe
$p_c(X_0)$ and the two coefficients of the affine asymptote $l$.
Substitute
\[
 Z_c(X)=l(X)+(D+Q\Lambda)\int_X^\infty (t-X)p_c(t)\dd t
\]
into the Dirichlet Green equation for $-\pa_X^2+\rho^2$ on the
tail. For $0<\gamma<\min(1,\re\rho)$ the equation is contractive
in the supremum norm of $\e^{\gamma(X-X_0)}p_c$. The coefficients
of the perturbation are $O((1+X)\e^{-X})$ and $O(\e^{-2X})$.
Conversely a decaying $p_c$ with affine asymptote for $Z_c$ has
this decay by the same Green formula. To normalize $Y_1$, use
the integral from infinity with kernel $\sinh(\rho(t-X))/\rho$
for $p_c''-\rho^2p_c$, adding $\e^{-\rho X}$. Here $l=0$
and the weight $\e^{(\re\rho)X}$ suffices. The choices are
locally analytic, and changing $Y_2,Y_3$ by multiples of $Y_1$
leaves the wedges unchanged. The derivative of \eqref{eq:normalized}
is odd with nonzero far intercept and zero far slope, so $E_o(0)=0$.

\hypertarget{spike.cont}{At $\Lambda=0$} the shooting derivatives
in $a_c,c_c$ give $Y_1,Y_2$ up to addition of a multiple of
$Y_1$ to $Y_2$. Thus $E_e(0)\ne0$ is the invertibility condition
for the two even boundary conditions. The implicit function
theorem gives a locally unique analytic spike for $(b,q)$ near
the curve of Lemma~\ref{lem:core}. Translation preserves
$E_o(0)=0$, so the quotient in \eqref{eq:test} extends through
zero throughout this continuation. The strict bounds persist
by compactness, using $F''(0)<0$ near the origin and the
differentiated asymptotes on the tail. Small changes of either
reaction in \eqref{eq:slowintegral} keep $(b,q)$ in this
neighbourhood. In particular $g<0$.

We next exclude growth also for $\Lambda$ outside the rectangle.

\begin{lemma}\label{lem:nocore}
For $\re\Lambda\ge0$, $\Lambda\ne0$, \eqref{eq:corelin} has no
nonzero solution on $\R$ with $p_c/F\in H^1$, $Z_c'\in L^2$.
\end{lemma}
\begin{proof}
Since $p_c$ decays exponentially, $Z_c'$ tends to zero and
$Z_c$ has limits. Each parity is a combination of the first
two columns on the half-line. Hence \eqref{eq:test} excludes
the rectangle. For $\Lambda$ outside it put $v_c=p_c/F$
and normalize $\|v_c\|_2=1$ (if $p_c=0$ then $Z_c=0$).
Testing the first equation divided by $F$ against $v_c$ gives
\[
 \int_{\R}\bar p_c Z_c=-\frac{\|Z_c'\|_2^2}{D+Q\bar\Lambda}
\]
as the coupling term in the formula for $\Lambda$. Its real part
is nonpositive and its imaginary part has sign opposite to
$\im\Lambda$ or vanishes. On $X\ge0$, $-1<F'/F\le0$
by $F''<F$ and integration from infinity. The real potential
after integration by parts is $(F'/F)^2-1+2FH-3QF^2<3$.
The imaginary part from differentiation is bounded by
$2\|v_c'\|_2$ using the first derivative coefficient $2F'/F$.
Thus $\re\Lambda+\|v_c'\|_2^2\le3$,
$|\im\Lambda|\le2\sqrt3$, a contradiction. Cutoffs are
permitted since $v_c\in H^1$.
\end{proof}

\subsection{Boundary values at a finite cut}

The maps needed to join a spike to an arc use physical derivatives.
Set $R=200\log(1/\ep)$ and make a cut at $y=R$ on either side.
At the cuts denote the traces of $(p,z)$ by $(P_b,Z_b)$ and
their physical derivatives pointing \emph{into} the spike by
$(M_b,N_b)$. For each take the same even or odd combination
of the values on the two sides. The derivative convention then
agrees with the parity of the function.

\begin{lemma}\label{lem:cut}
For $q_1$ near $q$, $u_b$ near $A/b$, \eqref{eq:fullspike}
has a locally unique solution near the limiting spike of slope
$q_1$ with zero derivatives at zero,
$P(R)=\ep u_b$, $W'(R)=q_1$. It satisfies
\begin{align}
 (P,W)&=(P_0,W_0)(\cdot;q_1)+\Ol(\ep)
                   \quad\text{in } C^1[0,R],\nonumber\\
 W(R)&=q_1R+c(q_1)+\Ol(\ep),\qquad
 P'(R)=\sqrt b\,\ep(u_b-A/b)+\Ol(\ep^2),\label{eq:cutwave}
\end{align}
and $W>P>0$. For $|\lambda|$ in a small fixed disc and
$q_1=q+\Ol(\ep)$ the trace space of \eqref{eq:fullspec}
in each parity $i=e,o$ is given by
\begin{align}
 \ep M_b+\sqrt{b+\lambda}\,P_b
   &=\Ol(\ep)P_b+\Ol(1)(Z_b,\ep N_b),\label{eq:fastbc}\\
 \mathsf A_i Z_b+\ep\mathsf B_i N_b+\Ol(\ep^2)P_b&=0,
      \label{eq:slowbc}\\
 \mathsf A_e&=1+\Ol(\ep),\qquad \mathsf B_e=\Ol(1),\nonumber\\
 \mathsf A_o&=a_o(\lambda)+\Ol(\ep),\qquad
 \mathsf B_o=1+R a_o(\lambda)+\Ol(\ep),\nonumber\\
 a_o(\lambda)&=-\sqrt b\, E_o(\lambda/b)/S_o(\lambda/b).
                        \label{eq:ao}
\end{align}
The error terms acting on traces are linear. The maps are
analytic in $\lambda$ and the estimates hold with two derivatives
in the boundary data if the minors are taken at $q_1$.
In particular $a_o(0)=0$ and $a_o'(0)=g$.
\end{lemma}

\begin{proof}
We compare the two tail equations with their half-line limits
and then impose symmetry at the spike.

\step{1}{Stationary data}
Fix $Y_0$ large. For $P(Y_0)=l$ write
\[
 W=c_1+q_1y+\int_y^R(t-y)(P(t)-\ep A)\dd t.
\]
Use the Dirichlet Green function of $-\pa_y^2+b$ on $[Y_0,R]$
for $P$, with source $P^2(W-P)+\ep A$. The kernel and its
first derivative are bounded by $C_0\e^{-|y-t|}$ and the two
boundary kernels decay at the same rate from the endpoints,
also with $b+\lambda$ for small $|\lambda|$.
Let $E=\e^{-(y-Y_0)/2}$, $L_1$ a large fixed multiple of
$\e^{-Y_0}$ dominating the boundary input near the limiting data.
On $|P|\le L_1E+C_2\ep$ the integral in $W$ is bounded by
$4L_1E+C_3\ep R^2$. In the supremum norm divided by the
weight $L_1E+C_2\ep$, convolution preserves the weight up to
a constant. Varying $P$ in the source, including the integral
in $W$, gives Lipschitz constant
$O((1+Y_0)L_1+\ep(1+R)^3)$. This proves contraction into the
ball for large $C_2,Y_0$ and small $\ep$.

To compare with the infinite tail at fixed $l,c_1$ use weight
$E+R^{-3}$ for differences. The contribution of $R^{-3}$ to
$\int_y^R(t-y)(E(t)+R^{-3})\dd t$ is at most $1/(2R)$
and enters the equation multiplied by $P^2$.
Thus the same contraction estimate applies, up to
a constant. The omitted tails cost
$O((1+R)^2\e^{-(R-Y_0)/2})$ before division by the weight.
The changes in the source and boundary data are $\Ol(\ep)$,
so the $C^1$ error is $\Ol(\ep)$ also at $Y_0$. Continuing
to zero, the symmetry equations have an invertible limiting
derivative in $l,c_1$ by $E_e(0)\ne0$ and the nonzero decaying
column at $Y_0$. This gives $W(R)$ in \eqref{eq:cutwave}. The fixed
interval and contraction maps extend to common complex
neighbourhoods of the data, giving the derivative estimates.

On $[R/2,R]$, $P=O(\ep)$, $P^2(W-P)=O(\ep^2(1+R))$.
Subtracting $\ep A/b$ and differentiating the right boundary
kernel gives \eqref{eq:cutwave}. On the tail $b-PW+P^2>b/2$,
so $-P''+(b-PW+P^2)P=\ep A$ with positive end data gives
$P>0$. Closeness to the core and the positive limiting slope
give $W>P$. In particular $v=O(\ep(1+R))$, as required.

\step{2}{Linear data}
Prescribe $V(Y_0)=l$, $V(R)=v_R$, $z'(R)=k_1$,
$z(R)-Rk_1=k_0$. With primes in $y$,
\[
 z=k_0+k_1y+\int_y^R(t-y)(r_\lambda V+\ep^2\lambda z)\dd t .
\]
The integral operator on $z$ with kernel
$(t-y)\ep^2\lambda$ has supremum norm $O(\ep^2R^2)$.
If $v_R=0$ and the remaining data are bounded then
$|V|+|V'|\le C_0(E+\ep^2(1+R)^2)$.
Indeed integration of this weight twice gives
$4E+O(\ep^2(1+R)^4)$, and multiplication by
$P^2\le C_0(L_1^2E^2+\ep^2)$ gives a small multiple of
the weight. The affine input times $P^2$ is bounded in the
same norm and $2PW-3P^2$ is small. In weight $E+R^{-3}$
the error from inserting the limiting columns is $\Ol(\ep)$
by Step 1 and the tail estimates. For $v_R=1$ subtract the
right boundary kernel. Its contribution to $z$ is $O(1+R)$,
so the difference weight $E+R^{-3}$ gives $\Ol(1)$ data at $Y_0$.
Continuation to $y=0$ preserves these estimates.
On $[R/2,R]$ the bounds of Step 1 and the
Green derivative at $R$ give
\[
 V'(R)=(\sqrt{b+\lambda}+\Ol(\ep))v_R+\Ol(\ep^2)(l,k_0,k_1).
\]

\step{3}{Symmetry}
The column of $l$ in the two symmetry equations at zero is
nonzero since $E_e(0)S_o(0)\ne0$. Eliminate $l$ using a fixed
nonzero entry. By \eqref{eq:minors}, after removal of a common
analytic nonvanishing factor the remaining equation is
\[
 (E_i+\Ol(\ep))k_0+(S_i/\sqrt b+\Ol(\ep))k_1+\Ol(1)v_R=0,
\]
since the far part of $Z_c$ is $q(k_0+k_1X/\sqrt b)/\sqrt b$.
Here $k_0=Z_b+\ep R N_b$, $k_1=-\ep N_b$,
$v_R=\ep^2P_b$, $V'(R)=-\ep^3M_b$.
Division by $E_e$ or $-S_o/\sqrt b$, respectively, gives
\eqref{eq:slowbc}--\eqref{eq:ao}. Substitution for $l,k_0,k_1,v_R$
in the expression for $V'(R)$ in Step~2 gives \eqref{eq:fastbc}.
These eliminations are reversible.
\end{proof}

\section{Joining a spike to the folded arc}\label{sec:waves}

We prove Theorem~\ref{thm:wave} by prescribing an independent
Robin datum on the slow side of the cut. Its contribution decays
rapidly towards the midpoint. This separates it from the slow
displacement which determines the period. The same inverse will
supply analytic bases for the temporal problem.

\subsection{An estimate on the varying spatial scale}

Write $F_\ep(u,w)=f(u,w-\ep^2u)$,
$D_\ep(u,w)=\DF(u,w-\ep^2u)$. The stationary and spectral
equations in physical space are respectively
\begin{align}
 -\ep^2 u''&=F_\ep(u,w),& w''&=D_\ep(u,w),\label{eq:steady}\\
 -\ep^2 p''+(a_\ep+\lambda)p&=c_\ep z,&
 z''&=(R_\ep+\alpha_\ep\lambda)p+(V_\ep+\lambda)z,
                                      \label{eq:spec}
\end{align}
where
\[
 a_\ep=-\pa_u F_\ep,\quad c_\ep=\pa_wF_\ep,\quad
 R_\ep=\pa_u D_\ep,\quad V_\ep=\pa_w D_\ep,\quad
 \alpha_\ep=1-\ep^2 .
\]
Indeed addition of the two time equations gives the equation for
$z=\delta v+\ep^2p$ since $\delta(u+v)=z+\alpha_\ep p$.

On $[0,S]$, $S=\ell_0+\Ol(\ep)$, suppose $R_\ep,V_\ep$ bounded
and
\begin{equation}\label{eq:coef}
 \begin{aligned}
 a_\ep&=a_0+O(h)=2MhY(s/h;a)+\Ol((h+s)^2),\\
 c_\ep&=c_0+O(h)=C+O(h+s).
 \end{aligned}
\end{equation}
Use $\delta_s=\ep/\sqrt{h+s}$,
$|p|_{s,2}=|p|+\delta_s|p'|+\delta_s^2|p''|$ at $s$.
Take a smooth function $\gamma$ vanishing near zero and satisfying
$0\le\gamma\le(1-\eta)\sqrt{a_0}$ with $\eta>0$. Set
\begin{equation}\label{eq:weights}
 W_\gamma=\exp\left(-\ep^{-1}\int_s^S\gamma(x)\dd x\right).
\end{equation}
Fix one such $W_b$ with $\gamma$ positive near $\ell_0$, so
$\int W_b=O(\ep)$.

For $|\lambda|\le\eta_0 h$ with $\eta_0>0$ sufficiently small, let
$\mcA_\lambda=-\ep^2\pa_s^2+a_\ep+\lambda$ and
$\mathcal R_\lambda p=\ep p'(S)+\sqrt{b+\lambda}\,p(S)$.
For fixed real $m_1$ and $K\ge0$, each weight
$W=(h+s)^{m_1}\e^{Ks}W_\gamma$ or $W=\e^{-s/h}$ satisfies
\begin{equation}\label{eq:scalar}
 \sup_s\frac{|p|_{s,2}}{W(s)}
  \le C_1\left(\sup_s\frac{|\mcA_\lambda p|}{(h+s)W}
             +\frac{|p(0)|}{W(0)}
             +\frac{|\mathcal R_\lambda p|}{W(S)}\right).
\end{equation}
Here $C_1$ is independent of fixed $K$ for sufficiently small
$\ep$ depending on $K$.

To prove \eqref{eq:scalar} it suffices to bound the value, since
the equation and interpolation over a small multiple of $\delta_s$
give both derivatives, including one-sided estimates at the ends.
Weight ratios on this scale are bounded. If the value estimate
in \eqref{eq:scalar} fails, take a sequence with
$\max |p|/W=1$ at $s_n$, right side tending to zero and
$Kh\to0$. Divide by $W(s_n)$ and pass to local limits. If $s_n/h$
stays bounded, rescaling at zero by $h$ gives a nontrivial
homogeneous Dirichlet solution for $\mcH_a+\lim\lambda/h$ at
the limiting parameters. It has polynomial growth at most.
Comparison on the tail with a decaying exponential plus an
arbitrarily small growing exponential implies decay, contrary
to the Dirichlet gap.

If $s_n/h\to\infty$, rescale about $s_n$ by $\delta_{s_n}$.
The limiting equation is $-p''+a_1p=0$ with
$a_1=\lim a_0(s_n)/(h+s_n)>0$ after extraction. Weight ratios
limit to $\e^{\gamma_1 x}$ with $0\le\gamma_1\le(1-\eta)\sqrt{a_1}$
in the new coordinate $x$, including $\gamma_1=0$ for the
decreasing weight. On the line no nonzero solution has this
bound. At a finite right endpoint the permitted exponential
has positive logarithmic derivative, contradicting the Robin
condition. This proves \eqref{eq:scalar}, hence invertibility
for the two boundary conditions by the initial value problem.

\subsection{Coupling the two equations}

Add sources $F_1,F_2$ to the respective right sides of
\eqref{eq:spec}. We first keep both slow initial values free.
Set
\[
 hp(0)=P_l,\quad z(0)=Z_l,\quad z'(0)=Z_l',\quad
 \mathcal R_\lambda p=p_r,\qquad
 L_1=\sup_s\frac{|F_1|}{h+s}+\|F_2\|_1 .
\]
The following bounds distinguish the two possible sources
of displacement at the cut.

\begin{lemma}\label{lem:inverse}
Under \eqref{eq:coef} the problem has a unique solution for
$|\lambda|\le\eta_0 h$, reducing $\eta_0$ and the neighbourhood
of $a_*$ if needed. With
$M_1=|P_l|+(1+N)|Z_l|+|Z_l'|+L_1+\ep|p_r|$,
\begin{equation}\label{eq:couple}
 \begin{aligned}
 |z'|&\le C_2 M_1,\qquad |z-Z_l|\le C_2sM_1,\\
 |p|_{s,2}&\le C_2\left(h^{-1}\e^{-s/h}|P_l|+
          \frac{|Z_l|}{h+s}+M_1+W_b|p_r|\right).
 \end{aligned}
\end{equation}
Let $F_D$ solve $(\mcH_a+\mu)F_D=C Z_l$, $F_D(0)=P_l$,
$F_D(+\infty)=0$, where $\mu=\lambda/h$. Then
\begin{equation}\label{eq:dir}
 h^2p'(0)=F_D'(0)+\Ol(h)(|P_l|+|Z_l|)
                     +O(h)(|Z_l'|+L_1+\ep|p_r|).
\end{equation}
In particular $p'(0)=0$ may replace $Z_l$ as a boundary condition.
For $P_l=Z_l'=p'(0)=0$ one has
\begin{equation}\label{eq:nlinv}
  |z(0)|/h+|z'|\le C_3(L_1+\ep|p_r|),\qquad
  |p|_{s,2}\le C_3(L_1+\ep|p_r|+W_b|p_r|).
\end{equation}
\end{lemma}

\begin{proof}
For $z=Z_l+v$ with $v(0)=0$, solve the scalar equation for $p$.
The fixed point equation for $v'$ is
\[
 v'(s)=\mathscr T(a,v')(s):=Z_l'+\int_0^s
       ((R_\ep+\alpha_\ep\lambda)p+(V_\ep+\lambda)z+F_2)\dd x.
\]
In the norm $\sup\e^{-Ks}|v'|$ a difference of size one gives
$|\Delta v|\le s\e^{Ks}$, hence $|\Delta p|\le C_4\e^{Ks}$ by
\eqref{eq:scalar}. The Lipschitz constant is at most $C_5/K$.
Fix $K$ large. For the inputs $P_l,Z_l,F_1,p_r$ use
\eqref{eq:scalar} with weights $\e^{-s/h},(h+s)^{-1},1,W_b$
respectively. Their integrals give \eqref{eq:couple}.

To estimate $F_D$ lift its prescribed value $P_l$ by a smooth
compactly supported function. The Dirichlet gap in
Lemma~\ref{lem:fold} and the weighted inverse in Step~1 of its
proof persist for small $|\mu|$. Hence
$(1+\xi)|F_D|\le C_6(|P_l|+|Z_l|)$. Subtracting
$h^{-1}F_D(s/h)$ from $p$ gives the source
\[
 F_1+(c_\ep-C)Z_l+c_\ep(z-Z_l)+(2MhY-a_\ep)F_D(s/h)/h .
\]
After division by $h+s$ it is bounded by
$O(M_1)+\Ol(1)(|P_l|+|Z_l|)$, which also bounds the Robin
datum apart from $p_r$. Hence \eqref{eq:scalar} gives the same
estimate for $|p-h^{-1}F_D|_{s,2}$ plus $C_7W_b|p_r|$.
This proves \eqref{eq:dir}. Pairing the variation of $F_D$ in
$Z_l$ with $\phi$ gives $\pa_{Z_l}F_D'(0)=CI$ at $a_*,\mu=0$.
It stays separated from zero, giving \eqref{eq:nlinv}.
\end{proof}

If $p_r$ is the only input, in either the even case
$p(0)=p'(0)=z'(0)=0$ or the odd case $p(0)=z(0)=z'(0)=0$,
\begin{equation}\label{eq:atten}
        |p|_{s,2}+|z|+|z'|\le C_8 W_\gamma(s)|p_r| .
\end{equation}
Indeed one can divide the derivative norm in the contraction
by the nondecreasing $W_\gamma$. With $Z_l=0$ this gives the
bound. To impose even symmetry requires at most
$O(h W_\gamma(0)|p_r|)$ in $Z_l$ by the derivative at zero,
and \eqref{eq:couple} preserves \eqref{eq:atten}.

These solutions are analytic in $\mu$. When the coefficients
satisfy the differentiated versions of \eqref{eq:coef} in $a$,
the estimates for the homogeneous columns and the subtraction
of $F_D$ hold with two $a$ derivatives, allowing logarithmic
factors in estimates already containing them. At fixed $\mu$ and
fixed input data, differentiation gives
\[
 (\Id-D_2\mathscr T)\pa_a v'=\pa_a\mathscr T(a,v'),\qquad
 \|(\Id-D_2\mathscr T)^{-1}\|\le (1-C_5/K)^{-1}.
\]
Here $D_2$ differentiates in $v'$ at the fixed point and
$\pa_a\mathscr T$ holds $v'$ fixed. The bound follows by the
Neumann series in the weighted norm. In the scalar equation
the new source $-(\pa_a a_\ep)p$ costs a bounded factor since
$\pa_a a_\ep=O(h)$ and $h/(h+s)\le1$. The integral coefficients
have bounded derivatives. The same $\Id-D_2\mathscr T$ acts on
$\pa_a^2v'$, so the estimates apply twice, also after subtraction
of $h^{-1}F_D$.

\subsection{The displacement at the cut}

Let $S=\ell_0-\ep R+\ep l_1$, $E_r=\ep(1+R)^2$, and allow
$l_1,r_1$ in bounded sets. For \eqref{eq:steady} impose
\begin{equation}\label{eq:wavebc}
 u(0)=\uf-ha,\quad u'(0)=w'(0)=0,\quad
 \ep u'(S)+\sqrt b\,(u(S)-A/b)=E_r r_1.
\end{equation}
Use the trial
\begin{equation}\label{eq:trialarc}
 \begin{aligned}
 u^b&=U-h(Y(s/h;a)-\sigma s/h),\\
 (w^b)''&=D_\ep(u^b,w^b),\qquad
 w^b(0)=m-h^2t(a),\qquad (w^b)'(0)=0 .
 \end{aligned}
\end{equation}
The next estimate includes two derivatives in $(a,l_1,r_1)$.

\begin{lemma}\label{lem:arc}
There is a locally unique solution near \eqref{eq:trialarc} with
\begin{equation}\label{eq:arc}
 |u-u^b|_{s,2}\le C_9(H_1+E_r W_b),\quad
 |w(0)-w^b(0)|/h+|(w-w^b)'|\le C_9 H_1,\quad H_1=h^2(1+N)^2 .
\end{equation}
At $S$, both in value and first derivative,
\begin{equation}\label{eq:tracearc}
 (w-w_0)/h^2=-tT+\rh(G-\kappa tN)J+\Ol(\sqrt h).
\end{equation}
\end{lemma}

\begin{proof}
We bound the nonlinear correction and then compute the part
of it that affects the slow trace.

\step{1}{The residual}
By \eqref{eq:Ytail} and the integral equation for $w^b$,
\[
 |u^b-U|\le C_{10}h^2/(h+s),\qquad
 w^b-w_0=-h^2t+O(h^2s(1+N)).
\]
Indeed $\int|u^b-U|=O(h^2(1+N))$ and Gronwall's inequality
applies. For $D_Y=Y-\sigma\xi$ the leading terms in $F_\ep$ are
\[
    2M\sigma shD_Y+Mh^2D_Y^2-Ch^2t=h^2Y''(s/h).
\]
Replacing $a_0$ by $2M\sigma s$ costs $O(s^2h^2/(h+s))$.
The remaining Taylor errors, including $\ep^2=h^3$ in the
argument of $f$, give scalar residual $O(h^2(h+s)(1+N))$.
The midpoint data are exact, the Robin residual is $O(E_r)$,
and \eqref{eq:coef} holds.

Use \eqref{eq:nlinv} for the corrections $(p,z)$ to the trial,
with norm given by the least constant on the right of
\eqref{eq:arc}. The linear image is bounded since $\ep E_r=o(H_1)$.
On fixed balls $|z|\le C(h+s)H_1$. The nonlinear remainder
in the scalar equation divided by $h+s$ is
$O(H_1^2/h+E_r^2)=o(H_1)$ by exponential smallness of $W_b$
near zero. The slow remainder has $L^1$ norm $O(H_1^2+E_r^2)$.
These also bound the Lipschitz constants, proving contraction
and \eqref{eq:arc}. In particular \eqref{eq:coef} still holds.

For the moving cut use $s=x+\ep l_1\psi_1(x)$ from
$[0,\ell_0-\ep R]$, with $\psi_1$ zero on the first third and
one on the last third. First and second parameter derivatives
of $(s(x)-s(y))s'(y)$ in the slow integral are $O(\ep(x-y))$,
with $x$ derivatives $O(\ep)$. For the correction this costs
$O(\ep\int(|p|+|z|))=O(\ep H_1)$ in derivative, with zero
initial data. In the scalar equation differentiation of the
principal part costs $O(\ep)|p|_{s,2}$ away from zero.
Coefficient derivatives in $a$ at the trial are $O(h)$,
those in $l_1$ are $O(\ep)$ supported away from zero.
The trial residual estimates persist by \eqref{eq:Ytail}
and the same Taylor expansion. Differentiating the contraction
twice gives the claimed bounds, since at each order the unknown
part of the remainder has norm $o(1)$ after inversion. Also
$u'=\Ol(1)$ throughout, using $H_1/\delta_s=\Ol(\sqrt h)$.

\step{2}{The finite part}
Set $Z_s=(w-w_0)/h^2$ and $s_0=\sqrt h$. Integrating
$-D_Y$ and using \eqref{eq:G} gives
\[
 Z_s(s_0)=-t+\Ol(\sqrt h),\quad
 Z_s'(s_0)=\rh(G-\kappa t\log(s_0/h))+\Ol(\sqrt h).
\]
Indeed the coefficient of $u-U$ in the slow acceleration
is $\rh+O(s+h)$ there. The remaining terms are $\Ol(h^2)$
and the tail error in the integral is $O((h/s_0)^2)$.
By \eqref{eq:wr} these data agree to $\Ol(\sqrt h)$ with the
value and derivative of $-tT+\rh(G-\kappa tN)J$ at $s_0$.
On $[s_0,S]$ expansion of \eqref{eq:steady} gives
\[
 Z_s''-\chi Z_s=\frac{h R_0 u''}{a_0}
   +O\left(\frac{|u-U|^2+|w-w_0|^2+\ep^2}{h^2s}\right).
\]
The last term has $L^1$ norm $\Ol(h)$ by \eqref{eq:arc}.
The first has primitive $\Ol(h/s_0)$ by integration by parts,
since $(R_0/a_0)'=O(s^{-2})$. The multipliers in variation
of constants are $J,T$ up to signs. Both are bounded with
integrable derivatives. One further integration by parts proves
\eqref{eq:tracearc}, also for the parameters since the moving
coordinate is fixed near zero.
\end{proof}

\subsection{The period and the slow manifold}\label{sub:matching}

We now fix the two data of \eqref{eq:wavebc}. At $u_b=u(S)$,
$q_1=-w'(S)$, matching to Lemma~\ref{lem:cut} requires
\[
 w(S)=\ep W(R),\qquad
 E_r r_1=\sqrt b\,(u_b-A/b)-\ep^{-1}P'(R) .
\]
Here $u_b=A/b+\Ol(\ep)$, $q_1=q+\Ol(\ep)$ and the error in
$P'(R)$ in \eqref{eq:cutwave} is $O(\ep^2(1+R))$, including two
derivatives by its proof on $[R/2,R]$. Divide the residuals by
$\ep,E_r$ respectively. The limiting equations in $C^2$ are
$-ql_1-c(q)=0$, $r_1=0$. Thus there are unique nearby data
with bounded derivatives. With $\ell=S+\ep R$,
$w_0(S)=q\ep(R-l_1)+\Ol(\ep^2)$ and $J(\ell_0)=q/d$,
substitution of \eqref{eq:tracearc} gives the stronger remainder
\begin{equation}\label{eq:stronglength}
 \ell-\ell_0+\ep c(q)/q-h^2 R_N(a)/d=\Ol(h^{5/2})
                  \qquad\text{in } C^2(a).
\end{equation}
This implies \eqref{eq:length}. Since $G'(a_*)=-I$, Taylor expansion
gives \eqref{eq:window} and the unique maximum.

The two pieces solve the same smooth equations at the cut. They
are positive in $(u,v)$ by $W>P>0$, \eqref{eq:arc}, $U>0$ and
$w_0(S)\sim q\ep R$. Even reflections give a periodic solution.
The compact part of the spike converges in $C^2$ in $y$,
and its maximum is nondegenerate. On the tail $P''>0$ wherever
$P>2\ep A/b$ since $b-PW+P^2>b/2$. The remaining arc has
bounded $u$, so above a large fixed level there is exactly one
component and one critical point, proving minimality of the
period. The other two limits of Theorem~\ref{thm:wave} follow
from \eqref{eq:arc}, with $O_{\log}(h)$ errors in the scaled
midpoint approximation on compact $\xi$ intervals. There
$a_\ep/h\to2M Y(\xi;a_*)$ in $C^1$. Thus $a_\ep$ is negative
at the midpoint and has a simple zero on each side of it,
since $Y(\cdot;a_*)$ increases from $a_*<0$ to infinity.
Since $a_*,t_*<0$,
$Y''(0;a_*)=Ma_*^2-Ct_*>0$, we have $u(0)>\uf$, $v(0)>m$
and $u''(0)<0$.

It remains to prove tracking of a saddle slow manifold. Enlarge
the given compact interval within $(0,\ell_0)$ and use $w$ as
coordinate since $Q_1=w'$ is bounded away from zero there. On
a slightly larger range $[w_1,w_2]$ and for $c$ near the reduced
$Q_1^2$ at $w_1$ put
\[
 \mathcal D[u](w)=c+2\int_{w_1}^w D_\ep(u(v),v)\dd v .
\]
For $Q_1^2=\mathcal D[u]$ solve
\[
  -\ep^2(\mathcal D[u]u_{ww}+D_\ep u_w)-F_\ep=0,\qquad
                       u(w_i)=H_-(w_i).
\]
The positive $\mathcal D[H_-]$ and $-f_u(H_-,w)$ give a bounded
Dirichlet inverse of $-\ep^2\mathcal D[H_-]\pa_w^2-f_u(H_-,w)$
from supremum norm to $\sum_{i=0}^2\ep^i\|\pa_w^i u\|_\infty$
by comparison and interpolation. The residual at $H_-$ is
$O(\ep^2)$, the omitted linear part $O(\ep)$, and the nonlinear
remainder on radius $r$ has Lipschitz constant $O(r)$ by the
integral formula. Contraction gives $u=H_-+O(\ep^2)$ in this
norm, also for the $c$ derivative of the error since $u_{ww}$
is bounded.

Thus $\pa_c\mathcal D[u]=1+O(\ep^2)$ and these orbits form a
locally invariant graph $(\Phi,\Pi)(w,Q_1)$ for $(u,\ep u')$,
$C^1$ close to $(H_-,0)$ with distinct limiting normal rates of
opposite signs. Subtract this graph at the wave's own $(w,Q_1)$.
For the difference $v=(v_1,v_2)$ we have
\[
 \ep v_1'=v_2-\ep\Phi_{Q_1}\bar R v_1,\qquad
 \ep v_2'=(\bar a-\ep\Pi_{Q_1}\bar R)v_1 ,
\]
where $\bar R,\bar a$ average $\pa_uD_\ep,-\pa_uF_\ep$ from
$\Phi$ to $u$ at fixed $w$, with $\bar a$ bounded below by a
positive constant. Hence $\ep(v_1v_2)'\ge c_3|v|^2$.
On the enlarged interval $[s_1,s_2]$, the function
$H(r)=\int_{s_1+r}^{s_2-r}|v|^2\dd s$ satisfies
$c_3 H(r)\le-\ep H'(r)/2$. Its exponential decay and
$\sup |v|^2\le C_0\ep^{-1}\int|v|^2$ on intervals of length
$\ep$ by the system prove the tracking estimate. This finishes
Theorem~\ref{thm:wave}.

\section{Localization of possible temporal growth}\label{sec:local}

The midpoint analysis requires $|\lambda|=O(h)$. We first
exclude temporal eigenvalues in the closed right half-plane
bounded away from zero, allowing concentration at the spike.
We then use the odd spike response to reach the smaller disc
where Lemma~\ref{lem:inverse} applies.

\begin{proposition}\label{prop:local}
Fix $\eta_1>0$ within the range of Lemma~\ref{lem:inverse}.
For sufficiently small reaction perturbations and $\ep$, every
eigenvalue of \eqref{eq:operator} with $\re\lambda\ge0$ satisfies
$|\lambda|<\eta_1 h$, uniformly in \eqref{eq:pin} and $\theta$.
\end{proposition}

\subsection{The energy on the whole cell}

Both $c_\ep$ and $R_\ep$ are positive. Take
$d_s=\sqrt{c_\ep/R_\ep}$, $\eta=p/d_s$, $\omega_s=d_s'/d_s$
and $V_s=\ep^2\omega_s^2-a_\ep$. We claim
\begin{equation}\label{eq:global}
 \|\ep\omega_s\|_\infty+\|V_s\|_\infty\le C_1,\qquad
 \lim_{Y_0\to\infty}\limsup_{\ep\to0}
  \sup_{\operatorname{dist}(x,\{\text{spikes}\})\ge\ep Y_0}V_s(x)\le0 .
\end{equation}
Indeed $-\ep^2u''+bu=A+u^2v+\psi>0$, so convolution with
$\e^{-\sqrt b|x|/\ep}/(2\ep\sqrt b)$ gives
$|\ep u'|\le\sqrt b\,u$. In the spike $d_s=u$ and
$V_s\le2PW-3P^2$, with $PW$ uniformly small on the tail
by Lemma~\ref{lem:cut}. On the exterior $\omega_s=\Ol(1)$
and \eqref{eq:coef} holds.

Divide the first equation of \eqref{eq:spec} by $d_s$, test
against $\eta$ and integrate over one period. The boundary
terms cancel at every angle, giving
\begin{align}
 \lambda\|\eta\|_2^2+\|\ep\eta'\|_2^2
 &=\int V_s|\eta|^2+2\ii\ep^2\im\int\omega_s\bar\eta\eta'
       +\int R_\ep\bar p z,\label{eq:energy}\\
 \int R_\ep\bar p z
 &=-\frac{\|z'\|_2^2+\bar\lambda\|z\|_2^2+\int V_\ep|z|^2}
              {\bar r_\lambda}
    +\frac{\alpha_\ep\bar\lambda}{\bar r_\lambda}
                       \int(R_\ep-1)\bar p z .\label{eq:coupling}
\end{align}
The second identity follows by substitution for
$(R_\ep+\alpha_\ep\bar\lambda)\bar p$. If $\gamma_0$ bounds
the perturbations in $C^6$, the last integral is at most
$C_2\gamma_0\|\eta\|_2\|z\|_2$ in modulus since $d_s$ is
bounded on its support. The real part in \eqref{eq:coupling}
apart from the terms containing $V_\ep,R_\ep-1$ is
\[
 -\frac{(1+\alpha_\ep\re\lambda)\|z'\|_2^2+
       (\re\lambda+\alpha_\ep|\lambda|^2)\|z\|_2^2}{|r_\lambda|^2}.
\]

Fix $\lambda_0>0$. If eigenvalues with $\re\lambda\ge0$,
$|\lambda|\ge\lambda_0$ persist along $\gamma_0,\ep\to0$,
normalize $\|\eta\|_2=1$. The real part bounds $\re\lambda$,
$\|\ep\eta'\|_2$ and $\|z\|_2$, absorbing the two perturbations
at cost $O_{\lambda_0}(\gamma_0^2)$. The imaginary part of
\eqref{eq:energy} gives $(1-c)\im\lambda=O(1)$, where
\[
 c=\frac{\|z\|_2^2-\alpha_\ep\|z'\|_2^2}{|r_\lambda|^2},\qquad
 c_+=\max(c,0)\le\frac{\|z\|_2^2}{|r_\lambda|^2}.
\]
Although $c$ can be negative, $c_+=o(1)$ as $|\lambda|\to\infty$
suffices for $1-c\ge1-c_+\ge1/2$ at large modulus.
This bounds $|\lambda|$ and then the real part bounds $\|z'\|_2$.

Place a spike at zero. The functions
$V(y)=\ep^{3/2}p(\ep y)$, $Z(y)=\ep^{-1/2}z(\ep y)$ solve
\eqref{eq:fullspec} with $Z$ replacing $z$.
The $H^1$ norm of $V/P=\sqrt\ep\,\eta(\ep y)$ and the $L^2$
norm of $Z'$ are bounded. Testing the first equation against
a fixed nonnegative smooth function of compact support and
positive integral bounds $Z(0)$. Indeed $Z-Z(0)$ is locally
bounded, the coefficient of $Z(0)$ is bounded away from zero
by \eqref{eq:cutwave} and the derivatives transfer to the test
function. Local limits solve the limiting system on $\R$ and
inherit the global Sobolev bounds by lower semicontinuity.
By Lemma~\ref{lem:nocore} they vanish. Thus for fixed $Y_0$ the
$\eta$ mass on $|x|\le\ep Y_0$ tends to zero. By \eqref{eq:global}
the positive part of the potential contributes $o(1)$.
The real part in \eqref{eq:energy} now gives
$\re\lambda+\|\ep\eta'\|_2+\|z\|_{H^1}\to0$ and the imaginary
part gives $\im\lambda\to0$, a contradiction.

\subsection{The exterior estimate down to the midpoint scale}

We exclude $\eta_1h\le|\lambda|\le\lambda_0$ using the slope
$a_o'(0)=g$ at the spike. On $[-S,S]$ centred at
the midpoint write
\[
 \mathcal A^2=\int_{-S}^S\big(\ep^2|\eta'|^2+
                          (h+|s|)|\eta|^2\big)\dd s .
\]
For every fixed $\delta>0$ and small enough $\ep$,
\begin{equation}\label{eq:form}
 \int_{-S}^S\big(\ep^2|\eta'|^2+
                (\delta h-V_s)|\eta|^2\big)\dd s\ge c_\delta\mathcal A^2
                        \quad (\eta\in H^1),\qquad c_\delta>0 .
\end{equation}
Under $s=h\xi$, $v=h\eta(h\xi)$, the squared norm is
$\int(|v'|^2+(1+|\xi|)|v|^2)$. The scaled potential on the
left tends locally to $2M Y(\xi;a_*)+\delta$ by reflection and
is bounded below by $c(1+|\xi|)$ outside a compact interval.
If \eqref{eq:form} failed for a sequence of norm one, local
compactness and the positive tail would give a limit with
nonpositive form for $\mcH_{a_*}+\delta$. This limit vanishes
by Lemma~\ref{lem:fold}. Then the negative contribution tends
to zero, so the derivative and tail norms also vanish. The same
argument applies to varying small perturbations by extraction
of limits of the fold data.

Let $\mathbf Z,\mathbf N,\mathbf P,\mathbf M$ collect the traces
at $-S,S$ of $z,\pa_n z,p,\pa_n p$, respectively, with outward
derivatives. The combinations in Lemma~\ref{lem:cut} can be
taken unitary, including the phase shift to the next cell.
We claim
\begin{equation}\label{eq:energytrace}
 \mathcal A+\|z'\|_2+|\mathbf N|+\sqrt\ep|\mathbf P|
                                      \le C_3|\mathbf Z|.
\end{equation}
Choose an extension $z_b$ of the values supported on fixed small
end intervals, with $\|z_b\|_{H^2}\le C_4|\mathbf Z|$.
Multiply the conjugate slow equation in \eqref{eq:spec} by
$\tilde z=z-z_b\in H^1_0(-S,S)$. Integration of
$\overline{\tilde z}''\tilde z$ gives no boundary term. Thus
\[
\begin{aligned}
 \int R_\ep\bar p z
 &=-\frac{\|\tilde z'\|_2^2+\bar\lambda\|\tilde z\|_2^2+
                  \int V_\ep|\tilde z|^2}{\bar r_\lambda}
   +\frac{\alpha_\ep\bar\lambda}{\bar r_\lambda}
                  \int(R_\ep-1)\bar p\tilde z+\mathcal E_b,\\
 \mathcal E_b&=\int R_\ep\bar p z_b+
   \frac1{\bar r_\lambda}\int
     \big[\bar z_b''-(V_\ep+\bar\lambda)\bar z_b\big]\tilde z .
\end{aligned}
\]
On the end intervals $\|p\|_2\le C\mathcal A$. Hence by
Poincaré's inequality
$|\mathcal E_b|\le C_5|\mathbf Z|(\mathcal A+\|\tilde z'\|_2)$.
The slow equation there gives
$|\mathbf N|\le C_6(\mathcal A+\|\tilde z'\|_2+|\mathbf Z|)$.

We multiply the fast equation in \eqref{eq:spec} by $\bar p/d_s^2$
and integrate over $[-S,S]$. The bulk terms are those of
\eqref{eq:energy} on this interval. Integration by parts adds to the right side
\[
 \ep^2\left[\frac{\bar p p'}{d_s^2}\right]_{-S}^{S}
 =\ep^2\sum_{s=\pm S}\big(\bar\eta\,\pa_n\eta+
             (\pa_n\log d_s)|\eta|^2\big)
 =\frac{\ep^2}{d_s(S)^2}\mathbf P^*\mathbf M .
\]
Here $d_s$ is even and the normals point into the adjacent
spikes. By \eqref{eq:fastbc} this contribution equals
\[
 -\ep\frac{\sqrt{b+\lambda}}{d_s(S)^2}|\mathbf P|^2
 +\Ol(\ep^2)|\mathbf P|^2+
 \Ol(\ep)|\mathbf P|(|\mathbf Z|+\ep|\mathbf N|).
\]

In this exterior identity we add $\sgn(\im\lambda)$ times
the imaginary part to the real part. Since $\re\sqrt{b+\lambda}$
is bounded below by a positive constant and
$(\im\lambda)\im\sqrt{b+\lambda}\ge0$, the leading boundary
term is at most $-c_8\ep|\mathbf P|^2$ for some $c_8>0$.
Use half of
$\re\lambda+|\im\lambda|\ge|\lambda|$ for \eqref{eq:form}
with $\delta=\eta_1/2$. The skew term is
$\Ol(\ep/\sqrt h)\mathcal A^2$. The unperturbed imaginary
coupling costs $O(|\lambda|)\|\tilde z'\|_2^2$. The remaining
perturbations cost at most
\[
 C_7\gamma_0\left(\|\tilde z'\|_2^2+
       \sqrt{|\lambda|}\,(\sqrt{|\lambda|}\|\eta\|_2)
                                      \|\tilde z'\|_2\right).
\]
Taking $\lambda_0$ small and then
$\gamma_0,\ep$ small, Young's inequality gives
\eqref{eq:energytrace}.

If $\mathbf Z=0$, \eqref{eq:energytrace} gives $p=z=0$ on
$[-S,S]$, hence everywhere by uniqueness for \eqref{eq:spec}.
We may therefore normalize $|\mathbf Z|=1$.
The even component at the spike is $\Ol(\ep)$
by \eqref{eq:slowbc}, so the odd one has modulus tending to one.
Its equation gives $|a_o(\lambda)|=\Ol(\ep)$.
But $|a_o(\lambda)|\ge c|\lambda|$ on a small fixed disc
since $g<0$. This contradicts $|\lambda|\ge\eta_1h$.
Choosing $\lambda_0$ inside this disc before the smallness
conditions in both arguments proves Proposition~\ref{prop:local}.

\section{A dispersion relation with two free amplitudes}\label{sec:disp}

By Proposition~\ref{prop:local} only $|\mu|=|\lambda/h|$ small
can give growth. In this region we retain the even midpoint
value and the odd slow derivative as independent coordinates.
The even slow value at the cut can then be small without
appearing in a denominator.

\subsection{Slow traces from the midpoint}

On $[0,S]$ we supplement \eqref{eq:spec} by
$\mathcal R_\lambda p=0$ and one of two sets of initial data
\begin{equation}\label{eq:basis}
 \begin{array}{c|ccc}
  e & hp(0)=1 & p'(0)=0 & z'(0)=0\\
  o & p(0)=0 & z(0)=0  & z'(0)=1 .
 \end{array}
\end{equation}
Use subscripts $e,o$ for the solutions and write
\begin{equation}\label{eq:traces}
 X=z_e(S),\qquad Y_o=z_o(S),\qquad
 D_o=z_o'(S)/Y_o,\qquad K_e=z_e'(S)-D_oX .
\end{equation}
Here $X$ denotes the even slow trace at the cut. We divide
only by the odd trace $Y_o$, which tends to $j>0$.

\begin{lemma}\label{lem:traces}
For sufficiently small $|\mu|$ the values and first derivatives at
$S$ satisfy
\begin{align}
 z_e&=ZT+\rh(B_0+\kappa NZ)J+\Ol(\sqrt h),&
 z_o&=J+\Ol(\sqrt h),\label{eq:tr}\\
 Y_o&=j+\Ol(\sqrt h),& K_e&=-Z/j+\Ol(\sqrt h),\nonumber
\end{align}
where $Z,B_0$ are given by \eqref{eq:response} and \eqref{eq:B0}.
The estimates are analytic in $\mu$ and hold with two $a$ derivatives
along the family. Both fast values at $S$ are $\Ol(1)$. With just
the Robin input $p_r$ nonzero in either symmetry, the slow values and
first derivatives are $O(\ep)p_r$ at $S$, and the fast values
$O(1)p_r$.
\end{lemma}

\begin{proof}
By \eqref{eq:dir}, $z_e(0)=Z+\Ol(h)$. The subtraction of $F_D$
and \eqref{eq:couple} give
\[
 |p_e-h^{-1}F_{\rm m}(s/h)|_{s,2}=\Ol(1),\qquad
                       |p_o|_{s,2}=O(1).
\]
The bounds for $p_r$ follow from \eqref{eq:couple} and
\eqref{eq:nlinv}. These estimates differentiate by the argument
after \eqref{eq:atten} and the pullback of Lemma~\ref{lem:arc}.
In particular the principal part only changes away from the
ends by coefficients $\Ol(\ep)$ in the scaled norm.

At $s_0=\sqrt h$ the even data are
\[
 z_e=Z+\Ol(\sqrt h),\qquad
 z_e'=\rh(B_0+\kappa Z\log(s_0/h))+\Ol(\sqrt h).
\]
Indeed $R_\ep+\alpha_\ep\lambda=\rh+O(s+h)$ on this interval
and the tail error in the integral of $F_{\rm m}$ is $O(h/s_0)$.
The odd data are $s_0+O(s_0^2),1+O(s_0)$. By \eqref{eq:wr}
these agree with the proposed outer solutions to $\Ol(\sqrt h)$.
On $[s_0,S]$ we have
\begin{equation}\label{eq:forcing}
 \begin{aligned}
 z''-\chi z
  &=\frac{R_0}{a_0}
     \big(\ep^2p''+(c_\ep-c_0)z-(a_\ep-a_0+\lambda)p\big)\\
  &\quad +(R_\ep-R_0+\alpha_\ep\lambda)p+(V_\ep-V_0+\lambda)z .
 \end{aligned}
\end{equation}
Here $|z|+s|p|_{s,2}=\Ol(1)$. Except for $p''$ the source has
$L^1$ norm $\Ol(h/s_0)$ by \eqref{eq:coef} and \eqref{eq:arc}.
The term with $p''$ has primitive $\Ol(\ep s_0^{-3/2})$
by integration by parts. Variation of constants using \eqref{eq:wr}
gives \eqref{eq:tr}. In $K_e$ the coefficient of $J$ cancels and
$T'-TJ'/J=-1/J$.
\end{proof}

To resolve the two roots we magnify the window
$|\lambda|=O(h/N)$ by setting $\zeta=N\lambda/h$.
For bounded $\zeta,\nu$, Taylor expansion
at $(a_*,0)$ gives
\begin{equation}\label{eq:trlead}
 X=\rh j(I+\kappa(\tau\nu+\beta\zeta))+O(N^{-1}),\qquad
 NK_e=-(\tau\nu+\beta\zeta)/j+O(N^{-1})
\end{equation}
also in $C^1$ in $\nu$, since $Z_a=\tau$, $Z_\mu=\beta$ and
$B_0=I$ at that point. At $\lambda=0$ the leading term of
$X$ cancels for $\nu=-I/(\kappa\tau)$, the leading location
of the turn. Thus \eqref{eq:trlead} gives no uniform lower
bound on $|X|$ there.

\subsection{Changing the centre of reflection}

Let $s$ increase to the right from the midpoint and let
$t_\pm$ denote the traces of a value or an outward normal
derivative at $\pm S$. With $\gamma=\e^{\ii\theta}$, moving
the right cut back one period gives the following arrangement
about the spike at $-\ell$.
\[
 \underset{\gamma^{-1}t_+}{S-L}
 \xrightarrow{\ n\ }\underset{y=0}{-\ell}
 \xleftarrow{\ n\ }\underset{t_-}{-S}
 \quad\cdots\quad\underset{\text{midpoint}}{0}
 \quad\cdots\quad\underset{t_+}{S}
\]
The arrows point along the exterior normals. On both sides
$y=|s+\ell|/\ep$ increases from the spike to $R$ at the cut.
In the order $(t_-,t_+)$ put
\[
 H=(e_m,o_m)=\frac1{\sqrt2}\begin{pmatrix}1&-1\\1&1\end{pmatrix},
 \qquad
 U_\theta=(u_e,u_o)=\frac1{\sqrt2}
        \begin{pmatrix}1&1\\ \gamma&-\gamma\end{pmatrix}.
\]
Thus $H$ represents midpoint parities, and $U_\theta^*$ gives
the even and odd spike traces $(t_-\pm\gamma^{-1}t_+)/\sqrt2$.
In particular $|u_o^*e_m|^2=\omega$.
As coordinates on the exterior solution space use
\[
 \mathbf f=\ep\mathbf M+\sqrt{b+\lambda}\,\mathbf P,\qquad
 \alpha=(\alpha_e,\alpha_o)^t=\sqrt2(hp(0),z'(0))^t .
\]
These are free by Lemma~\ref{lem:inverse} and reflection.
By Lemma~\ref{lem:traces},
\begin{equation}\label{eq:vector}
 \begin{aligned}
 \mathbf Z&=e_m X\alpha_e+o_mY_o\alpha_o+O(\ep)\mathbf f,\\
 \mathbf N&=D_o\mathbf Z+e_m K_e\alpha_e+O(\ep)\mathbf f,
 \qquad \mathbf P=\Ol(1)\alpha+O(1)\mathbf f .
 \end{aligned}
\end{equation}

Take the two rows of \eqref{eq:fastbc} in the spike basis, with
positive coefficient of $\ep M_b$, multiply them by $U_\theta$,
then append the two rows of \eqref{eq:slowbc} in order $e,o$.
Define $\mathcal P(\lambda,\theta)$ to be the determinant in
column order $(\mathbf f,\alpha_e,\alpha_o)$ divided by
$\det(U_\theta^*H)Y_o$. It is analytic on a disc $|\lambda|\le\eta_0h$
upon reducing $\eta_0$ if necessary.

\begin{lemma}\label{lem:det}
With $m_o=\mathsf A_o+\ep\mathsf B_o D_o$ one has
\begin{align}
 \mathcal P&=m_oX+\ep\mathsf B_o K_e\omega
           +\Ol(\ep)m_o+\Ol(\ep^2),\label{eq:det}\\
 m_o(0)&=\Ol(\ep^2),\qquad
 m_o(\lambda)=m_o(0)+\lambda(g+O(\lambda)+\Ol(h)).
                                                    \label{eq:mass}
\end{align}
These bounds hold with one $\nu$ derivative. The determinant
and its first two $\nu$ derivatives are bounded by powers of
$\ep^{-1}$ on this disc.
\end{lemma}

\begin{proof}
The first block in $\mathbf f$ is $\Id+\Ol(\ep)$ by
\eqref{eq:fastbc} and \eqref{eq:vector}, so $\mathbf f=\Ol(1)\alpha$.
After elimination the last rows are
\[
 u_e^*\mathbf Z+\Ol(\ep)\alpha,\qquad
 m_o u_o^*\mathbf Z+\ep\mathsf B_o K_e u_o^*e_m\alpha_e+
                                   \Ol(\ep^2)\alpha .
\]
Since $-(u_e^*o_m)(u_o^*e_m)/\det(U_\theta^*H)=\omega$,
restoring the first block determinant proves \eqref{eq:det}.

At $\lambda=0$ the exact derivative $(u',w')$ is odd at both reflection
points. Its slow traces have modulus $q_1$, its fast values and
Robin data are $\Ol(1)$ by \eqref{eq:arc}, and its odd amplitude
is $\sqrt2\,D_\ep(u(0),w(0))$. The odd row therefore gives
$m_o(0)=\Ol(\ep^2)$. For the derivative estimate use
$\mathsf A_o-a_o=\Ol(\ep)$, $\mathsf B_o=\Ol(1)$ on a fixed
disc in $\lambda$. On a disc of radius proportional to $h$,
$D_o=J'(S)/J(S)+\Ol(\sqrt h)$ by \eqref{eq:tr}. Hence Cauchy's
estimate on smaller discs gives $\ep\pa_\lambda D_o=\Ol(h)$.
This proves \eqref{eq:mass}. All bounds used here hold after
one differentiation in $\nu$ by Lemmas~\ref{lem:cut},
\ref{lem:arc} and~\ref{lem:traces}, including
$q_1-q=\Ol(\ep)$. Two such derivatives in the defining rows
and denominator give the polynomial bounds.
\end{proof}

\subsection{Exact dependence on the angle}

The leading expansion \eqref{eq:det} does not by itself resolve
an exponentially small separation. To extract the quadratic
coefficient exactly let $\mathcal M_\lambda$ be the transfer
over one period for \eqref{eq:spec} starting at the left cut
in coordinates $(p,p',z,z')$. We claim
\begin{equation}\label{eq:pal}
 \mathcal P=\mathcal C_\ep(\lambda)\gamma^{-2}
                      \det(\mathcal M_\lambda-\gamma\Id),
\end{equation}
where $\mathcal C_\ep$ is nonvanishing, independent of $\theta$,
analytic on the small disc and real for real $\lambda$.

Indeed write $T_s,T_c$ for transfers over the exterior and
the following spike. Before multiplication of the first rows
by $U_\theta$, the four equations on exterior left and right
Cauchy data $b_L,b_R$ are $Q_L b_L+\gamma^{-1}Q_R b_R=0$
with angle-independent matrices. At $\gamma=1$ their kernel is
exactly $b_L=T_c b_R$ by Lemma~\ref{lem:cut}, so $Q_L$ is
invertible and $Q_R=-Q_LT_c$. If $L_s$ maps the four exterior
coordinates to $b_L$, the matrix is
$Q_L(\Id-\gamma^{-1}T_cT_s)L_s$. Since
$\det U_\theta/\det(U_\theta^*H)=\gamma^2$, this proves
\eqref{eq:pal} with
\begin{equation}\label{eq:C}
                   \mathcal C_\ep=\det Q_L\det L_s/Y_o .
\end{equation}

The order of a zero in $\lambda$ is the temporal algebraic
multiplicity. Indeed a Jordan chain, allowing leading zero
vectors, solves the eigenproblem modulo $(\lambda-\lambda_*)^n$
for a vector polynomial of degree below $n$. The changes
of variables and equations are invertible. Solving the initial
value problem coefficient by coefficient identifies these
polynomials with the kernel of $\mathcal M_\lambda-\gamma\Id$
over the truncated series. Analytic elimination with a pivot
of least order at each stage gives a diagonal matrix with orders
$k_i$, hence kernel dimension $\sum_i\min(n,k_i)$. For large $n$
this equals both the determinant order and the dimension of the
generalized eigenspace of the compact-resolvent operator.

By Liouville's formula $\det\mathcal M_\lambda=1$.
Based at the midpoint the transfer is conjugate to its inverse
by reversal of the derivative signs. Its characteristic polynomial
is reciprocal at every base point. Thus $\mathcal P/\mathcal C_\ep$
is monic quadratic in $2\cos\theta$, with linear coefficient
$-\operatorname{tr}\mathcal M_\lambda$. At $\lambda=0$
translation gives a root at 2, so
\begin{equation}\label{eq:reciprocal}
 \mathcal P(0,\theta)=\mathcal C_\ep(0)
  (2\cos\theta-2)(2\cos\theta-\operatorname{tr}\mathcal M_0+2).
\end{equation}

For pulses with one slow and one fast component, de Rijk
\cite[Proposition 4.1]{dR18} uses the quartic degree in $\gamma$
to exclude a first loss of stability by a stationary Turing
instability at $0<|\theta|<\pi$. The exclusion of a primary
fold at $\theta=0$ also uses the slow Evans function there.
In our family an interior angle can become neutral after
stability has been lost, as the following argument explains.

For any real even nonconstant stationary wave of a two-component
reaction--diffusion system with constant positive diagonal
diffusion, a temporal zero at $0<\theta_*\le\pi$ implies a
positive real eigenvalue at every $0<|\theta|<\theta_*$.
Indeed the reciprocal polynomial at $\lambda=0$ has roots
$2$ and $2\cos\theta_*$ by translation and reflection.
Between them $\gamma^{-2}\det(\mathcal M_0-\gamma\Id)<0$.
For a reaction Jacobian $J_{\rm r}(x)$ we have
\begin{equation}\label{eq:largepositive}
  \gamma^{-2}\det(\mathcal M_\lambda-\gamma\Id)>0
  \qquad(\lambda\in\R,\ \lambda>\sup_x\|J_{\rm r}(x)\|).
\end{equation}
For \eqref{eq:largepositive} replace the even matrix $J_{\rm r}$
by $tJ_{\rm r}$, $0\le t\le1$. Reversibility keeps the normalized
determinant real. Testing the temporal equation against its
eigenfunction excludes a zero throughout this deformation. Each free scalar
transfer contributes $2\cos\theta-2\cosh(L\sqrt{\lambda/D_i})<0$
for diffusivity $D_i$. The product is positive. Continuity in
real $\lambda$ now gives the claim even for a multiple
translation eigenvalue.

\subsection{The cut response and transmission at neutrality}

To distinguish the angular thresholds at $\lambda=0$, we refine
the cut response $jK_e$ and estimate $X$ and the length
derivative near the scalar minimum. We then quantify transmission
across the two slow arcs through $\mathcal C_\ep(0)$.

\begin{lemma}\label{lem:shift}
At $\lambda=0$, in $C^1$ in $a$,
\begin{equation}\label{eq:K}
 jK_e=-(1+h\rh a/d)(t'(a)+h t_1'(a))
             +h\rh Y''(0;a)/(Cd)+\Ol(\ep).
\end{equation}
For $|a-a_*|\le C_0 h$ one has
\begin{equation}\label{eq:fineX}
  X=\rh Ij+\Ol(h),\qquad
  \ell_a=-h^2(\rh I/d+\Ol(h)).
\end{equation}
Moreover $K_m>0$.
\end{lemma}

\begin{lemma}\label{lem:transmit}
Uniformly on \eqref{eq:pin},
\begin{equation}\label{eq:transmit}
 |\mathcal C_\ep(0)|=
 \frac{\ep D_\phi^2\exp(2\sqrt b\,c(q)/q)}
       {4j C I E_e(0)S_o(0)}
       \exp(-2\Sc/\ep)(1+O(N^{-1})).
\end{equation}
For $|a-a_*|\le C_0 h$ the last factor $1+O(N^{-1})$
is $\exp(-2\sqrt h\, S_1+O(h^{2/3}))$ and $S_1>0$.
The logarithmic derivative $\pa_\nu\log|\mathcal C_\ep(0)|$
is bounded by a power of $\ep^{-1}$.
\end{lemma}

We prove Lemma~\ref{lem:shift} in Appendix~\ref{app:shift}
by a Wronskian with translation. Appendix~\ref{app:transmit}
calculates both determinants in \eqref{eq:C}. Each depends
strongly on the position of the cut. Their product retains
the intercept correction of \eqref{eq:spike}.

\section{The count and the fastest growing angle}\label{sec:angles}

We first locate two real roots and determine their signs, including
at the stationary turn. Then we show how the lengths and temporal
slopes at the two angular thresholds determine growth throughout
the interval between them and up to the change of maximizer.

\subsection{The two temporal roots}

Use the real analytic determinant in $\zeta$ given by
\begin{equation}\label{eq:hat}
 \widehat{\mathcal P}(\zeta,\omega;\nu)
       =\frac{N}{gh}\mathcal P(h\zeta/N,\theta),\qquad
 \omega=\sin^2(\theta/2).
\end{equation}
By \eqref{eq:pal} it is a polynomial of degree two in $\omega$.
In particular estimates uniform in angle also bound its angle
coefficients by interpolation at $0,1/2,1$. Equations
\eqref{eq:trlead} and \eqref{eq:det}--\eqref{eq:mass} give
\begin{equation}\label{eq:lim}
 \widehat{\mathcal P}
  =\rh j\zeta\{I+\kappa(\tau\nu+\beta\zeta)\}+O(N^{-1})
\end{equation}
on fixed complex $\zeta$ discs with one $\nu$ derivative.
Choose $R_1$ so that both limiting roots lie in $|\zeta|<R_1/2$.
Rouch\'e's theorem gives two roots in $|\zeta|<R_1$, counted
with multiplicity. There are no more roots in $|\lambda|\le\eta_1 h$
for small fixed $\eta_1$. Indeed \eqref{eq:lim} treats bounded
$\zeta$. If $|\zeta|\to\infty$ in this range, then
$Z=\beta\mu+O(|\mu|^2+1/N)$ implies $|Z|\asymp|\mu|$,
$|X|\asymp N|\mu|$ and $|K_e|=O(|\mu|)$ by \eqref{eq:tr}.
Hence $|m_o|\asymp|\lambda|$ and the remaining terms in
\eqref{eq:det} are $o(|\lambda X|)$. By Proposition~\ref{prop:local}
all other eigenvalues have negative real part.

Write $s_b,p_b$ for the sum and product of the two roots in $\zeta$.
They are real and smooth, and
\begin{equation}\label{eq:factor}
 \begin{aligned}
 \widehat{\mathcal P}&=H_b(\zeta,\omega;\nu)
                            (\zeta^2-s_b\zeta+p_b),\\
 H_b&=\rh j\kappa\beta+O(N^{-1}),\qquad
 s_b=-\frac{I+\kappa\tau\nu}{\kappa\beta}+O(N^{-1}).
 \end{aligned}
\end{equation}
Indeed integration of $\zeta^k\widehat{\mathcal P}_\zeta/
\widehat{\mathcal P}$ on the circle gives the sum and sum of
squares for $k=1,2$ after division by $2\pi\ii$. The quotient
by the monic quadratic has removable singularities and the
stated bound by the maximum principle. Differentiating the
contour integrals for the power sums and the Cauchy integral
for the quotient gives both error bounds in \eqref{eq:factor}
with one $\nu$ derivative by \eqref{eq:lim}.
In particular $H_b>0$ on the real diameter.

For $\theta=0$ we have $\det(\mathcal M_\lambda-\Id)>0$
at $\lambda=hR_1/N$ by \eqref{eq:largepositive} and the
exclusion of intervening zeros. Since
$\widehat{\mathcal P}(R_1,0;\nu)>0$, the nonvanishing factor
has $\mathcal C_\ep(0)/g>0$. Consequently
\begin{equation}\label{eq:AB}
 \widehat{\mathcal P}(0,\omega;\nu)
  =\sqrt h\,\omega(A_\ep+B_\ep\omega),\qquad
 B_\ep=\frac{16N}{g\ep}\mathcal C_\ep(0)>0 .
\end{equation}
The two coefficients here depend on $\nu$. At $\lambda=0$
$\mathsf B_o=1+\Ol(\ep)$ and $m_o=\Ol(\ep^2)$. Subtracting the
angle-independent part of \eqref{eq:det} and interpolating gives
$A_\ep=NK_e/g+\Ol(\ep)$, $B_\ep=\Ol(\ep)$, in $C^1$ in $\nu$.
Thus \eqref{eq:K} implies
\begin{equation}\label{eq:derA}
 A_\ep=-\tau\nu/(gj)+O(N^{-1}),\qquad
 A_\ep'=-t''(a)/(gj)+\Ol(h),\qquad B_\ep'=\Ol(\ep).
\end{equation}

\subsection{Which perturbation first becomes neutral?}

For $\omega>0$ a zero occurs precisely when
\begin{equation}\label{eq:cut}
                  A_\ep(\nu_c)+B_\ep(\nu_c)\omega=0 .
\end{equation}
By \eqref{eq:derA} the left side is strictly increasing in
the unknown and changes sign, also for $\omega=0$. Hence
$\nu_c$ exists uniquely and decreases strictly with $\omega$.
At each cutoff $K_e=\Ol(\ep)$ by \eqref{eq:AB} and its coefficient
estimates. Equation~\eqref{eq:K} yields first $a-a_*=O(h)$
and then
\begin{equation}\label{eq:refined}
      \nu_c=N(hK_m+\Ol(\ep)),\qquad
      \nuE-\nu_c=\frac{-gj}{\tau} B_\ep(\nuE)\omega
                                  (1+\Ol(h)).
\end{equation}
The second assertion uses the mean value theorem in \eqref{eq:cut}
from $\nuE$. Substitution of \eqref{eq:transmit} with its refined
factor gives \eqref{eq:nue} and \eqref{eq:nuc}. For $\omega>0$
the product in \eqref{eq:factor} has the sign of $\nu-\nu_c$.
If negative, one root is positive and one negative. Otherwise
$\nu\ge-o(1)$, so the sum is strictly negative and bounded
away from zero. Since $p_b=O(\sqrt h)$ the roots are real,
both negative for positive product and one simply zero at equality.

At $\omega=0$ translation gives $p_b=0$ identically. Set
\begin{equation}\label{eq:Te}
 T_\ep(\nu)=\widehat{\mathcal P}_\zeta(0,0;\nu)
           =-H_b(0,0;\nu)s_b(0;\nu).
\end{equation}
Then $T_\ep=\rh j(I+\kappa\tau\nu)+O(N^{-1})$ in $C^1$
by \eqref{eq:lim}. At $\nuF$, differentiating the profile
in $a$ at fixed midpoint gives a periodic eigenfunction since
$\ell_a=0$. It is even and $p(0)=-h$. Together with odd
translation it proves semisimplicity by the two-root count.
Thus $T_\ep$ vanishes there, and
\[
 T_\ep=\rh j\kappa\tau(\nu-\nuF)(1+O(N^{-1}))
\]
by its derivative. This proves the co-periodic count.
At $\nuF$ the simple translation expansion \eqref{eq:phase}
fails. The two roots split as
$\zeta_\pm=\pm[-\sqrt h A_\ep(\nuF)/H_b(0,0;\nuF)]^{1/2}
\sqrt\omega+O_\ep(\omega)$, since $s_b=O_\ep(\omega)$.

Away from the turn and at phase loss respectively,
\begin{equation}\label{eq:coeff}
 \Dph=\frac{\ep A_\ep(\nu)}{4N T_\ep(\nu)},\qquad
 \mathcal Q=\frac{\ep B_\ep(\nuE)}{16N T_\ep(\nuE)}
\end{equation}
by \eqref{eq:hat} and \eqref{eq:AB}. The factors $A_\ep$ and
$T_\ep$ vanish simply at $\nuE$ and $\nuF$, respectively.
Integrating \eqref{eq:derA} from $\nuE$ and using
$T_\ep/(\nu-\nuF)=\rh j\kappa\tau(1+O(N^{-1}))$
gives \eqref{eq:D}, with its single
zero at $\nuE$ and pole at $\nuF$.
For the quartic coefficient we need $T_\ep$ more accurately.
At $\omega=0$ the differentiated $\Ol(\ep^2)$ term of
\eqref{eq:det} costs $\Ol(\ep^2/h)$ by Cauchy's estimate.
The term with $\pa_\lambda X$ has the same bound by
\eqref{eq:mass} and \eqref{eq:tr}. Thus
\begin{equation}\label{eq:fineT}
 T_\ep=\pa_\lambda\mathcal P(0,0)/g=X|_{\lambda=0}+\Ol(h),
 \qquad T_\ep(\nuE)=\rh Ij+\Ol(h)
\end{equation}
by \eqref{eq:mass} and \eqref{eq:fineX}. This proves
\eqref{eq:quartic} using Lemma~\ref{lem:transmit}.

Strict diffusive stability for $\nu>\nuE$ follows by compactness
away from the simple band near zero. Indeed the supremum of the
reaction matrix norm bounds the real part from above and the
absolute imaginary part by testing \eqref{eq:operator}. A sequence
approaching the imaginary axis would have a convergent subsequence
in $(\theta,\lambda)$, with spectral limit by resolvent continuity.
Only $(0,0)$ is possible, where \eqref{eq:phase} applies.
Finally \eqref{eq:window} gives \eqref{eq:alg}, while integration
of \eqref{eq:fineX} with \eqref{eq:refined} gives
\eqref{eq:pinlength} and \eqref{eq:exp}. This completes the
proof of Theorem~\ref{thm:angles}.

\subsection{Growth from the two threshold slopes}

Let $\zeta_+\ge\zeta_-$ be the real roots of the monic
quadratic in \eqref{eq:factor}. The larger physical temporal
eigenvalue is $\lambda_+=h\zeta_+/N$. Near $\nuE$ its band
continues from translation through all angles. Fix the reactions
and use $L$ as coordinate on the incoming branch $\nu>\nuF$.
Set
\begin{equation}\label{eq:observed}
 \begin{aligned}
 L_c(\omega)&=2\ell(\nu_c(\omega)),\qquad L_i=2\ell_i,\qquad
 \Delta L=L_\pi-L_{\rm E},\\
 r&=(L-L_{\rm E})/\Delta L,\qquad
 r_c(\omega)=(L_c(\omega)-L_{\rm E})/\Delta L,\\
 v_{\rm E}&=-4\pa_L\Dph(L_{\rm E}),\qquad
 v_\pi=\pa_L\lambda_+(\pi,L_\pi),\qquad
 \mathscr R=v_{\rm E}/v_\pi .
 \end{aligned}
\end{equation}
The slopes are taken in physical time. Two threshold lengths
and these two slopes suffice for an approximation with small
absolute error in units of $v_{\rm E}\Delta L$. For relative
accuracy arbitrarily close to neutrality, we retain the exact
zero $r_c(\omega)$. Fix any $0<\delta<1$ and abbreviate
$e_\delta=\exp(-(2-\delta)\Sc/\ep)$.

\begin{proposition}\label{prop:band}
Both slopes are positive. For bounded $r$ on the incoming branch,
\begin{align}
 \mathscr R&=1+\frac{\beta\sqrt h}{(-g)\rh j^2 I}+\Ol(h),
 &16\mathcal Q&=v_{\rm E}\Delta L(1+O(e_\delta)),\label{eq:ratio}\\
 r_c(\omega)&=\omega+O(e_\delta)\omega(1-\omega),
 &r_c'(\omega)&=1+O(e_\delta),\label{eq:rc}\\
 \lambda_+(\theta,L)&=
 v_{\rm E}\Delta L\,
 \frac{\omega(r-r_c(\omega))}{1+(\mathscr R-1)\omega}
                 (1+O(e_\delta)).\label{eq:reconstruct}
\end{align}
Here $r_c''=O(e_\delta)$. The multiplicative error in
\eqref{eq:reconstruct} is smooth across the zeros and has the
same bound through two $\omega$ derivatives, or one $r$ and
one $\omega$ derivative.
\end{proposition}

\begin{proof}
We expand about $\nuE$ in physical length and estimate the
$\zeta$ derivative of the angular polynomial. Any fixed power
of $\ep^{-1}$ times $\exp(-2\Sc/\ep)$ is $O(e_\delta)$.

\step{1}{The length coordinate}
In the bounded $r$ interval, $\nu-\nuE=O(N\exp(-2\Sc/\ep))$
by \eqref{eq:exp} and \eqref{eq:fineX}. The same bound holds
for $\nu_r$ and its derivative. Set
\[
 \wt A(r)=A_\ep(\nu(r))/B_\ep(\nuE),\qquad
 \wt B(r)=B_\ep(\nu(r))/B_\ep(\nuE).
\]
Then $\wt A(0)=0$, $\wt A(1)=-\wt B(1)$.
The logarithmic derivative in Lemma~\ref{lem:transmit}
gives $\wt B=1+O(e_\delta)$ in $C^1$.

For the differentiated divided difference in Step~3 we need
three derivatives of $\wt A,\wt B$. We first bound three
$\nu$ derivatives of the stationary and trace maps by powers
of $\ep^{-1}$. On the fixed interval of the pullback in
Lemma~\ref{lem:arc}, the highest derivative at each order
satisfies the same invertible linear problem as at first order.
For \eqref{eq:steady} the sources are products of lower
derivatives and derivatives of the coefficients, with linear
Robin data. The two matching parameters have the uniformly
invertible scaled Jacobian of Section~\ref{sub:matching}.
For \eqref{eq:spec} use Lemma~\ref{lem:inverse} with sources,
differentiating the first derivatives of $F_\ep,D_\ep$ up to
three times. Each inverse costs at most a power of $\ep^{-1}$
in unweighted norms by \eqref{eq:couple} and \eqref{eq:dir}.
The spike maps are analytic in their data on fixed neighbourhoods.
Induction and interpolation in $\omega$ therefore give polynomial
bounds also for $A_\ep,B_\ep$ and their first three derivatives.

By \eqref{eq:fineX}, $\pa_r^k\nu=O((\Delta L)^k\ep^{-m_k})$
for $1\le k\le3$ and finite $m_k$. Since
$B_\ep(\nuE)\asymp N\exp(-2\Sc/\ep)$, the chain rule gives
$\pa_r^k\wt A,\pa_r^k\wt B=O(e_\delta)$ for $k=2,3$.
The endpoint values now give $\wt A=-r+O(e_\delta)$ in $C^3$.
Implicit differentiation of $\wt A+\wt B\omega=0$ gives
$r_c'=1+O(e_\delta)$ and $r_c''=O(e_\delta)$. The two exact
endpoints then give \eqref{eq:rc}.

\step{2}{The derivative in $\zeta$}
Set $\mathcal G(\omega)=\widehat{\mathcal P}_\zeta(0,\omega;\nuE)$.
Its quadratic coefficient is $O(e_\delta)$. Indeed the
quadratic coefficient $E(\zeta)$ of $\widehat{\mathcal P}$
at $\nuE$ never vanishes by \eqref{eq:pal} and is bounded
on $|\zeta|\le R_1$ by interpolation in \eqref{eq:lim}.
Since $E(0)=\sqrt h B_\ep(\nuE)$, the Poisson formula applied
to the positive harmonic function $\log(M/|E|)$, for a fixed
upper bound $M$ strictly larger than $\sup|E|$, gives
$|E'(0)/E(0)|\le(2/R_1)\log(M/|E(0)|)=O(\ep^{-1})$.

For the linear coefficient, differentiate \eqref{eq:det} in
$\lambda$ at zero and divide by $g$. The two errors there cost
$\Ol(\ep+\ep^2/h)$ by \eqref{eq:mass} and Cauchy's estimate.
In the angular term $\mathsf B_o(0)=1+\Ol(\ep)$ and
$\mathsf B_o'(0)=\Ol(1)$. By \eqref{eq:tr} on the $\mu$ disc
and $a-a_*=O(h)$ at the phase boundary,
$\pa_\mu K_e=-\beta/j+\Ol(\sqrt h)$ there at $\mu=0$.
Consequently
\begin{equation}\label{eq:Gomega}
  \mathcal G(0)=\rh jI+\Ol(h),\qquad
  \mathcal G(1)-\mathcal G(0)=-\frac{\sqrt h\,\beta}{gj}+\Ol(h).
\end{equation}

\step{3}{The root}
For bounded $r$ the root $\zeta_+$ in \eqref{eq:factor} is
uniformly separated from the other root and, by \eqref{eq:AB},
$\zeta_+=O(\sqrt h B_\ep(\nuE))$. Put
\begin{equation}\label{eq:Hroot}
 H(\omega,r)=\int_0^1
   \widehat{\mathcal P}_\zeta(t\zeta_+,\omega;\nu(r))\dd t .
\end{equation}
Then $H=\mathcal G(\omega)+O(e_\delta)$, including three $\omega$
derivatives and one $r$ derivative with up to two $\omega$
derivatives. Indeed \eqref{eq:AB} and Step 1 bound the derivatives
of the constant term in $\zeta$ by $O(\sqrt h B_\ep(\nuE))$.
Implicit differentiation at the separated root gives the same
bounds up to powers of $\ep^{-1}$ for $\zeta_+$, using the
polynomial derivative estimates and Cauchy's formula.
By \eqref{eq:coeff} the exact equation is
\[
 \lambda_+=-16\mathcal Q\,\omega(\wt A(r)+\wt B(r)\omega)\,
                              \mathcal G(0)/H(\omega,r).
\]
Since $\wt A(r_c)+\wt B(r_c)\omega=0$, we have
\[
 \frac{\wt A(r)+\wt B(r)\omega}{r-r_c}=
 \int_0^1(\wt A'+\omega\wt B')\big(r_c+t(r-r_c)\big)\dd t
 =-1+O(e_\delta).
\]
Step~1 gives the same error bound after two $\omega$ derivatives
or one derivative each in $r,\omega$, including at $r=r_c$.
Since $\pa_\omega\lambda_+(0,L)=-4\Dph(L)$, differentiation
at $(\omega,r)=(0,0)$ and $(1,1)$ gives
\begin{equation}\label{eq:slopes}
 \begin{aligned}
 v_{\rm E}\Delta L&=16\mathcal Q(1+O(e_\delta)),&
 v_\pi\Delta L&=16\mathcal Q\,
       \frac{\mathcal G(0)}{\mathcal G(1)}(1+O(e_\delta)).
 \end{aligned}
\end{equation}
Thus $\mathscr R=\mathcal G(1)/\mathcal G(0)+O(e_\delta)$.
Using \eqref{eq:Gomega} and the bound on the quadratic
coefficient of $\mathcal G$ proves \eqref{eq:ratio}
and \eqref{eq:reconstruct}.
\end{proof}

\subsection{The transition to an antiperiodic maximizer}

An antiperiodic zero and a maximum at the antiperiodic angle
are distinct events. We use \eqref{eq:reconstruct} to measure
the distance between them. For $\nu<\nuE$ write
\[
 \lambda_{\max}=\max_{0\le\theta\le\pi}\sup\re\operatorname{spec}\mcL_\theta
               =\max_{0\le\theta\le\pi}\lambda_+(\theta),
\]
where the equality follows from Theorem~\ref{thm:angles} and
the two-root count. We use $r$ only on the side $\nu>\nuF$ near $\nuE$.

\begin{corollary}\label{cor:max}
On $\nu<\nuE$ there is a unique maximizing angle
$\theta_{\max}\in[0,\pi]$ for $\sup\re\operatorname{spec}\mcL_\theta$.
There is one transition at $\nu_{\rm m}\in(\nuF,\nuP)$, with
$\theta_{\max}=\pi$ precisely for $\nu\le\nu_{\rm m}$. Write
$L_{\rm m}=2\ell(\nu_{\rm m})$. Then
\begin{equation}\label{eq:maxgap}
 \frac{L_{\rm m}-L_\pi}{\Delta L}=\mathscr R+O(e_\delta),\qquad
 \theta_{\max}(L_\pi)=2\arctan(\mathscr R^{-1/4})+O(e_\delta).
\end{equation}
The angular maximum is quadratic except at the transition, where
it is quartic. Write $r_{\rm m}=(L_{\rm m}-L_{\rm E})/\Delta L$,
$\omega_*=\sin^2(\theta_{\max}/2)$, $d_1=\mathscr R-1$.
For $0<r\le r_{\rm m}$ put $u_r=r/(1+\sqrt{1+d_1r})$. Then
\begin{align}
 \omega_*&=u_r(1+O(e_\delta)),\quad
  1-\omega_*=(u_{r_{\rm m}}-u_r)(1+O(e_\delta)),\label{eq:maxrate}\\
 \lambda_{\max}-\lambda_+(\theta,L)
   &=v_{\rm E}\Delta L\,\frac{(\omega-\omega_*)^2}{1+d_1\omega}
                                      (1+O(e_\delta)).\label{eq:deficit}
\end{align}
In particular $\lambda_{\max}=v_{\rm E}\Delta L\,u_r^2(1+O(e_\delta))$.
\end{corollary}

\begin{proof}
First take $0<r\le3$. By Proposition~\ref{prop:band} the normalized
growth $\lambda_+/(v_{\rm E}\Delta L)$ is strictly concave
in $\omega$, with positive derivative at zero. At one, its
derivative times $\mathscr R^2$ is
$r-1-\mathscr R+O(e_\delta)$, also with one $r$ derivative.
This expression changes sign simply and gives the first formula
of \eqref{eq:maxgap}. An interior critical point satisfies
\[
       r-2\omega-(\mathscr R-1)\omega^2
                              =O(e_\delta)(r+\omega).
\]
Here the factor $r+\omega$ follows from \eqref{eq:rc} and the
multiplicative error in \eqref{eq:reconstruct}. The positive root
of the unperturbed equation is $u_r$, comparable to $r$.
Thus $\omega_*=u_r+O(e_\delta)r$. Implicit differentiation
of the critical point equation using the mixed derivative in
Proposition~\ref{prop:band} gives
$\pa_r\omega_*=1/(2\sqrt{1+d_1r})+O(e_\delta)$.
Integration up to $r_{\rm m}$ proves \eqref{eq:maxrate}.
Since $u_1=1/(1+\sqrt{\mathscr R})$ we have \eqref{eq:maxgap}.

The normalized rate differs in $C^2$ by $O(e_\delta)$ from
$f_r(w)=w(r-w)/(1+d_1w)$ with $w=\omega$. For all $v,w\in[0,1]$,
\[
 f_r(v)-f_r(w)-f_r'(v)(v-w)
       =\frac{(1+d_1r)(v-w)^2}{(1+d_1v)^2(1+d_1w)} .
\]
At $v=\omega_*$ the exact derivative vanishes and
$(1+d_1v)^2=1+d_1r+O(e_\delta)$. Taylor's integral remainder
therefore gives \eqref{eq:deficit}, even arbitrarily near
the maximum. Use $w=0$ for the formula for $\lambda_{\max}$.
At the transition $\pa_\omega^2\lambda_+<0$ while
$1-\omega\sim(\pi-\theta)^2/4$, giving the quartic maximum.
For $r_{\rm m}<r\le3$ the derivative at $\omega=1$ is positive,
so the deficit is linear to leading order in $1-\omega$.

To exclude further transitions differentiate \eqref{eq:det}
by polynomial interpolation after the scaling \eqref{eq:hat}.
The angle-independent leading term drops out and
\begin{equation}\label{eq:anggrad}
 \widehat{\mathcal P}_\omega=
   \sqrt h\left(-\frac{\tau\nu+\beta\zeta}{gj}+O(N^{-1})\right)
\end{equation}
by \eqref{eq:trlead}, including $\zeta$ derivatives on smaller
discs. The two errors of \eqref{eq:det} cost $\Ol(h)$ inside
the parentheses. For $\nu\le-c$ with $c>0$ fixed and $\omega>0$,
the larger root is simple and positive. By \eqref{eq:factor},
$\tau\nu+\beta\zeta_+=\max(\tau\nu,-I/\kappa)+o(1)$ uniformly.
Thus $\widehat{\mathcal P}_\omega<0$ at the root, where
$\widehat{\mathcal P}_\zeta>0$, so growth increases strictly to
$\omega=1$.

For $-c\le\nu\le\nuE$ with $c$ sufficiently small the two
roots stay separated. Use $H$ from \eqref{eq:Hroot} with
$\nu$ in place of $\nu(r)$, now as a function of $(\omega,\nu)$.
It is bounded below by a positive constant and $H_\omega=O(\sqrt h)$
by \eqref{eq:anggrad} and implicit differentiation. Thus
\[
  \lambda_+=\frac{\ep B_\ep}N\,\frac{\omega(\chi_1-\omega)}{H},
                      \qquad \chi_1=-A_\ep/B_\ep .
\]
At $r=3$, $\chi_1=3+O(e_\delta)$. As $\nu$ decreases further
it stays above $5/2$, since
$\chi_1'=-(A_\ep'+\chi_1 B_\ep')/B_\ep<0$ at any contact
with $5/2$ by \eqref{eq:derA}. Hence $\lambda_+$ is strictly
increasing in $\omega$, also with positive derivative at one.
Theorem~\ref{thm:angles} excludes any competing spectral value.
\end{proof}

In particular $\theta_{\max}(L_\pi)=\pi/2-
\beta\sqrt h/(4(-g)\rh j^2 I)+\Ol(h)$.

\paragraph{A circle of $n$ cells.}
One cell permits only $\theta=0$. For $n\ge2$ the distinct values
of $\omega$ are
$w_i=\sin^2(\pi i/n)$, $0\le i\le\lfloor n/2\rfloor$,
by the discrete Fourier transform in the cell index. As $r$
increases from zero to three the maximizing index passes through
these indices in order. The switch from $i$ to $i+1$ occurs at
\begin{equation}\label{eq:grid}
  r_{i,i+1}=(w_i+w_{i+1}+d_1 w_iw_{i+1})(1+O(e_\delta))
\end{equation}
uniformly in $n$, with $r_{0,1}=r_c(w_1)$ exactly.
Indeed for $v<w$ the divided difference of $f_r$ is
\[
 \frac{r-v-w-d_1vw}{(1+d_1v)(1+d_1w)} .
\]
For the normalized rate the error is $O(e_\delta)(r+w)$
by \eqref{eq:reconstruct} and its $\omega$ derivative on
$0\le r\le3$. The mixed derivative estimate bounds the
$r$ derivative of the error by $O(e_\delta)$. Thus each adjacent difference
has one simple zero given by \eqref{eq:grid}. They occur in
strict order by strict concavity, even when the errors in
their locations exceed their spacing. At the first switch
a nonzero mode ties translation, and it grows immediately
afterwards. For smaller $\nu$ beyond $r=3$ the last index
continues to maximize by the strict increase just proved.

Figure~\ref{fig:angles} shows the limit of
$\lambda_+/(v_{\rm E}\Delta L)$, namely $\omega(r-\omega)$,
through its sign and its maximizers on $0\le\theta\le\pi$.
The dashed curves in panel (a) are the zeros. At $r=1$ the
antiperiodic mode is neutral and the fastest angle is $\pi/2$
(open circle). The maximum reaches $\pi$ at $r=2$.
In panel (b) the six-cell switches occur at $1/4,1,7/4$
in the limit. Both endpoints at each switch are included.
For finite $\ep$ the shifts are given by \eqref{eq:maxgap}
and \eqref{eq:grid}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/article/angle-selection.pdf}
\caption{Limiting growth and maximizing angles on the line and on six cells.}
\label{fig:angles}
\end{figure}

\paragraph{Evolution in the simple band.}
The same slopes describe spreading over many cells. Let $T_d$ be minus one quarter of the
second difference on $\ell^2(\Z)$, with symbol $\omega$.
Identify coefficients of measurable unit eigenvectors in the
simple band with the Fourier transform of a sequence. On this
invariant subspace the evolution at time $s/(v_{\rm E}\Delta L)$
differs in operator norm by $O(e_\delta)$ from
\[
        \exp\!\left(s\,T_d(r-T_d)
                    (\Id+(\mathscr R-1)T_d)^{-1}\right)
\]
for bounded $s\ge0$ and bounded $r$. Indeed \eqs{eq:rc}{eq:reconstruct}
give an $O(e_\delta)$ error in replacing the Fourier exponent
by $E=s\omega(r-\omega)/(1+(\mathscr R-1)\omega)$. For $r\le0$,
$|r-\omega|\ge\omega$ so \eqref{eq:rc} gives an error bounded
by $C e_\delta|E|$ for every $s\ge0$. The operator bound then
holds for all such $s$ since $x\e^{-x/2}$ is bounded for $x\ge0$.

\subsection{Fixed wavenumber and retained logarithms}

For comparison with computations it is useful to retain the
full $R_N$ in \eqref{eq:length}. Write $a_i=a_*+\nu_i/N$
for $i={\rm E},\pi,{\rm F}$ and let $a_{\rm F}^0$ be the
critical point of $R_N$ near $a_*$. It is unique there since
$R_N'(a_*)=-\rh I$ and $R_N''/N\to-\rh\kappa t''$. We have
\begin{align}
 \lF-\lE&=\frac{h^2}{d}\big[R_N(a_{\rm F}^0)-R_N(a_*+hK_m)\big]
                  +O(h^{2+1/4}/N),\label{eq:retained}\\
 \Dph&=\frac{\ep}{4(-g)j^2}
      \frac{t'(a)-t'(a_{\rm E})}{R_N'(a_{\rm F})-R_N'(a)}
                      (1+O(h^{1/4})),\quad a\ne a_{\rm F}.
                        \label{eq:retainedD}
\end{align}
Indeed \eqref{eq:length} gives $a_{\rm F}-a_{\rm F}^0=
O(h^{1/4}/N)$ and \eqref{eq:refined} gives
$a_{\rm E}-a_*-hK_m=\Ol(\ep)$. The derivative $R_N'$ is
bounded in the window and the difference of the errors in
\eqref{eq:length} gains $1/N$ there. Also $T_\ep=-jR_N'(a)
+\Ol(\sqrt h)$ in $C^1$ in $\nu$ by \eqref{eq:fineT} and
\eqref{eq:tr}. Subtract at $\nuF$ and integrate \eqref{eq:derA}
from $\nuE$ in \eqref{eq:coeff} to obtain \eqref{eq:retainedD}.

For the unperturbed Brusselator fix the physical wavenumber $k$
and vary $B$ near a fixed $B_0\in(1,1.2]$. For $k$ near
$\pi/\ell_0(B_0)$ we seek the local thresholds $B_i(k)$ from
$\ell_i(B_i(k))=\pi/k$, $i={\rm E},\pi,{\rm F}$.
In \eqref{eq:slowintegral}
use $t=2\sqrt{A(m-w)}/b$ and put $H_0(t)=4(t-\log(1+t))/t^2$,
$H_0(0)=2$. Then
\[
 \begin{aligned}
 \ell_0&=\frac b{A\sqrt2}\int_0^1(1-H_0/b)^{-1/2}\dd t,\\
 \ell_0'(B)&=\frac1{A\sqrt2}\int_0^1
                       (1-H_0/b)^{-3/2}(1-3H_0/(2b))\dd t<0 .
 \end{aligned}
\]
The factors in the last integrand vary oppositely with $H_0$,
so the integral is at most the product of their integrals by
integration of pairwise differences. Here $H_0\le2$ and
$\int_0^1H_0=4(2\log2-1)>2b/3$ for our range.

We justify differentiation at fixed $\nu$, allowing a small
neighbourhood of $B_0$ by the \hyperlink{spike.cont}{continuation}
after Lemma~\ref{lem:core}. The midpoint data vary smoothly by
the dilation in Section~\ref{sub:sign}, the slow arc by the
square-root coordinate in Section~\ref{sub:slow}, and the spike
by its analytic construction. In the pullback of Lemma~\ref{lem:arc}
allow a small fixed change in $S$, translating near the cut
and leaving the first third fixed. Near zero
$\pa_B a_\ep=O(h+s)$, $\pa_B c_\ep=O(1)$ at the trial.
Thus differentiating the scalar inverse preserves the weights
in \eqref{eq:scalar}. At the other end the differentiated Robin
residual stays $\Ol(\ep)$ since $U(\ell_0(B),B)=A/b$.
For scalar sources of size $O(E_r W_b)$ there, first set $Z_l=0$.
As in \eqref{eq:atten}, the weighted contraction gives
$|p|_{s,2}=O(E_rW_b)$, hence an $O(\ep E_r)$ contribution
to the slow integral. In particular $h^2p'(0)=O(h E_rW_b(0))$.
The nonzero derivative in $Z_l$ in the proof of \eqref{eq:dir}
bounds the change in $Z_l$ needed for even symmetry by the
same exponentially small quantity. Derivatives of the principal part occur
away from the ends and cost $O(1)|p|_{s,2}$. The slow kernel
derivatives cost $O(x-y)$ for $y\le x$ and $O(1)$ after one
spatial derivative. Hence the contraction bounds persist,
including for a mixed derivative with $a$. Differentiate the
subtracted leading functions as well in \eqref{eq:dir},
\eqref{eq:tracearc} and \eqref{eq:forcing}. The primitive
estimates persist since $\pa_B(1/a_0)=O(1/s)$ with derivative
$O(1/s^2)$. This gives the same error orders up to logarithms
in $\Ol$ terms, also for the true coefficients by \eqref{eq:arc}.

Differentiating $\ell_\nu(\nuF,B)=0$ in \eqref{eq:window}
gives $\pa_B\nuF=O(1)$ by the nonzero scaled curvature.
For $\nuE,\nuP$ differentiate \eqref{eq:cut} at $\omega=0,1$.
Interpolation in \eqref{eq:det} gives
$A_\ep=-Nt'(a)/(gj)+\Ol(\sqrt h)$, $B_\ep=\Ol(\ep)$,
also with a $B$ derivative at fixed $\nu$.
Since $t'(a_*(B),B)=0$ identically, $Nt'(a_*(B)+\nu/N,B)$
has bounded $B$ derivative. Thus \eqref{eq:derA} gives
$\pa_B\nuE,\pa_B\nuP=O(1)$.
Now $\ell_i'(B)=\ell_0'(B)+O(\ep)$, so the local inverses
exist. For $i=\pi,{\rm F}$ the mean value theorem
gives
\[
 B_i(k)-B_{\rm E}(k)=
 \frac{\ell_i(B_{\rm E}(k))-\lE(B_{\rm E}(k))}
      {-\ell_0'(B_{\rm E}(k))}\,(1+O(\ep)).
\]
Thus $B_{\rm E}<B_\pi<B_{\rm F}$. In the exponential separation
the action is evaluated at $B_{\rm E}(k)$. Here $B_{\rm F}(k)$
lies above $B_T=(1+\ep A)^2$ for small $\ep$, since $B_0$
stays away from $1$. The same symbol in
\cite[Section 9, Figure 24]{JDKV} denotes a proposed lower fold
below $B_T$.

\section{Nonlinear evolution on the line}\label{sec:evolution}

We fix a sufficiently small $\ep$ in this section. On the
diffusively stable side a bounded initial perturbation can
produce a bounded displacement. At the phase boundary localized
data produce a displacement governed to leading order by a
nonlinear fourth-order equation. On the unstable side the
transition of Corollary~\ref{cor:max} changes the time of
departure from the family of translates. Smallness and decay
constants in all these statements may depend on $\ep$.

\subsection{Bounded perturbations and the critical band}

Fix a wave with $\nu>\nuE$. Sufficiently small real data $v_0$
in the space $C_{\rm ub}$ of bounded uniformly continuous
functions give a global solution
$\U_v$ with initial value $\U+v_0$ and a phase displacement
$\gamma$ such that
\[
  \|\U_v(t)-\U\|_\infty+\|\gamma(t)\|_\infty+
  \sqrt{1+t}\,\|\U_v(t)-\U(\cdot+\gamma(\cdot,t))\|_\infty
                          \le C_{\ep,\nu}\|v_0\|_\infty .
\]
This is the estimate of de Rijk
\cite[Theorem 1.3, Corollary 1.4 and Remark 1.5]{dR24}.
Use the period-one profile $\U(L\,\cdot)$ with wavenumber $1/L$
and temporal frequency zero, and multiply the phase by $L$.
The diffusion matrix is positive
definite, the kinetics smooth and the wave smooth and nonconstant
as required in (H1). Conditions (D1)--(D3) are absence of nonzero
spectrum in the closed right half-plane, the diffusive bound and
simplicity at zero, all given by Theorem~\ref{thm:angles}.
The spectrum on $C_{\rm ub}$ is the same union of Bloch spectra.
A Floquet multiplier of modulus one gives a bounded eigenfunction.
If there is no such multiplier,
iteration in the contracting directions forward and expanding
directions backward gives a bounded inverse by variation of
constants over successive periods. The quadratic spectral bound
degenerates as $\nu\downarrow\nuE$. The cited result gives
neither a common data radius nor a common constant up to $\nuE$.

For localized data we take $\nu\in[\nuE,\nuE+\eta]$ with
$\eta>0$ sufficiently small at fixed $\ep$.
In this section write $\mathsf D$ for the
diffusion matrix and $\mathsf F$ for the vector of reactions.
Use $D,Q$ for the physical coefficients at each wave,
\begin{equation}\label{eq:rate}
 \lambda_0(k)=\lambda(kL)=-Dk^2-Qk^4+O_\ep(k^6),\qquad
 D=L^2\Dph\ge0,\quad Q>0 .
\end{equation}
Here $k$ denotes physical Fourier frequency. We have
$Q=L^4\mathcal Q$ at $\nuE$ by \eqref{eq:quartic}. Simplicity
and compactness give a common neighbourhood of zero with this
expansion and $Q$ bounded below. All remaining spectrum, including
that of the other angles, has a uniform negative upper bound on
its real part by the argument following \eqref{eq:fineT}, after
rescaling cells to length one.

Let $\varsigma$ denote the relative change in wavenumber from
the wave $\U$. For $\varsigma$ near zero, let $U_\varsigma$
be the nearby even $L$-periodic solution of
\begin{equation}\label{eq:stretch}
        (1+\varsigma)^2\mathsf D U_\varsigma''+\mathsf F(U_\varsigma)=0,\qquad U_0=\U .
\end{equation}
These profiles exist by the implicit function theorem since the
even periodic linearization has index zero by ellipticity
and its kernel is trivial by oddness of translation.
Let $D(\varsigma)$ denote the physical diffusivity for $U_\varsigma((1+\varsigma)x)$
and put
\[
        \alpha=\tfrac12 D'(0),\qquad b_t=t^{1/4}+\sqrt{Dt}.
\]
The real periodic adjoint eigenfunction $\Phi$ at zero is
normalized by $L^{-1}\int_0^L\Phi^t\U'=1$.
We use $\widehat v(k)=\int_{\R}\e^{-\ii kx}v(x)\dd x$ and
the kernel $\widehat K(k,t)=\exp(-t(Dk^2+Qk^4))$.

\begin{theorem}\label{thm:critical}
Fix sufficiently small $\ep>0$. For $\nu\in[\nuE,\nuE+\eta]$
and real data with
$\delta_0=\|v_0\|_{H^1(\R)}+\|v_0\|_{L^1(\R)}$ sufficiently small,
the solution $\U_v$ exists globally and
\begin{equation}\label{eq:asymptotic}
 \|\U_v(t)-\U\|_\infty\le C_\ep\delta_0/b_{1+t},\qquad
 \U_v(x,t)=\U(x)+\U'(x)\Psi(x,t)+o(b_t^{-1})
\end{equation}
uniformly in $x$. The effective mass $m_0$ defined by
\eqref{eq:effective} includes the time integral of the projected
remainder and satisfies $m_0=\int_{\R}\Phi^t v_0+O_\ep(\delta_0^2)$.
With this mass, $\Psi$ is the unique small solution of
\begin{equation}\label{eq:mild}
 \Psi(t)=m_0 K(t)+\alpha\int_0^t
                    \pa_x K(t-s)*\Psi_x(s)^2\dd s
\end{equation}
in the norm $\sup_{t>0}\sum_{j=0}^1 b_t^{j+1/2}\|\pa_x^j\Psi(t)\|_2$.
The data radius and the constant $C_\ep$ in \eqref{eq:asymptotic}
are uniform on this closed interval. The asymptotic formula is
for each fixed wave. For fixed $D>0$, $\Psi$ can be replaced by
$m_0(4\pi Dt)^{-1/2}\exp(-x^2/(4Dt))$.
For $D=0$, $\Psi(x,t)=t^{-1/4}\Psi(x/t^{1/4},1)$.
If $m_0\ne0$ at this boundary, the profile $\Psi(\cdot,1)$
is asymmetric under reflection about zero and the rate $t^{-1/4}$
is sharp.
\end{theorem}

The differential equation for \eqref{eq:mild} is
$\Psi_t=D\Psi_{xx}-Q\Psi_{xxxx}+\alpha\pa_x(\Psi_x^2)$
with initial mass $m_0$ at zero. Its coefficients at the phase
boundary are related to the gap by
\begin{equation}\label{eq:alpha}
 \alpha=\frac{L^3 v_{\rm E}}8
  =\frac{L^3d\ep\tau}{16h^2(-g)\rh^2j^2 I^2}(1+\Ol(h)),\qquad
 \frac Q\alpha=\frac L2 L_c'(0)=\frac{L\Delta L}2(1+O(e_\delta)).
\end{equation}
Indeed $D(\varsigma)=(L/(1+\varsigma))^2\Dph(L/(1+\varsigma))$.
The first formula follows from \eqref{eq:observed},
\eqref{eq:coeff}, \eqref{eq:derA}, \eqref{eq:fineT} and
\eqref{eq:fineX}. Differentiating the zero of
$\lambda_+/\theta^2$ in $\omega$ gives
$\pa_L\Dph\, L_c'(0)=-4\mathcal Q$, and \eqref{eq:rc}
gives the last estimate. In particular $\alpha>0$.

\subsection{Coordinates for the displacement}

We prove Theorem~\ref{thm:critical}. We include three spatial
derivatives in a local approximation by the profiles
\eqref{eq:stretch}. As a result, the linear forcing of the
remaining modes starts at four derivatives. We identify the
quadratic term with three derivatives and estimate the rest.

A dot denotes differentiation in $\varsigma$ and a prime on a profile
denotes a spatial derivative. The cell operator
$\mathcal T_\varsigma(z)=\mathsf D((1+\varsigma)\pa_x+z)^2+\mathsf F'(U_\varsigma)$
has a simple eigenvalue $D(\varsigma)z^2+O(z^4)$ near zero. Indeed
$z=\ii k$ uses physical frequency. Normalize the corresponding
right eigenfunction against the odd adjoint eigenfunction at
zero to have the same pairing as $U_\varsigma'$. Its expansion is
\[
        U_\varsigma'+z\dot U_\varsigma+z^2V_{2,\varsigma}+z^3V_{3,\varsigma}+O(z^4).
\]
The first correction is even by reflection and equals $\dot U_\varsigma$
by differentiation of \eqref{eq:stretch}. With $L_\varsigma=\mathcal T_\varsigma(0)$
the next two equations are
\begin{equation}\label{eq:V}
 \begin{aligned}
 L_\varsigma V_{2,\varsigma}&=(D(\varsigma)\Id-\mathsf D)U_\varsigma'-2(1+\varsigma)\mathsf D\dot U_\varsigma',\\
 L_\varsigma V_{3,\varsigma}&=(D(\varsigma)\Id-\mathsf D)\dot U_\varsigma-2(1+\varsigma)\mathsf D V_{2,\varsigma}' .
 \end{aligned}
\end{equation}

Choose $k_0>0$ small with $3k_0<2\pi/L$ and
$\lambda_0(k)\le-c(Dk^2+k^4)$ on $|k|\le k_0$.
On the subspace $H$ of $L^2(\R)$ with this Fourier support
let $\Lambda$ be the multiplier by $\lambda_0(k)$ and set
\[
     \mcB\psi=\U'\psi+\dot U_0\psi'+V_{2,0}\psi''+V_{3,0}\psi''' .
\]
Here $\psi$ denotes the displacement. Use the periodic left
eigenfunction $\chi(k,x)$ of $\mathcal T_0(\ii k)$ as a row,
normalized so that its cell average against the cubic truncation
of the right eigenfunction is one. At $k=0$, $\chi=\Phi^t$.
Define $P$ into $H$ by
\begin{equation}\label{eq:P}
       \widehat{Pv}(k)=\int_{\R}\e^{-\ii kx}\chi(k,x)v(x)\dd x,
                          \qquad |k|\le k_0 .
\end{equation}
This acts boundedly on $L^2$ by the Bloch transform and takes
$L^1$ data to continuous Fourier values on the cut bounded by
$C\|v\|_1$. It preserves reality by conjugation. Separation of
the translates by $2\pi/L$ gives $P\mcB=\Id$ by normalization.
For the line operator $\mcL=\mathsf D\pa_x^2+\mathsf F'(\U)$
one has $P\mcL=\Lambda P$ on its domain.

On $\ker P$,
\begin{equation}\label{eq:complement}
 \|\e^{t\mcL}v\|_{H^1}\le C(1+t^{-1/2})\e^{-ct}\|v\|_2
\end{equation}
and the singular factor drops out with $H^1$ norm on the right.
We give the semigroup estimates also used for instability.
On periodic cells the
diagonal heat series gives bounded $L^2$ evolution and
$O(t^{-1/2})$ smoothing to $H^1$ for $0<t\le2$, also on a
bounded complex neighbourhood of the real angles. Iterating
variation of constants with the bounded reaction matrix gives
analytic dependence and the same bounds. Indeed the $L^2$
iterates are bounded by $C^{n+1}t^n/n!$, and one more convolution
with $t^{-1/2}$ gives smoothing. On $H^1$ use boundedness of
the reaction multiplier there. The adjoint has the same estimates.

The cell time-one operator is compact. Each generalized
eigenspace for a nonzero eigenvalue is finite dimensional
and invariant under the evolution, which there is the matrix
exponential of its generator. Hence the spectral bound on a complement gives
the corresponding radius bound after exponentiation. On the two
closed angle ranges inside and outside the cut, omitting the
simple band in the first, the radii are uniformly below one.
Extend the restricted operator by zero on any omitted space.
Resolvent integration on a circle of radius less than one
enclosing the spectrum gives exponential bounds for the powers,
uniformly by continuity and compactness after rescaling cells.
Endpoint smoothing and Plancherel prove \eqref{eq:complement}.

For $\psi\in H$ real, write $y=x+\psi$, $\varsigma=\psi_x$, $b=\psi_{xx}$,
$c_3=\psi_{xxx}$ locally. Put
\begin{equation}\label{eq:chart}
 \mathcal W(\psi)=U_\varsigma(y)+V_{2,\varsigma}(y)b+V_{3,\varsigma}(y)c_3
                  =\U+\mcB\psi+N_1(\psi).
\end{equation}
Every fixed derivative of $\psi$ is bounded in $L^2$ and
$L^\infty$ by $C\|\psi\|_2$. Hence $N_1$ is smooth into
$H^2\cap L^1$ with norm $O(\|\psi\|_2^2)$ by Taylor expansion.
Solve $\psi_0=P(v_0-N_1(\psi_0))$ by contraction and set
$r_0=\U+v_0-\mathcal W(\psi_0)$. Then $Pr_0=0$ and
$\|\psi_0\|_2+\|\widehat\psi_0\|_\infty+\|r_0\|_{H^1}\le C\delta_0$
by \eqref{eq:P}.

Write $\U_v=\mathcal W(\psi)+r$, $Pr=0$, where $r$ now denotes
the remainder. Define
\[
 \begin{aligned}
 S&=\mathsf D\pa_x^2\mathcal W+\mathsf F(\mathcal W)
                              -\mathcal W'(\psi)[\Lambda\psi],\\
 n&=\mathsf F(\mathcal W+r)-\mathsf F(\mathcal W)-\mathsf F'(\U)r .
 \end{aligned}
\]
Applying $P$ and $\Id-\mcB P$ gives, for $\psi_t=\Lambda\psi+h_1$,
\begin{equation}\label{eq:chartflow}
 \begin{aligned}
 (\Id+P N_1'(\psi))h_1&=P(S+n),\\
 r_t&=\mcL r+(\Id-\mcB P)(S+n-N_1'(\psi)h_1).
 \end{aligned}
\end{equation}
The first operator is invertible by a Neumann series. The
resulting sources are smooth from a small ball of $H\times H^1$
to $H\times L^2$ by Sobolev embedding. The integral equations
are locally contractive by \eqref{eq:complement}, preserve
$Pr=0$ and continue while the ball condition holds.
Conversely they give the original mild equation by variation
of constants for the differentiable $H^2$-valued function
$\mathcal W(\psi)-\U$.

\subsection{The quadratic term and decay estimates}

Let $w_t=b_{1+t}$. On an initial time interval take $X,Y$ to
be the suprema of
\[
       \sum_{j=0}^4 w_t^{j+1/2}\|\pa_x^j\psi\|_2,\qquad
                       w_t^{9/2}\|r\|_{H^1},
\]
respectively, and suppose $Z=X+Y$ small. With $w=w_t$,
$\|\pa_x^j\psi\|_\infty\le CX w^{-j-1}$ for $0\le j\le3$ by
$\|v\|_\infty^2\le2\|v\|_2\|v'\|_2$. The Fourier cut and
\eqref{eq:rate} bound fixed derivatives of order at least four
and fixed derivatives of $(\Lambda-D\pa_x^2)\psi$ in both
norms by $CX w^{-9/2}$.

We claim
\begin{equation}\label{eq:source}
 \begin{aligned}
 S&=(\mcL\mcB-\mcB\Lambda)\psi+2\alpha\U' \varsigma b+S_6,\\
 \|S_6\|_1+\|n\|_1&\le C Z^2 w^{-5},\qquad
 \|S_6\|_2+\|n\|_2\le C Z^2 w^{-11/2}.
 \end{aligned}
\end{equation}
First substitute $Db$ for $\Lambda\psi$. By \eqref{eq:stretch},
\[
 \mathsf D\pa_x^2 U_\varsigma(y)+\mathsf F(U_\varsigma(y))=
 \mathsf D\big((U_\varsigma'+2(1+\varsigma)\dot U_\varsigma')b+
                  \dot U_\varsigma c_3+\ddot U_\varsigma b^2\big)
\]
with profiles on the right evaluated at $y$. The extra terms
linear in $b,c_3$ from \eqref{eq:chart} are
$(L_\varsigma V_{2,\varsigma})b+2(1+\varsigma)\mathsf D V_{2,\varsigma}'c_3+(L_\varsigma V_{3,\varsigma})c_3$.
Using \eqref{eq:V} and subtracting $\mathcal W'(\psi)[Db]$
leaves
\[
             (D(\varsigma)-D)(U_\varsigma'(y)b+\dot U_\varsigma(y)c_3)
\]
up to products of two factors $b,c_3$ or terms containing
a derivative of order at least four. The leading part is
$2\alpha\U'\varsigma b$ with error bounded by
$C(|\varsigma|(|\varsigma|+|\psi|)|b|+|\varsigma c_3|)$. After removal of the linear
part, coefficients of the higher derivatives contain another
factor bounded by $C(|\psi|+|\varsigma|+|b|+|c_3|)$. This holds also
on restoring $(\Lambda-D\pa_x^2)\psi$. Taking two factors
in $L^2$ for the first bound and one for the second proves
\eqref{eq:source}, since $|n|\le C(|\mathcal W-\U|+|r|)|r|$.
The exact linear part has $L^2$ norm at most $CX w^{-9/2}$
by the eigenfunction expansion through degree three, and
$P(\mcL\mcB-\mcB\Lambda)=0$.

Thus $\|h_1\|_2\le C Z^2w^{-9/2}$ by \eqref{eq:chartflow} and
$\|\varsigma b\|_2\le CX^2w^{-9/2}$. The derivatives of $h_1$ up to
order three have the same $L^2$ bound, and in $N_1'(\psi)h_1$
each has a coefficient bounded by $C(|\psi|+|\varsigma|+|b|+|c_3|)$.
Consequently $E=S_6+n-N_1'(\psi)h_1$ satisfies
\begin{equation}\label{eq:error}
       \|E\|_1\le CZ^2w^{-5},\qquad
       \|E\|_2\le CZ^2w^{-11/2}.
\end{equation}
Since $2\varsigma b=\pa_x(\psi_x^2)$ has Fourier support in $[-2k_0,2k_0]$
and $3k_0<2\pi/L$, only the mean of the periodic factor
contributes on the cut. Thus
\begin{equation}\label{eq:scalarevolution}
 \widehat h_1(k)=\alpha\ii k\,m(k)\widehat{\psi_x^2}(k)
                   +\widehat{PE}(k),\qquad
 m(k)=L^{-1}\int_0^L\chi(k,x)\U'(x)\dd x,\qquad m(0)=1 .
\end{equation}

By \eqref{eq:complement} the bound on the source of $r$
gives $Y\le C(\delta_0+X+Z^2)$, using
$w_t/w_s\le(1+t-s)^{1/2}$ for $s\le t$. For $S_0(t)=\e^{t\Lambda}$
on $H$, Plancherel gives
\begin{equation}\label{eq:kernel}
 \|\pa_x^j S_0(t)v\|_2\le C_j\min\big(
      w_t^{-j}\|v\|_2,\ w_t^{-j-1/2}\|\widehat v\|_\infty\big),
\end{equation}
also with multiplier $m$ included. Indeed for $t\ge1$ set
$k=\xi/b_t$ in \eqref{eq:rate}. At least one of
$Dt/b_t^2,t/b_t^4$ is bounded below, giving a uniform Gaussian
majorant for $|\xi|\ge1$. For shorter times use the bounded cut.

The initial term costs $C\delta_0$ in $X$. For $t\ge2$ and
$0\le s\le t/2$ use the second bound in \eqref{eq:kernel}
with an extra derivative for the quadratic term. Here
\[
 \int_0^{t/2}\|\psi_x(s)^2\|_1\dd s
       \le CZ^2\int_0^{t/2} w_s^{-3}\dd s\le CZ^2w_t,\qquad
 \int_0^\infty w_s^{-5}\dd s\le C.
\]
For $t/2\le s\le t$ use the first bound in \eqref{eq:kernel}.
When $j=0$ the $L^2$ estimate on $h_1$ suffices since $t\le w_t^4$.
For $1\le j\le4$, put one derivative on $\varsigma b$, using
$\|\pa_x(\varsigma b)\|_2\le CZ^2 w_t^{-11/2}$. The time integral of
$w_{t-s}^{-p}$ here is bounded by $C_p w_t^{4-p}$ for
$0\le p<4$ and $C\log(2+t)$ for $p=4$, by
$w_u\ge(1+u)^{1/4}$. Take $p=j-1$ for $\varsigma b$ and $p=j$ for
$PE$ in \eqref{eq:error}. Thus all sources cost $O(Z^2)$
in $X$, including bounded times.

Combining $X\le C(\delta_0+Z^2)$ with the estimate for $Y$
gives $Z\le C_1(\delta_0+Z^2)$. Continuity yields $Z=O(\delta_0)$
globally. From \eqref{eq:chart},
\begin{equation}\label{eq:displace}
  \|\U_v(t)-\U-\U'\psi(t)\|_\infty\le C\delta_0 w_t^{-2},
\end{equation}
which proves the bound in \eqref{eq:asymptotic}.

\subsection{The limiting displacement}

Integrating the displacement equation at Fourier frequency
$k=0$ removes the derivative of the square. The effective mass is
\begin{equation}\label{eq:effective}
 m_0=\widehat\psi_0(0)+\int_0^\infty\widehat{PE(s)}(0)\dd s .
\end{equation}
Convergence and the stated expansion follow by \eqref{eq:P},
\eqref{eq:error} and $\|N_1(\psi_0)\|_1=O(\delta_0^2)$.
For $j=0,1$ put $p_j=j+3/2$. Scaling the kernel and splitting
at $t/2$ give
\begin{equation}\label{eq:betaconv}
 \|\pa_x^{j+1} K(t)\|_2\le C b_t^{-p_j},\qquad
 \int_0^t b_{t-s}^{-p_j}b_s^{-3}\dd s\le C b_t^{-j-1/2}.
\end{equation}
Indeed $\int_0^{t/2}b_s^{-p}\dd s\le C_p b_t^{4-p}$ for
$0\le p<4$ by $b_s\ge s^{1/4}$. The same scaling gives
$\|\pa_x^jK(t)\|_2\le C b_t^{-j-1/2}$. By Cauchy--Schwarz
in space, the bilinear integral in \eqref{eq:mild} is bounded
in the stated norm. Contraction gives the unique small solution
of norm $O(\delta_0)$. It has mass $m_0$ since
$\|\pa_x K(t)\|_1\le C b_t^{-1}$ by rescaling and two integrations
by parts, and $\int\pa_x K=0$. The integral term tends to
zero in distributions at time zero by transferring the derivative
to a smooth test function and integrating $s^{-3/4}$.

In the time integral of \eqref{eq:scalarevolution} the quadratic
term uses the kernel $K_1(t)$ with multiplier
$\ii k m(k)\e^{t\lambda_0(k)}$ on the cut and zero elsewhere.
For $j=0,1$,
\begin{align}
 \|\pa_x^j(K_1(t)-\pa_xK(t))\|_2&=o(b_t^{-p_j}),\label{eq:compareK}\\
 \left\|\pa_x^j\left(S_0(t)\psi_0+
 \int_0^t S_0(t-s)PE(s)\dd s-m_0 K(t)\right)\right\|_2
                     &=o(b_t^{-j-1/2}).\nonumber
\end{align}
Indeed at $k=\xi/b_t$ the exponent error is
$O(t b_t^{-6}|\xi|^6)$ and $m(\xi/b_t)\to1$. Plancherel
and the Gaussian majorant used for \eqref{eq:kernel} give
the first estimate and the second for the initial term and
any bounded interval of source times, by Fourier continuity
at zero. The remaining $s\le t/2$ cost in the rescaled norm
at most $C\delta_0^2$ times the corresponding tail integral
of $w_s^{-5}$. For $s\ge t/2$ use \eqref{eq:kernel} with
$\|\widehat{PE(s)}\|_\infty\le C\delta_0^2 w_t^{-5}$.
Integration gives an extra factor $w_t^{-1}$.

In the nonlinear integral for $\psi$ the replacement of
$K_1(t-s)$ by $\pa_xK(t-s)$ therefore costs $o(b_t^{-j-1/2})$
in derivative norm $j$. For large $t-s$ use
\eqref{eq:compareK} with \eqref{eq:betaconv}, and for bounded
$t-s$ use $p_j<4$ and $\|\psi_x(s)^2\|_1\le C\delta_0^2 b_s^{-3}$,
giving $O(b_t^{-3})$. Let $M_\infty$ be the limit superior of
$\sum_{j=0}^1 b_t^{j+1/2}\|\pa_x^j(\psi(t)-\Psi(t))\|_2$.
It is finite. Subtract \eqref{eq:mild} and use
\[
  \|\psi_x^2-\Psi_x^2\|_1\le
        C\delta_0 b_s^{-3/2}\|\psi_x-\Psi_x\|_2
\]
at time $s$. Every fixed initial interval in $s$ contributes
$O(b_t^{-p_j})$ before rescaling. Thus \eqref{eq:betaconv}
gives $M_\infty\le C\delta_0 M_\infty$, hence $M_\infty=0$.
The Sobolev inequality and \eqref{eq:displace} prove the
asymptotic formula.

At $D=0$, $l\Psi(lx,l^4t)$ for $l>0$ satisfies the same
integral equation with unchanged norm. Uniqueness gives
self-similarity. Every interval on which $|\Psi(\cdot,1)|$
is near its supremum contains after dilation a maximizer of
$|\U'|$. Thus
\[
 \lim_{t\to\infty}t^{1/4}\|\U_v(t)-\U\|_\infty
                 =\|\U'\|_\infty\|\Psi(1)\|_\infty ,
\]
positive for $m_0\ne0$. Such data exist at arbitrarily small
size by taking a small multiple of $\Phi$ times a nonnegative
smooth cutoff with $\int |\Phi|^2$ against the cutoff positive.
Furthermore
\[
 \pa_k\widehat\Psi(0,t)=\ii\alpha\int_0^t\|\Psi_x(s)\|_2^2\dd s
             =4\ii\alpha t^{1/4}\|\Psi_x(1)\|_2^2
\]
by Fourier continuity of the square and the integrable bound
$Cs^{-3/4}$. This rules out evenness for $m_0\ne0$ by
\eqref{eq:alpha}. For fixed $D>0$ the convolution in
\eqref{eq:betaconv} is $o(b_t^{-j-1/2})$ by integrability of
$b_s^{-3}$ and $\int_0^{t/2} b_s^{-p_j}\dd s=o(b_t^{4-p_j})$.
Rescaling the linear kernel by $\sqrt t$ proves the Gaussian
assertion and finishes Theorem~\ref{thm:critical}.

\subsection{Departure from the orbit of translates}

On the unstable side of Theorem~\ref{thm:angles} let
$\sigma_+=\lambda_{\max}>0$. In a periodic sectorial setting,
Smith \cite[(2.9), Hypothesis 5 and Theorem 7]{Smith} proves
$L^2$ instability along a fixed direction if the growth rate
it excites exceeds the spectral bound divided by the nonlinear
power. The number of fiber eigenvalues with larger real part
than this rate, counted with multiplicity, must be constant
on each interval of a finite partition in that criterion.
We optimize over localized data and measure
the distance
$d_{\rm orb}(U)=\inf_c\|U-\U(\cdot+c)\|_\infty$.
Let $T_\rho(d_0)$ be the infimum, over real data with
$\|v_0\|_{H^1}+\|v_0\|_1\le d_0$, of the first time at which
$d_{\rm orb}(\U_v(t))\ge\rho$, taking time $+\infty$ if there
is no such event. The algebraic factor in the growth of a
localized packet affects the second term of this time.

\begin{theorem}\label{thm:departure}
For each fixed unstable wave and each sufficiently small fixed
$\rho>0$, as $H=\log(1/d_0)\to\infty$,
\[
       \sigma_+ T_\rho(d_0)=H+\gamma\log H+O(1),\qquad
       \gamma=\begin{cases}
         1/4&\nu=\nu_{\rm m},\\
         1/2&\nu\ne\nu_{\rm m}.
       \end{cases}
\]
The admissible radius and the $O(1)$ bound may depend on the wave.
For fixed $\ep$ on a sufficiently small closed interval about
$\nu_{\rm m}$ we can choose $\rho$ in a common range. For each
such fixed $\rho$ the remainder in \eqref{eq:joint} is uniform
on this interval. With $p=\pa_\omega\lambda_+|_{\omega=1}$ we have
\begin{equation}\label{eq:joint}
 \sigma_+ T_\rho(d_0)=H+\tfrac14\log H+
                     \tfrac12\log(1+|p|\sqrt H)+O(1).
\end{equation}
These bounds persist if only smooth compactly supported
perturbations are allowed.
\end{theorem}

\begin{proof}
We estimate the linear growth from above and below before
controlling the nonlinear error. Near the transition we restrict
to a closed interval on which $\inf\sigma_+>0$.

\step{1}{The kernel near the maximum}
By Corollary~\ref{cor:max} and Theorem~\ref{thm:angles} the
maximizing band is simple and real on small arcs $I$ about
$\pm\theta_{\max}$ on the circle. At the transition use one
arc about $\pi$ also for nearby waves. By compactness, the rest
of the spectrum there and all spectrum off $I$ have real part
at most $\sigma_+-c$ for some $c>0$. Let
$\Pi_\theta(x,y)$ be the rank-one projection kernel on a
periodic cell against physical length measure. For $t\ge1$
the kernel of $S(t)=\e^{t\mcL}$ on the line satisfies
\begin{equation}\label{eq:kernelgrowth}
 G(x,y,t)=\frac1{2\pi}\int_I
  \e^{\ii\theta(x-y)/L+t\lambda_+(\theta)}
                 \Pi_\theta(x,y)\dd\theta
                        +O(\e^{(\sigma_+-c/2)t}).
\end{equation}
Indeed use the time-one resolvent argument of
\eqref{eq:complement} with radius $\e^{\sigma_+-c/2}$ on
the remaining subspaces. Reserve times $1/4$ and in
$[1/4,5/4)$ at the ends, leaving integer time between them.
Smoothing for the evolution and its adjoint gives bounded
continuous cell kernels by $H^1$ evaluation, also for the
projection by its eigenvalue equation. Bloch inversion gives
\eqref{eq:kernelgrowth}.

We also need $\|S(t)\|_{\infty\to\infty}\le
C\e^{(\sigma_++c_1)t}$ with $0<c_1<\sigma_+$.
Apply the same argument to the whole cell evolution on
a circle of radius $\e^{\sigma_++c_1}$, uniformly on a
small complex neighbourhood of the angles by continuity.
Cauchy's bounds give the same estimates for two angle
derivatives. Integrating twice by parts in the full inversion
formula gives a factor $C(1+|x-y|)^{-2}$. The boundary terms
cancel since the gauge change at $\pm\pi$ multiplies the cell
kernel by $\e^{-2\pi\ii(x-y)/L}$. Integration proves the bound,
with the heat series for bounded times. The kernel representation
extends to bounded uniformly continuous data by cutoff approximation
in that series at fixed time.

\step{2}{Angular integration}
The integral $J(t)=\int_I\e^{t(\lambda_+-\sigma_+)}\dd\theta$
is comparable to $(1+t)^{-1/2}$ for a fixed wave away from
the transition by quadratic maximality. Near the transition
write $z=1-\omega$. The angular density is comparable to
$z^{-1/2}$ and the second $z$ derivative of the rate is bounded
above by a negative constant on a sufficiently small fixed arc.
Thus
\[
 \sigma_+-\lambda_+\asymp
 \begin{cases}
 pz+z^2,&p\ge0,\\
 (z-z_*)^2,&p<0,
 \end{cases}
\]
where $z_*\asymp |p|$ in the second case. Uniformly,
\[
             J(t)\asymp (1+t)^{-1/4}
                        (1+|p|\sqrt{1+t})^{-1/2}.
\]
For $t\ge1$ use $z=y/\sqrt t$ when $|p|\sqrt t\le1$
and $z=y/(pt)$ for $p\sqrt t>1$. For $p\sqrt t<-1$ the
Gaussian on $z\ge z_*/2$ contributes order $t^{-1/2}z_*^{-1/2}$
by integration near $z_*$, while the remaining contribution
is at most $C\sqrt{z_*}\exp(-ctz_*^2)$.

Equation~\eqref{eq:kernelgrowth} gives
$\|S(t)v_0\|_\infty\le C b(t)$, $b(t)=d_0\e^{\sigma_+t}J(t)$,
using Sobolev embedding at short times. For a lower bound use
$\int_0^L\operatorname{tr}\Pi_{\theta_{\max}}(x,x)\dd x=1$.
Some diagonal entry has positive real part at a point $x_0$.
This persists for $\e^{\ii\theta(x_0-y)/L}\Pi_\theta(x_0,y)$
when $y$ is close to $x_0$ and $\theta$ near either maximizing
angle by continuity, conjugation and the gauge change at $\pi$.
Take $I$ and, at the transition, the parameter interval small
enough for a uniform positive lower bound. A fixed nonnegative
smooth bump in this component, supported near $x_0$ and scaled
to size $d_0$, gives $\|S(t)v_0\|_\infty\ge c_2 b(t)$ at all
sufficiently large times.

\step{3}{Nonlinear departure}
Since $J(s)/J(t)\le C(1+t-s)^{1/2}$ for $s\le t$, variation
of constants gives
\[
    \|\U_v(t)-\U-S(t)v_0\|_\infty\le C_3 b(t)^2
\]
while $b$ stays sufficiently small. Indeed under a bound
$2C b$ on the perturbation the quadratic source and Step 1
give this estimate by integrability of
$(1+s)\e^{-(\sigma_+-c_1)s}$. Continuation closes the bound.
The perturbation remains in $C_0(\R)$ by the heat iteration,
so $d_{\rm orb}(\U_v)\ge\|\U_v-\U\|_\infty/2$.
For any translate the distance to $\U_v$ bounds its distance
to $\U$ by taking limits along periods at infinity.
Thus the first times when $b$ reaches a small and a large
fixed multiple of $\rho$ bound $T_\rho(d_0)$ from below
and above. Both are comparable to $H$, and taking logarithms
gives the assertions.
\end{proof}

\section{Numerical comparisons}\label{sec:comparison}

The small size of the growth rates matters even for a visibly
large spike. We first compare the time scales in the example of
Figure~\ref{fig:cell}, then test the two separations and the
slope correction in \eqref{eq:ratio} as $\ep$ decreases.
All comparisons in this section are in floating point for
the Brusselator with $A=1$ and $B=1.2$.

For $\ep=0.01$ and $L=6$ we collocate the stationary equations
in $(\ep u,w)$ with Neumann data at both ends of the half-cell
(tolerance $3\cdot10^{-10}$, $5489$ final nodes).
The rightmost antiperiodic eigenvalue of the Fourier truncation
of \eqref{eq:operator} on modes $-870,\ldots,869$ is
$1.383207\cdot10^{-5}$. Tenth-order differences on $9000$ points
with the Bloch phase at the ends give $1.383208\cdot10^{-5}$.
At fixed $B=1.2$ the antiperiodic perturbation has period $2L$
and an estimated e-folding time of $72\,296$. In
\cite[Figure~28(a)]{JDKV}, $B(t)=1+10^{-5}t$ takes only about
$660$ time units to rise from $1.2$ to the reported period
halving near $B=1.2066$, outside our parameter range. The
static rate does not identify the cause of that transition.

We use the half-cell transfer both for phase diffusion and for
the gap in \eqref{eq:nuc}. Take $x=0$ at the spike and let
$Q_\lambda$ transfer $(\ep^2p,z,\ep^2p_y,z_y)$ in
\eqref{eq:spec} to the midpoint, $y=x/\ep$. With $2\times2$
blocks and a common scalar normalization put
\[
 \begin{pmatrix}a_f&\lambda b_f\\c_f&d_f\end{pmatrix}
 =\e^{-R_f}(\det Q_{\lambda,ij})_{i,j=1,2},\qquad
 R_f=\int_0^\ell k_f(a_\ep)\,\frac{\dd x}{\ep}.
\]
Here $k_f(a)=\sqrt{(a+\sqrt{a^2+h^2})/2}$.
Translation gives the factor $\lambda$ in the upper right entry.
With $\mathcal J=\diag(1,1,-1,-1)$, the full transfer based at
the spike is $\mathcal J Q_\lambda^{-1}\mathcal J Q_\lambda$.
Since $\det Q_\lambda=1$, we can evaluate
$\det(\mathcal J Q_\lambda-\gamma Q_\lambda\mathcal J)$
at $\gamma=\pm1$ and use the leading coefficient in $\gamma$ to get
\begin{equation}\label{eq:numeric}
 \begin{aligned}
 \mathscr H(\lambda,\omega)
 &=\frac{\e^{-2R_f}}{16\gamma^2}\det(\mathcal M_\lambda-\gamma\Id)\\
 &=(1-\omega)\lambda b_fc_f+\omega a_fd_f
                       -\omega(1-\omega)\e^{-2R_f}.
 \end{aligned}
\end{equation}
The base point changes $\mathcal M_\lambda$ by conjugation.
At simple translation, implicit differentiation of \eqref{eq:numeric} gives
$\Dph=(a_fd_f-\e^{-2R_f})/(4b_fc_f)$ at $\lambda=0$.
For $\ep=0.01$, $L=6$ we obtain $\Dph\simeq-3.4623\cdot10^{-6}$.

We locate $\nuF$ and $\nuP$ by $c_f=0$ and $d_f=0$ at
$\lambda=0$. The former corresponds to the even mode at the
fold. At $\omega=1$ the odd midpoint mode would have to be
even at the spike. Its even spike equation after elimination
of $\mathbf f$ reads $(Y_o+\Ol(\ep))\alpha_o=0$ by
\eqref{eq:vector}. Since $Y_o$ stays away from zero, the
neutral mode at $\nuP$ has zero derivative at the midpoint
and zero value at the spike. At $\nuE$, $a_fd_f=\e^{-2R_f}$.
In fact \eqref{eq:numeric} and \eqref{eq:AB} give the same
ratio of the value at $\omega=1$ to the quadratic coefficient.
At $\lambda=0$ this ratio is
$\e^{2R_f}a_fd_f=1+A_\ep/B_\ep$. Its derivative at $\nuP$ is
$(\nuE-\nuP)^{-1}(1+O(e_\delta))$ by Step 1 of
Proposition~\ref{prop:band} and the derivative of the length
coordinate. Taking logarithms avoids subtraction of nearby roots and gives
\begin{equation}\label{eq:logpair}
 \log(\nuE-\nuP)=
  -2R_f(\nuP)-\log |a_f\pa_\nu d_f|(0,\nuP)+O(e_\delta).
\end{equation}
For the algebraic gap $\lF-\lE$ we use $\lF-\lP$ as a proxy
by \eqref{eq:alg} and \eqref{eq:exp}.
For nine values of $\ep$ from $10^{-2}$ to $10^{-6}$,
we prescribe the midpoint value and solve for $\ell$ on a
mesh stretched near both ends ($701$ initial nodes, tolerance $5\cdot10^{-10}$).
We evolve second minors with the integrand of $R_f$ removed
as a scalar rate, inserting the exact translation column at
$\lambda=0$. We use Radau integration with relative tolerance
$3\cdot10^{-9}$, a root tolerance of $5\cdot10^{-9}$ in $\nu$
and a centred difference of $d_f(0,\nu)$ at $\nuP$ with
step $0.0005$ for $\pa_\nu d_f$ in \eqref{eq:logpair}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/boundary-ratios.pdf}
\caption{Ratios to the leading and refined predictions for (a) the
half-period proxy $\lF-\lP$ and (b) the inferred gap
$\nuE-\nuP$ from \eqref{eq:logpair}.}
\label{fig:ratios}
\end{figure}

Figure~\ref{fig:ratios}(a) uses \eqref{eq:alg} and \eqref{eq:retained}
for $\lF-\lE$ in the denominator. At $\ep=0.01$ we omit the refined
estimate since $\nu=-2.1$ and $0$ did not bracket a zero of $R_N'$.
Panel (b) divides the $\nuE-\nuP$ estimate from \eqref{eq:logpair}
by the prediction in \eqref{eq:nuc}, first omitting $S_1$, then
using $S_1\simeq5.981$. At $\ep=10^{-6}$
the ratios change from $1.371$ to $0.994$ and from $0.88724$ to
$0.99997$, respectively. We estimate
$\log_{10}(\nuE-\nuP)\simeq-2\,394\,829.33$.

At $\ep=10^{-6}$ we obtain $\nuP/(Nh)\simeq2.41578$,
compared with $K_m\simeq2.41689$. Starting with $501$ nodes
and relaxing the profile, minor and root tolerances together to
$5\cdot10^{-9},5\cdot10^{-8},5\cdot10^{-8}$ changes this value by
about $7.2\cdot10^{-5}$. The final meshes at the computed
roots have $6998$ and $3200$ nodes, respectively.

Finally, at $\nuP$ we have
\[
 \frac{a_f\pa_\lambda d_f}{c_fb_f}\bigg|_{\lambda=0}
 =\frac{\mathscr H_\lambda(0,1)}{\mathscr H_\lambda(0,0)}
 =\mathscr R+O(e_\delta).
\]
Indeed $\mathscr H$ vanishes at both arguments, so the common
factor relating \eqref{eq:numeric} to \eqref{eq:hat} cancels.
Replacing $\nuP$ by $\nuE$ in the ratio of
$\widehat{\mathcal P}_\zeta$ values costs $O(e_\delta)$ by
\eqref{eq:nuc} and the differentiated estimate \eqref{eq:lim}.
The resulting $\mathcal G(1)/\mathcal G(0)$ from Step~2 of
Proposition~\ref{prop:band} equals $\mathscr R+O(e_\delta)$
by \eqref{eq:slopes}.

To compute the small difference before division, let $V_1,V_2$
be the columns with spike data $e_1,e_2$. Use slope columns
$G_f,H_f$ with spike data $e_3+\chi e_4,e_4$, choosing $\chi$
so that $G_f$ is proportional to translation at $\lambda=0$.
With $\chi$ fixed, form the two vectors of minors
\[
 N_f=\e^{-R_f}V_1\wedge V_2,\qquad
 W_f=\e^{-R_f}(\pa_\lambda G_f)\wedge H_f
\]
at the midpoint. We evolve their exterior product in
$\bigwedge^2(\C^6)$ with twice the scalar rate removed.
Here and below $(\lambda,\nu)=(0,\nuP)$.
The value entries of $G_f$ vanish at the midpoint, so
$(W_f)_{12}=b_f$. Including the derivative of $H_f$ gives
\[
 a_f\pa_\lambda d_f-c_fb_f
 =(N_f\wedge W_f)_{12,34}
       +a_f\e^{-R_f}(G_f\wedge\pa_\lambda H_f)_{34}.
\]
This identity keeps $R_f$ fixed. The numerical derivative of
the scaled $H_f$ also differentiates $k_f(a_\ep+\lambda)$
at zero. With $k_f'(a)=k_f(a)/(2\sqrt{a^2+h^2})$ and
$\dot R_f=\int_0^\ell k_f'(a_\ep)\dd x/\ep$, this adds
$-\dot R_f d_f$ to $\pa_\lambda d_f$. It vanishes at the exact
zero of $d_f$ but can amplify the numerical residual.
The corresponding term in the upper right minor vanishes at
$\lambda=0$ by translation.

We normalize the correction by its leading term in \eqref{eq:ratio}.
\[
\begin{array}{@{}c@{\qquad}ccccc@{}}
\ep&10^{-2}&10^{-3}&10^{-4}&10^{-5}&10^{-6}\\ \midrule
\displaystyle\left.\frac{a_f\pa_\lambda d_f/(c_fb_f)-1}
 {\beta\sqrt h/[(-g)\rh j^2 I]}\right|_{(0,\nuP)}
 &1.37943&1.07296&1.01533&1.00326&1.00070
\end{array}
\]
Using the coarser settings for the profiles and roots and
changing the relative tolerance for this last integration from
$10^{-8}$ to $6\cdot10^{-8}$ changed these five ratios by less
than $3.6\cdot10^{-8}$. The comparisons do not resolve $\lE$
and $\lP$ separately at the scale of \eqref{eq:exp}.

\appendix
\section{The displacement of the phase boundary}\label{app:shift}

We prove Lemma~\ref{lem:shift}. At $\lambda=0$ differentiation
of the stationary solution supplies both a midpoint variation
and the exact translation. A Wronskian of these two solutions
gives the first correction to $K_e$. It is important to hold
the cut data fixed in the first variation.

\subsection{The midpoint expansion and the Wronskian}

For the solution of Lemma~\ref{lem:arc} set
$t_{\rm ex}=(m-w(0))/h^2$. On $0\le\xi\le N^2$ put
$(\uf-u(h\xi))/h=Y+hY_r$, $t_{\rm ex}=t+h t_r$.
By \eqref{eq:arc} the $C^2$ norm of $Y_r$ and $|t_r|$ are
$\Ol(1)$ with two derivatives in the three parameters.
As $D_\ep=-d-h\rh Y+\Ol(h^2)$ and $\ep^2=h^3$,
\[
 v(h\xi)=m-h^2\Theta-h^3(t_r+\rh\vol Y+\uf)+\Ol(h^4).
\]
Taylor expansion of the first stationary equation gives
\[
 \mcH_aY_r=C(t_r+\rh\vol Y+\uf)-f_{uv}Y\Theta+
             \tfrac16 f_{uuu}Y^3+\Ol(h),\qquad
 Y_r(0)=Y_r'(0)=0 .
\]
Integrating against $\varphi$ gives, by \eqref{eq:displacement},
\begin{equation}\label{eq:tex}
 t_{\rm ex}=t+h t_1+\Ol(h^2)
\end{equation}
in $C^2$. The boundary terms at $N^2$ and omitted tails are
smaller than every power of $h$ by the decay of $\varphi$
and its derivatives.

At the matched data, the even solution of \eqref{eq:basis}
at zero is
$(p_e,z_e)=-h^{-2}\pa_a(u,w)|_{l_1,r_1}$ by
\eqref{eq:wavebc}. Thus $z_e(0)=\pa_a t_{\rm ex}$.
Use also $(p_t,z_t)=-(u',w')/d$,
$z_t'(0)=1+h\rh a/d+\Ol(h^2)$. The translation Robin datum
is $\Ol(1)$ by \eqref{eq:arc}. Lemma~\ref{lem:traces} gives
\begin{equation}\label{eq:exactodd}
 z_t'(0)Y_o=j+\Ol(\ep),\quad z_t(S)=q_1/d,\quad
                    z_t'(S)=D_o z_t(S)+\Ol(\ep).
\end{equation}
Write $W_z=z_tz_e'-z_t'z_e$ and similarly $W_p$.
Then \eqref{eq:spec} gives $W_z'=\ep^2(R_\ep/c_\ep)W_p'$, so
\[
 W_z(S)=W_z(0)+\ep^2[(R_\ep/c_\ep)W_p]_0^S-
               \ep^2\int_0^S(R_\ep/c_\ep)'W_p\dd s .
\]
The upper endpoint and integral terms are $\Ol(\ep)$ since
\[
 |p_t|+\ep|p_t'|+|(R_\ep/c_\ep)'|=\Ol(1),\quad
 |p_e|+\ep|p_e'|\le \Ol(1)/(h+s)
\]
by \eqref{eq:arc} and \eqref{eq:couple}. At zero
$W_z=-z_t'(0)\pa_a t_{\rm ex}$ and
$W_p=u''(0)/(hd)=-Y''(0;a)/(h^2d)+\Ol(h^{-1})$.
At $S$, $W_z=jK_e+\Ol(\ep)$ by \eqref{eq:exactodd}.
Substitution gives \eqref{eq:K}. The estimates persist with one
total $a$ derivative along the family, using the mixed derivatives
in \eqref{eq:tex} and the same pullback as in Lemma~\ref{lem:arc}.

\subsection{The length derivative}

The proof of Lemma~\ref{lem:traces} bounds the difference
$p_e-h^{-1}F_{\rm m}(s/h)$ after subtracting $F_D$.
At $\mu=0$, $F_{\rm m}=Y_a$ by \eqs{eq:response}{eq:B0}.
Thus for $|a-a_*|\le C_0h$ we have
$|p_e-h^{-1}Y_a(s/h;a)|_{s,2}=\Ol(1)$.
Here $Y_a-\phi=O(h)/(1+\xi)$ by \eqref{eq:Ytail} with the
corresponding scaled derivative bound. Starting with
\eqref{eq:tex}, integrate \eqref{eq:spec} up to $s_c=hN^2$.
Since $R_\ep=\rh+\Ol(h)$ there, one obtains
\[
             z_e(s_c)=\Ol(h),\qquad z_e'(s_c)=\rh I+\Ol(h).
\]
Beyond $s_c$, $|p_e|_{s,2}+|z_e|=\Ol(1)$ by decay of $\phi$
and the subtracted estimate. In \eqref{eq:forcing} the primitive
of the term with $p_e''$ costs $\Ol(\ep/\sqrt{s_c})$ by
integration by parts. The remaining source has $L^1$ norm
$\Ol(h)$, since the four coefficients differ from their
limits by $\Ol(h^2/s+\ep W_b)$ by \eqref{eq:arc}.
Variation of constants gives $X=\rh IJ(S)+\Ol(h)$.

In differentiating $w(S)=\ep W(R)$ the change on the exterior
at fixed $l_1,r_1$ is $-h^2X$. At fixed $s$ the change due to
the two cut parameters has zero midpoint data in
\eqref{eq:wavebc} for the variation, and Robin datum
\[
 E_r\frac{\dd r_1}{\dd a}-
       (\ep u''(S)+\sqrt b\,u'(S))\frac{\dd S}{\dd a}
           =\Ol(\ep)
\]
by $S_a=O(\ep)$ and \eqref{eq:arc}.
It contributes $\Ol(\ep^2)$ to the slow value by
Lemma~\ref{lem:traces}, besides the motion $-q_1S_a$.
On the spike $\pa_a(\ep W(R))=\Ol(\ep^2)$ by
\eqref{eq:cutwave} and the derivative bounds on $q_1-q,u_b-A/b$.
Since $S_a=\ell_a$ this proves \eqref{eq:fineX}.

\subsection{Sign of the midpoint displacement}\label{sub:sign}

It suffices by continuity to prove $K_m>0$ in the Brusselator.
Put $\alpha=(M\sigma)^{1/3}$, $x=\alpha\xi$,
$Y=\sigma U_1/\alpha$, $t=\sigma\alpha t_u/C$,
$a_u=U_1(0)$. Thus $-U_1''+U_1^2=x^2+t_u$.
For $H=-\pa_x^2+2U_1$ let $\varphi_u$ be the decaying
homogeneous solution with $\varphi_u(0)=1$ and denote the
average with this weight by $\langle\cdot\rangle_u$.
At the scalar minimum $(a,t)=(a_*,t_*)$ define $m_t,m_i$
as the $a_u$ derivatives of
$\langle U_1(x)\,(x^2+t_u)\rangle_u$ and
$\langle\vol U_1\rangle_u$, respectively, with
$\vol U_1(x)=\int_0^x(x-z)U_1(z)\dd z$.
Write $a_u=-a_1$, $t_u=-t_2$ there, so
$B_1=U_1''(0)=a_1^2+t_2$. Since $f_{uv}=2\uf$, $f_{uuu}=0$,
\begin{equation}\label{eq:Ksign}
        \tau K_m=(B_1/2+m_i)/\alpha^2-
                         (2\uf\sigma\alpha/C^2)m_t .
\end{equation}

In the rest of the proof integrals are over the positive
half-line unless limits are indicated. At $(a_u,t_u)=(-a_1,-t_2)$,
$\phi_1=\varphi_u=\pa_{a_u}U_1$, $I_1=\int\phi_1$ and
$w_1=-\pa_{a_u}\varphi_u$ satisfy
\[
 H w_1=2\phi_1^2,\qquad w_1(0)=0,\qquad w_1'(0)=2\int\phi_1^3 .
\]
The last identity follows by testing against $\phi_1$.
For nearby $a_u$, integration of $H(x^2+t_u)$ against $\varphi_u$
gives
$\langle U_1(x)\,(x^2+t_u)\rangle_u=1-
t_u\varphi_u'(0)/(2\int\varphi_u)$. Hence
$m_t=-t_2\int\phi_1^3/I_1<0$.

We show $B_1/2+m_i>0$. Since $U_1$ increases through zero and
$\phi_1'(0)=\phi_1'(\infty)=0$, $0<\phi_1\le1$.
Testing $HU_1'=2x$ and $HU_1=U_1^2+x^2-t_2$ against $\phi_1$
gives
\[
             2\int x\phi_1=B_1,\qquad
             \int(x^2+U_1^2)\phi_1=t_2 I_1.
\]
Thus $I_1^2>B_1^2/(4t_2)\ge a_1^2$. Moreover
$\phi_1''+2a_1\phi_1\ge0$, so the sine kernel gives
$\phi_1\ge\cos(\sqrt{2a_1}x)$ up to the first zero of the cosine.
Hence $I_1\ge1/\sqrt{2a_1}$ and $I_1^3>1/2$.

Set $W_1=w_1-((\int w_1)/I_1)\phi_1$. Then
\[
            I_1 m_i=\int\phi_1\vol\phi_1-\int W_1\vol U_1 .
\]
The first integral equals $\int F_1(I_1-F_1)$ for
$F_1(x)=\int_0^x\phi_1$, so it is at least $I_1^3/6$ since
$F_1'\le1$. The ratio $w_1/\phi_1$ increases from zero by
$\phi_1 w_1'-\phi_1'w_1=2\int_x^\infty\phi_1^3$.
Thus $w_1\ge0$ and $W_1$ changes sign once from negative
to positive. Also $U_1<x$ since $U_1-x$ is negative at
zero and near infinity and at a nonnegative interior maximum
we would have $U_1''=U_1^2-x^2+t_2>0$. Therefore
$x^3/6-\vol U_1$ increases. Since $\int W_1=0$,
$\int W_1\vol U_1\le\int x^3 W_1/6\le\int x^3 w_1/6$.

Finally $\int xw_1=\int\phi_1^2 U_1'=a_1$ by testing
$H U_1'=2x$ with $w_1$ and integrating
$(\phi_1'^2-2U_1\phi_1^2)'=-2U_1'\phi_1^2$.
Since $-a_1\le U_1<x$, $U_1''\le B_1$. Testing
$H(xU_1)=x(U_1^2+x^2-t_2)-2U_1'$ with $w_1$ gives
\[
 \int x^3w_1\le2\int xU_1\phi_1^2+(t_2+2B_1)a_1
                    \le\tfrac12+3B_1a_1 ,
\]
using $2\int xU_1\phi_1^2=\int x\phi_1\phi_1''
=\tfrac12-\int x\phi_1'^2$. Consequently
$6I_1(B_1/2+m_i)\ge3B_1(I_1-a_1)+I_1^3-\tfrac12>0$.
Equation~\eqref{eq:Ksign} proves the required sign.

\section{Transmission along the slow arc}\label{app:transmit}

We prove Lemma~\ref{lem:transmit}. The factor
$\mathcal C_\ep(0)$ in \eqref{eq:C} depends on two changes
of coordinates. The spike contributes the minors $E_e(0)$
and $S_o(0)$ in \eqref{eq:test}. From the midpoint we need two growing
solutions, one for each parity. Their normalization is fixed
by the same decaying function $\phi$.

\subsection{The determinant on the spike}

On the right of the spike, the change to $(V,V_y,z,z_y)$
at $R$ has determinant $\ep^6$. Let $T_R$ transfer these data
back to zero in \eqref{eq:fullspec}. It has determinant one.
Let $\Pi_e,\Pi_o$ select the derivative and value coordinates
respectively. For parity $i$, the normalized rows of
\eqref{eq:fastbc}--\eqref{eq:slowbc} are $L_i\Pi_iT_R$
in these coordinates, with $L_i$ invertible by equality of
the kernels. Write $e_j$ for the coordinate vectors and put
$b_e=e_3$, $b_o=R e_3+e_4$. On columns $e_2,b_i$ the
normalized rows give a determinant of modulus
$\ep^{-2}(1+\Ol(\ep))$. Indeed the first column is
$(-\ep^{-2},0)^t$ and the last entry of the other column is
$\mathsf A_e$ or $R\mathsf A_o-\mathsf B_o$. With
$D_i^R=|\det(\Pi_i T_R e_2,\Pi_i T_R b_i)|$ this gives
\begin{equation}\label{eq:QL}
 |\det Q_L|=\tfrac14\ep^6|\det L_e\det L_o|
           =\frac{\ep^2}{4D_e^R D_o^R}(1+\Ol(\ep)).
\end{equation}
The factor $1/4$ comes from four projections with coefficient
$1/\sqrt2$ at the left exterior endpoint.

Let $\mathcal T=\diag(q\sqrt b,qb,\sqrt b/q,b/q)$ change
$(p_c,p_c',Z_c,Z_c')$ to the scaled data. We have
\begin{equation}\label{eq:transfercol}
 \e^{-\sqrt b R}T_R e_2
        =-\frac{\mathcal T Y_1(0)}{2qb}+\Ol(\ep).
\end{equation}
In fact the constant system at infinity is $V''=bV$, $z''=V$.
For backward distance $t$ its transfer divided by $\e^{\sqrt b t}$
is bounded and converges to the decaying-mode projection with
error $O((1+t)\e^{-\sqrt b t})$. The projection of $e_2$ has
$V$ component $-1/(2\sqrt b)$. In the integral equation with
this growth removed, the perturbation for the limiting spike is
$O((1+y)\e^{-\sqrt b y})$ and the change to the actual one
has $L^1$ norm $\Ol(\ep)$ by \eqref{eq:cutwave}. Gronwall's
inequality gives the latter error also in the normalized transfer.
For the limiting spike the free projection error at zero is
bounded, up to a constant, by
\[
 (1+R)\e^{-\sqrt b R}+
 \int_0^R(1+y)(1+R-y)\e^{-\sqrt b R}\dd y+
 \int_R^\infty(1+y)\e^{-\sqrt b y}\dd y .
\]
Indeed each further iteration is bounded by the exponential
of the integrable perturbation norm times this first error.
This proves \eqref{eq:transfercol}.

In the second column subtract a multiple of $e_2$ at $R$ to
set $V(Y_0)=0$ for the fixed large $Y_0$ of Lemma~\ref{lem:cut}.
Indeed, stopping the proof of \eqref{eq:transfercol} at $Y_0$
gives $-\mathcal T Y_1(\sqrt b\,Y_0)/(2qb)+\Ol(\ep)$
for the first column scaled by $\e^{-\sqrt b R}$.
Its $V$ component is nonzero since $p_c(X)\sim\e^{-X}$
in $Y_1$ at $\Lambda=0$.
In the notation of Step~2 of the proof of Lemma~\ref{lem:cut},
$v_R=0$ and the affine data $(k_0,k_1)$ are $(1,0)$ or $(0,1)$.
Thus at $y=0$ the columns equal
$\mathcal T Y_2(0)q/\sqrt b$ and $\mathcal T Y_3(0)q/b$,
respectively, up to multiples of $\mathcal T Y_1(0)$ and errors
$\Ol(\ep)$. Taking the two minors gives
\[
 \e^{-\sqrt b R}D_e^R=\tfrac12\sqrt b\,E_e(0)+\Ol(\ep),\qquad
 \e^{-\sqrt b R}D_o^R=S_o(0)/(2b)+\Ol(\ep).
\]
Consequently
\begin{equation}\label{eq:QLfinal}
 |\det Q_L|=\frac{\ep^2\sqrt b\,\e^{-2\sqrt b R}}
                    {E_e(0)S_o(0)}(1+\Ol(\ep)).
\end{equation}
Since $R=200\log(1/\ep)$, this bounds the determinant below by
a power of $\ep$. Its first $\nu$ derivative is bounded by a
power of $\ep^{-1}$ directly from the defining rows in
Lemma~\ref{lem:cut}. This proves the corresponding logarithmic
derivative bound without differentiating a relative error.

\subsection{Growing solutions from the midpoint}

Complement the zero Robin columns of \eqref{eq:basis} at
$\lambda=0$ by the initial value solutions $(p_i^\sharp,z_i^\sharp)$,
$i=e,o$. Their only nonzero initial data are $z_e^\sharp(0)=1$
and $(p_o^\sharp)'(0)=1$, respectively. Put
$R_i=\mathcal R_0 p_i^\sharp$. Reflection gives pairs $(R_e,R_e)$ and
$(-R_o,R_o)$. Since the two other coordinates are
$\sqrt2hp(0),\sqrt2z'(0)$, Liouville's formula gives
\begin{equation}\label{eq:Ls}
                       |\det L_s|^{-1}=4h|R_eR_o|.
\end{equation}
To compare the two growing amplitudes define
\[
 \Phi(s)=\int_0^s\sqrt{a_0(t)}\dd t,\qquad
 \eta(s)=\left(\frac{3\Phi(s)}{2\sqrt{A_1}}\right)^{2/3},
 \qquad r(s)=\eta'(s)^{-1/2}.
\]
We use $x=\eta(s)/h$ and $x_R=\eta(S)/h$.
Here $r$ is a spatial weight local to this appendix.
Then $a_0=A_1\eta(\eta')^2$, $\eta'(0)=1$ and $\eta'$ is smooth,
bounded above and away from zero. Write $p_i^\sharp=h^{n_i}r v_i(x)$
with $n_e=-1$, $n_o=1$. Thus $v_i(0)=0$, $v_i'(0)=\delta_{io}$.
For $z''=V_\ep z$ let $Z_0$ have initial data $1,0$ at zero and
$K_0(s,t)$ have data $0,1$ at $t$. Then
\[
 z_i^\sharp(s)=\delta_{ie} Z_0(s)+\int_0^s K_0(s,t) R_\ep(t)p_i^\sharp(t)\dd t,
 \qquad Z_0=1+O(s^2),\quad |K_0(s,t)|\le C_0(s-t)
\]
for $0\le t\le s$. With $Y_*(x)=Y(x;a_*)$, $D_*=Y_*-\sigma x$,
substitution in \eqref{eq:spec} gives
\begin{equation}\label{eq:grow}
 \begin{aligned}
 v_i''-2M Y_*v_i
  &=-C\delta_{ie}+\Delta v_i+(C-c_L Z_0)\delta_{ie}
        -h c_L\int_0^x K(x,t)v_i(t)\dd t,\\
 \Delta&=\frac{a_\ep-a_0}{h(\eta')^2}-2M D_*(x)
              -\frac{h^2r''}{r(\eta')^2},\qquad
 c_L=\frac{c_\ep}{r(\eta')^2}.
 \end{aligned}
\end{equation}
Primes on $r,\eta$ are in $s$. At $s_t=\eta^{-1}(ht)$ the kernel
is $K_0(s,s_t)R_\ep(s_t)r(s_t)/(h\eta'(s_t))$, hence
$|K(x,t)|\le C_1(x-t)$.

The estimates needed for \eqref{eq:grow} are
\begin{equation}\label{eq:delta}
 \begin{aligned}
 |C-c_L Z_0|&\le C_2 h(1+x),\\
 |\Delta|&\le C_3 |a-a_*|/(1+x)+\Ol(h)+\Ol(\sqrt h) W_b(s),\\
 \int_0^{x_R}|\Delta|(1+x)^{-1/2}\dd x
       &\le C_4 |a-a_*|+\Ol(\sqrt h).
 \end{aligned}
\end{equation}
Indeed \eqref{eq:arc} gives
$a_\ep-a_0=2Mh(Y(s/h;a)-\sigma s/h)+\Ol(h^2)+\Ol(\ep)W_b$
since variation of $f_{uu}$ costs $O(sh^2/(h+s))$.
Replacing $D_*(s/h)$ by $D_*(x)$ costs $O(h)$ by
$|D_*'(\xi)|\le C_5/(1+\xi)^2$ and $|\eta-s|\le C_6s^2$.
Multiplication of $D_*$ by $(\eta')^{-2}-1$ costs the same.
The last bound follows by integration using $\int W_b=O(\ep)$.

\subsection{Normalization by the decaying eigenfunction}

For $x\ge1$ set
\[
 f_\pm=(A_1x)^{-1/4}\exp(\pm\tfrac23\sqrt{A_1}x^{3/2}),
 \qquad c_a=2M\kappa t_*/\sqrt{A_1}.
\]
We use a pair $\psi_-,\psi_+$ solving $v''=2M Y_*v$ with
Wronskian 2 in that order and
\begin{equation}\label{eq:pair}
 \frac{\psi_\pm}{f_\pm},\quad
 \frac{\psi_\pm'}{\pm\sqrt{A_1x}f_\pm}
        =1\mp c_a/\sqrt x+O(x^{-1}).
\end{equation}
Indeed $g_-=f_-\exp(c_a/\sqrt x)$ satisfies
$g_-''/g_-=2M Y_*+O(x^{-2})$ by \eqref{eq:Ytail}.
For $\psi_-=g_-v$ integrate
$(g_-^2 v')'=(2M Y_*-g_-''/g_-)g_-^2v$ twice from infinity
with $v\to1$, $g_-^2v'\to0$. The first integration gives
$|v'(x)|\le C x^{-5/2}\|v\|_\infty$ by exponential decay of
$g_-^2(t)/g_-^2(x)$ at rate at least $c\sqrt x$ for $t\ge x$.
Thus on a distant tail this is a contraction and
$v=1+O(x^{-3/2})$. The solution is proportional to $\phi$.
This proves \eqref{eq:tailphi} with $D_\phi>0$ and
$\psi_-=\phi/D_\phi$. Take $\psi_+=2\psi_-\int_1^x\psi_-^{-2}$.
By $(f_+/f_-)'=2f_-^{-2}$, integration by parts over $[x/2,x]$
gives
\[
  2\int_1^x\psi_-^{-2}\dd t=
  (f_+/f_-)(x)\exp(-2c_a/\sqrt x)(1+O(x^{-3/2})),
\]
the earlier part being exponentially smaller. Differentiation
of the defining formula gives \eqref{eq:pair}.

Let $v_i^*$ solve \eqref{eq:grow} with only the first source
$-C\delta_{ie}$. The Wronskians with $\psi_-$ are
$1/D_\phi$ and $-C\int_0^x\psi_-$ for $o,e$ respectively.
Hence
\begin{equation}\label{eq:amps}
 k_o=\frac1{2D_\phi},\qquad k_e=-\frac{CI}{2D_\phi},\qquad
 v_i^*=k_i\psi_++O(1),\quad (v_i^*)'=k_i\psi_+'+O(\sqrt x).
\end{equation}
The errors follow by variation of constants using
$\int_x^\infty f_-=O(f_-(x)/\sqrt x)$ and
$\int_1^x f_+=O(f_+(x)/\sqrt x)$.

Extend the weights $f_\pm$ by their values at one for $0\le x<1$.
The forward kernel
$\mathscr K(x,t)=(\psi_+(x)\psi_-(t)-\psi_-(x)\psi_+(t))/2$
and its $x$ derivative divided by $\sqrt{1+x}$ are bounded by
$C_7 f_+(x)f_-(t)$ for $t\le x$. Also
\[
         \int_0^x(x-t)f_+(t)\dd t\le C_8 f_+(x)/(1+x)
\]
by splitting at $x/2$ and bounding the ratio on the second
part by $C\exp(-c\sqrt x(x-t))$. After application of
$\mathscr K$ the integral term in \eqref{eq:grow} therefore has
norm $O(h)$ in the supremum norm divided by $f_+$, since
$\int_0^\infty(1+x)^{-3/2}\dd x<\infty$.
The inhomogeneous correction costs $O(h)$ by \eqref{eq:delta}.
This gives
\begin{equation}\label{eq:growbound}
 \sup_{[0,x_R]}
 \frac{|v_i-v_i^*|+|v_i'-(v_i^*)'|/\sqrt{1+x}}{f_+(x)}
             \le C_9|a-a_*|+\Ol(\sqrt h).
\end{equation}

Now $r f_+=h^{1/4}a_0^{-1/4}\exp(\Phi(s)/\ep)$ on $x\ge1$,
$a_0(S)=b+\Ol(\ep)$, and \eqref{eq:length} gives
$\Phi(S)/\ep=\Sc/\ep-\sqrt b(R+c(q)/q)+\Ol(\sqrt h)$.
By \eqref{eq:pair}, \eqref{eq:amps} and \eqref{eq:growbound},
$\ep(p_i^\sharp)'(S)$ and $\sqrt b\,p_i^\sharp(S)$ have the
same leading term. Adding them gives
\begin{equation}\label{eq:Robin}
 R_i=R_i^0(1+O(N^{-1})),\quad
 R_i^0=2b^{1/4}h^{n_i+1/4}k_i
             \exp(\Sc/\ep-\sqrt b(R+c(q)/q)).
\end{equation}
By \eqref{eq:amps}, $4|k_e k_o|=CI/D_\phi^2$. Using $n_e+n_o=0$
and $Y_o=j+\Ol(\sqrt h)$, we substitute \eqref{eq:QLfinal},
\eqref{eq:Ls} and \eqref{eq:Robin} into \eqref{eq:C} to obtain
\[
 |\mathcal C_\ep(0)|=
 \frac{\ep^2\sqrt b\,\e^{-2\sqrt b R}}{E_e(0)S_o(0)}
 \cdot\frac{D_\phi^2\,\e^{2\sqrt b R}\,\e^{-2\Sc/\ep+2\sqrt b\,c(q)/q}}
      {4j\sqrt b\,h^{3/2}CI}
 (1+O(N^{-1})).
\]
The factors $\e^{\pm2\sqrt b R}$ cancel, leaving
\eqref{eq:transmit} since $h^{3/2}=\ep$.

We also obtain a polynomial bound for $\pa_\nu\log|R_i|$.
Differentiate \eqref{eq:grow} at fixed $x$ in the interior.
All coefficient derivatives, including the ones in $K$ and
$Z_0$, are bounded by powers of $\ep^{-1}$ by Lemma~\ref{lem:arc}
and the bounded-interval integral equations for $K_0,Z_0$.
In passing from the pullback to fixed $s$ it suffices to use the
first spatial derivatives and the bounded derivative of $S$.
Variation of constants for the differentiated sources costs at
most a power of $\ep^{-1}$ in the norm of \eqref{eq:growbound},
by the kernel bounds and $x_R=O(h^{-1})$. The operator on the
unknown derivative is the same contraction as before. The moving
upper endpoint adds terms with $v_i',v_i''$ times $x_R'$,
also polynomially bounded after division by $f_+(x_R)$ by
\eqref{eq:grow}. These bounds extend to the cut by continuity
of the initial value solution. Since $|R_i|$ is comparable to
$h^{n_i} f_+(x_R)$ by \eqref{eq:Robin}, the desired bound
follows. With \eqref{eq:QLfinal} and Lemma~\ref{lem:traces}
this proves the logarithmic derivative assertion in
Lemma~\ref{lem:transmit}.

\subsection{The first correction to the action}

On $|a-a_*|\le C_0h$ the error in \eqref{eq:growbound} is
$\Ol(\sqrt h)$. We retain the term linear in $\Delta$ since
its product with this error costs only $\Ol(h)$ by
\eqref{eq:delta}. At $x_R$ the part of $\mathscr K$ containing
$\psi_-(x_R)$ contributes $O(\|\Delta\|_\infty/(1+x_R))$
relative to $f_+(x_R)$, by splitting the integral at $x_R/2$.
For the other part,
$\psi_-(t)v_i^*(t)=k_i(A_1t)^{-1/2}+O(t^{-3/2})$ on $t\ge1$
by cancellation of the opposite corrections in \eqref{eq:pair}.
The error integrated against $\Delta$ is $\Ol(h)$ by
\eqref{eq:delta}, as is the cost of using this leading term on
$0<t<1$. Hence the ratios of $v_i,v_i'$ to
$k_i f_+,k_i\sqrt{A_1x_R} f_+$ respectively at $x_R$ are both
\[
       1-\frac{c_a}{\sqrt{x_R}}
            +\int_0^{x_R}\frac{\Delta(x)}{2\sqrt{A_1x}}\dd x
            +\Ol(h).
\]

Put $B_*=\rh(G(a_*)-\kappa Nt_*)$, $Z_*=-t_*T+B_*J$,
$\mathfrak a(w)=-f_u(H_-(w),w)$. Expanding $\Phi(S)/\ep$
with \eqref{eq:length} and returning to physical space gives
\begin{equation}\label{eq:logact}
 \begin{aligned}
 \frac1{\sqrt h}\log\frac{R_i}{R_i^0}
   &=\frac{\sqrt b}{d}(B_*-t_*T(\ell_0)/j)
        -\frac{c_a}{\sqrt{\eta(\ell_0)}}+\mathscr I_h
        +\Ol(\sqrt h),\\
 \mathscr I_h
   &=\int_0^S
      \frac{a_\ep-a_0-2Mh(\eta')^2D_*(\eta/h)}
                      {2h^2\sqrt{a_0}}\dd s .
 \end{aligned}
\end{equation}
Here we use the $\Ol(h^{5/2})$ length remainder in
\eqref{eq:stronglength} of Section~\ref{sub:matching}.
The $r''$ term in \eqref{eq:grow} costs $O(h)$
in \eqref{eq:logact}. We claim
\begin{equation}\label{eq:regular}
 \mathscr I_h=
 \int_0^{\ell_0}\frac{\mathfrak a'(w_0)Z_*
                     -2M\kappa t_* (\eta')^2/\eta}
                       {2\sqrt{a_0}}\dd s+\Ol(h^{1/4}).
\end{equation}
At zero the singular terms in the numerator on the right cancel
since $w_0'=-ds+O(s^2)$, $A_1/d=2M\kappa$ and
$Z_*=-t_*+O(s(N+|\log s|))$. Thus both integrals up to
$s_0=\sqrt h$ are $\Ol(h^{1/4})$, using \eqref{eq:delta} for
the left one.

On $[s_0,S]$ the proof of \eqref{eq:tracearc} gives
$(w-w_0)/h^2=Z_*+\Ol(\sqrt h)$ also at intermediate endpoints.
By the first equation in \eqref{eq:steady},
\[
 u-U=\frac{c_0}{a_0}(w-w_0)+\frac{\ep^2 u''}{a_0}
      +O((|u-U|^2+|w-w_0|^2+\ep^2)/s).
\]
The linear terms in $a_\ep-a_0$ are therefore
$\mathfrak a'(w_0)(w-w_0)-f_{uu}(U,w_0)\ep^2 u''/a_0$.
After division by $h^2\sqrt{a_0}$ and integration the term
with $u''$ is $\Ol(hs_0^{-3/2})$ by integration by parts.
The other errors, including the change to $Z_*$, are bounded by
\[
      \Ol(h^2s_0^{-5/2}+hs_0^{-1/2}+\sqrt h\,s_0^{-1/2})
\]
since $|u-U|=\Ol(h^2/s+\ep W_b)$ and
$|\mathfrak a'(w_0)|=O(1/s)$. The replacement of $D_*(\eta/h)$
by $\kappa t_*h/\eta$ costs $O(h^2s_0^{-5/2})$ by
\eqref{eq:Ytail}, and moving the upper limit costs $\Ol(\ep)$.
This proves \eqref{eq:regular}.

Since $\mathfrak a'(w_0)J=-a_0'/d$, all of $B_*$ cancels
in \eqref{eq:logact}. For the terms containing $t_*$ use
\[
 \begin{aligned}
 \int_\delta^{\ell_0}(\sqrt{a_0})'T/J\dd s
   &= [\sqrt{a_0}T/J]_\delta^{\ell_0}
                +\int_\delta^{\ell_0}\sqrt{a_0}/J^2\dd s,\\
 \int_\delta^{\ell_0}\frac{(\eta')^2}{\eta\sqrt{a_0}}\dd s
   &=-\frac2{\sqrt{A_1}}[\eta^{-1/2}]_\delta^{\ell_0},
 \end{aligned}
\]
by \eqref{eq:wr} and the definition of $\eta$.
The upper endpoints cancel the two remaining explicit terms
in \eqref{eq:logact}. The lower endpoints give
$-2t_*\sqrt{A_1}/(d\sqrt\delta)+o(1)$ since
$c_a=t_*\sqrt{A_1}/d$. Hence \eqref{eq:Sone} gives
\[
      R_i/R_i^0=\exp(\sqrt h\,S_1+\Ol(h^{3/4})).
\]
Solving \eqref{eq:Ls} for $|\det L_s|$ puts both growing
factors in the denominator of $|\mathcal C_\ep(0)|$ in
\eqref{eq:C}. Thus the correction to its logarithm is
$-2\sqrt h\,S_1+O(h^{2/3})$, since $Y_o=j+\Ol(h)$ at
$\lambda=0$ by \eqref{eq:exactodd} and
$\Ol(h^{3/4})=O(h^{2/3})$.

Finally in the Brusselator $\mathfrak a(v)=2\sqrt{A(m-v)}$.
The integral in \eqref{eq:Sone} equals
\[
  d^2\int_0^{w_0(\delta)}
  \frac{\sqrt{\mathfrak a(v)}}{[2\int_v^m(A-H_-(z))\dd z]^{3/2}}\dd v .
\]
The inner integral is greater than $d(m-v)$. Replacing it
by that lower bound gives an upper integral with integrand a
positive constant times $(m-v)^{-5/4}$. Since
$m-w_0(\delta)=d\delta^2/2+O(\delta^3)$, subtraction of
$2\sqrt{A_1}/\sqrt\delta$ leaves a strictly negative limit
even for the upper integral. Thus $S_1>0$ by $t_*<0$.
The sign persists by continuity after subtraction of
$\sqrt{A_1}s^{-3/2}$ at zero.

\section{A uniform test for the limiting spike}\label{app:verify}

Only Lemma~\ref{lem:core} needs computer assistance. We give the
data and error tests for it here. We enclose the even solution
of \eqref{eq:normalized} on a complex parameter disc. To bound
the spectral tests between nodes we combine sample minima,
norms of second differences and analytic interpolation errors.
We used ball arithmetic
\cite{Arb} at 208 bits, with finite decimals interpreted as rationals.

\subsection{Shooting from infinity}

For $b=2.1+0.13z$, $|z|\le1$, use $D=b/2-2(1-\log 2)$, $Q=bD$.
The tail data $(a_c,c_c)$ in \eqref{eq:normalized} are within
$10^{-33}$ in maximum norm of
\begin{equation}\label{eq:trial}
             10^{-36}\sum_{j=0}^{28}(a_j,c_j)z^j
\end{equation}
with the integers in Table~\ref{tab:trial}.
\begin{table}[htbp]
\centering
\caption{Integer coefficients for the two tail data, in ascending powers.}
\label{tab:trial}
\begin{tabular}{@{}r@{\enspace}r@{\quad}r@{}}
\toprule
$j$ & $a_j$ & $c_j$ \\
\midrule
0 & $2542555387013793887392616285600465123$ & $2806157975941007068979716129398786215$ \\
1 & $111663860524737397816095721326731367$ & $-15212556049197972397481638291994711$ \\
2 & $5868038676386471658413822473128298$ & $1348118235046996769654133914870552$ \\
3 & $245035875287627403900445213792797$ & $-110951788462275522667791843015105$ \\
4 & $10637166089896323388459866883604$ & $-1273047074840703855350843996354$ \\
5 & $469500477020367367726310033786$ & $-8264355858564468746031526214$ \\
6 & $21305895298842346269889639240$ & $-1266050557555395664594605094$ \\
7 & $994822591521306939328280353$ & $-56073801339296088050991688$ \\
8 & $47634852200849779122858482$ & $-1997764941499611924011624$ \\
9 & $2330609711868299684402989$ & $-94214762742619731949491$ \\
10 & $116136882697832763230254$ & $-4634433002861094615714$ \\
11 & $5877488323181249431115$ & $-222711765612473973827$ \\
12 & $301376137895360373583$ & $-11014584015914192474$ \\
13 & $15627304372913902624$ & $-557771996611259142$ \\
14 & $818150891499748857$ & $-28560735761594312$ \\
15 & $43191358367742353$ & $-1478537084738078$ \\
16 & $2296748886520642$ & $-77337473905263$ \\
17 & $122913974425825$ & $-4079578790285$ \\
18 & $6615168564990$ & $-216767081364$ \\
19 & $357819313003$ & $-11592340107$ \\
20 & $19442044916$ & $-623477919$ \\
21 & $1060671002$ & $-33702775$ \\
22 & $58078119$ & $-1830106$ \\
23 & $3190748$ & $-99783$ \\
24 & $175830$ & $-5461$ \\
25 & $9716$ & $-300$ \\
26 & $538$ & $-17$ \\
27 & $30$ & $-1$ \\
28 & $2$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

For $X\ge112$ and $|a_c|,|c_c|<3$, write
\[
 H=DX+c_c+D\int_X^\infty (s-X)F(s)\dd s,\quad
 F=a_c\e^{-X}+\int_X^\infty\sinh(s-X)(QF^3-HF^2)(s)\dd s .
\]
On $\sup\e^X|F|\le4$ the substituted integrand before the kernel
and its Lipschitz constant are bounded by $100(1+X)\e^{-2X}$,
since $|H|\le X+4$. Thus the second map is contractive.
Integration, also with $\cosh$, gives errors at $112$ in the
leading data and their derivatives below $10^5\e^{-224}$ for $F$
and $4\e^{-112}$ for $H$.

We integrate to the left in steps of length $l=1/2$ down to 6,
then $l=1/4$ to zero. For a right endpoint $X_r$ use the Taylor
variable $t=(X_r-X)/l$. The jets start with the data and $-l$
times their derivatives. For the coefficient at $k+2$ use
the coefficient of $t^k$ on the right of \eqref{eq:normalized}
times $l^2/((k+1)(k+2))$. Each coefficient is represented by
a polynomial $p$ in $z$ of degree below 32 and a uniform error $e$.
Use the sum $|p|_1$ of absolute coefficient bounds. In a product
of jets with pairs $(p_i,e_i),(q_j,d_j)$, truncate
$\sum_{i+j=k}p_iq_j$ before degree 32 and use error
\[
 \left|\left[\sum_{i+j=k}p_iq_j\right]_{\ge32}\right|_1+
 \sum_{i+j=k}\big[(|p_i|_1+e_i)d_j+e_i|q_j|_1\big].
\]
Write $U,V$ for the two degree $n$ Taylor polynomials in $t$
with coefficients replaced by $|p|_1+e$. With $T_i$ the sum of
absolute bounds in degrees at least $i$, each step satisfies
\[
 \begin{aligned}
 \delta&=T_{n-1}((1+|D|_1)U+U^2(V+|Q|_1U))<10^{-12},\\
 \tfrac12 l^2(1+2uv+(3|Q|_1+1)u^2)&<0.6,\qquad
 (u,v)=(U(1),V(1))+(10^{-10},10^{-10}).
 \end{aligned}
\]
The jets satisfy \eqref{eq:normalized} through order $n-2$,
so $\delta$ bounds the residual in the second $X$ derivatives.
Integrating twice bounds the errors in value and first derivative by
\[
 \frac{l^2\delta}{2(1-0.6)}\quad\text{and}\quad
 \frac{l\delta}{1-0.6},
\]
respectively. Both are below $2\delta$ since $l\le1/2$.
This closes the estimate inside the box. We add $2\delta$ to
both errors before continuing.

Let $P$ return $(F'(0),H'(0))$. The following are the finite
inequality tests, uniform on the disc.
With $n=28$, $\|P\|_\infty<1$ on the complex polydisc of radius
$r=10^{-8}$ about \eqref{eq:trial}. With $n=50$, the central
residual is below $10^{-35}$. For the two forward differences
with increment $\delta_1=10^{-20}$ use $n=44$ at the displaced points.
For the polynomial matrix $J_p$ of these secants the tests are
\[
 \det J_p(z)=\sum_{j\ge0}d_jz^j,\qquad
 |d_0|-\sum_{j\ge1}|d_j|>0.009,\qquad
 \|J_p^{-1}\|_\infty<20
\]
using the adjugate for the inverse. The enclosure error in
each secant entry is below $10^{-18}$. For $r_0=10^{-33}$ the
Newton map with this inverse moves the centre by less than
$r_0/4$, and on that polydisc its derivative has norm at most
\[
 40\big[10^{-18}+(2\delta_1+16r_0)/r^2\big]<0.01 .
\]
Indeed the two extra terms follow from the Cauchy bounds on
the higher terms of a coordinate secant and the Hessian on
the half-radius disc. Uniform iteration proves the assertion
about \eqref{eq:trial}, analytically in $z$ and with reality
on the real diameter.

To enclose the solution use $n=50$ with tail radius $10^{-32}$.
Enlarge the constant in $z$ of each jet coefficient by the sum in
higher degrees and the error. Evaluate on eight equal subintervals
in $t$ per step, including the $2\delta$ error. The intervals
give $0<F<1/2$, $H>3$, $2FH-3QF^2<3$ for real parameters and
either $F'<0$ or, on the step next to zero, $F(H-QF)>1$.
The latter implies $F''<0$. For each fixed $t$, the same
enlargements enclose the moduli of $F,H$ for complex parameters,
by the triangle and reverse triangle inequalities about the
positive central values. With
\[
  W(X)=c_1\,2|FH|,\qquad
  M_k=\int_0^{112}(1+X/4)^k W(X)\dd X ,
\]
summing upper endpoints times subinterval lengths gives
\begin{equation}\label{eq:inttests}
 (M_1,M_2)<(21,32)\quad(c_1=1.86,\ z\text{ real}),\qquad
 (M_1,M_2)<(32,48)\quad(c_1=2.8,\ |z|\le1).
\end{equation}
These comparisons are componentwise. The integral equations
give the same sign and size bounds farther out, with the
two discarded integrals below $10^{-40}$.

\subsection{Bounds on the exterior products}

We now control the analytic continuation needed for the spectral
interpolation and the error of truncating the infinite interval.
Put $\rho=\sqrt{1+\Lambda}$ and $\Gamma=(D+Q\Lambda)/(1+\Lambda)$.
For \eqref{eq:corelin} define the change of coordinates
$T_\Lambda:(a,b_1,c,d_2)^t\mapsto(p_c,p_c',Z_c,Z_c')^t$ by
\[
  p_c=a+b_1,\qquad p_c'=\rho(b_1-a),\qquad
  Z_c=c+\Gamma p_c,\qquad Z_c'=d_2+\Gamma p_c'.
\]
The constant part has rates $-\rho,\rho,0,0$ with $c'=d_2$.
The perturbation is
\[
 (1/(2\rho),-1/(2\rho),0,\Gamma)^t
       [(2FH+(\Gamma-3Q)F^2)(a+b_1)+F^2c].
\]
Use the Euclidean norm of $(a,b_1,0.1c,0.4d_2)$. In the induced
norm on the second exterior power the perturbation has norm at most $W$.
Indeed the additive action of a rank-one map is contraction
by the row followed by exterior multiplication by the column.
On $\re\Lambda\ge-1/2$, $|\Lambda/(1+\Lambda)|\le1$.
Thus $|\Gamma|\le|D|(1+|b-1|)<1.12$ and
the column norm is at most $\sqrt{1+0.4^2(1.12)^2}$.
The dual row norm divided by $2|FH|$ is at most
$\sqrt{2(1+4\cdot1.12/12)^2+(5/6)^2}$. For real $z$,
$|\Gamma|\le Q$ and $|2FH+(\Gamma-3Q)F^2|\le2FH$,
so the last square root reduces to $\sqrt{2+(5/6)^2}$.

Before applying the boundary maps in \eqref{eq:minors}, form
$\e^{\rho X}(T_\Lambda^{-1}Y_1)\wedge(T_\Lambda^{-1}Y_j)$ for $j=2,3$.
The free terminal data are
$e_1\wedge e_3$ and $e_1\wedge(Xe_3+e_4)$.
The backward free flow over distance $s$ has norm at most
$1+s/4$ by the two shear blocks and the scalar contractions.
The integral equation from infinity follows from the column
asymptotics, since the normalized terminal error decays
exponentially times a polynomial. In the iterated integrals
bound each shear at its larger coordinate. For the affine
data include an extra factor $1+X/4$ at every integration.
At zero the bounds are $0.1\exp(M_1+10^{-40})$ and
$0.4\exp(M_2+10^{-40})$. Omitting the part beyond 112
costs at most the respective bound times $10^{-40}$ by the
exponential series.

On the resulting skew matrix $w$ the odd and even functionals
are $w_{13}+w_{23}$ and $w_{24}-w_{14}$, of norms $10\sqrt2$
and $2.5\sqrt2$. Thus an absolute output error $10^{-17}$
covers both tails. By \eqref{eq:inttests}, $E_o(0)=0$ and
the maximum principle on $|\Lambda|\le1/4$,
\begin{equation}\label{eq:wholebound}
 |E_e|,\ |E_o/\Lambda|,\ |S_o|\le 4\e^{72}\quad (|z|\le1),
 \qquad |E_e|,\ |E_o/\Lambda|\le4\e^{28}\quad (z\text{ real}) .
\end{equation}
The zero used here extends in $z$ by analyticity.

\subsection{Finite transfers at the nodes}

Table~\ref{tab:trial} supplies only the shooting polynomials.
The transfers that generated the spectral arrays used input
balls of radius $10^{-32}$ with centres within $10^{-35}$ of
\eqref{eq:trial} in coefficient sum norm. Thus these balls
contain the proved $10^{-33}$ enclosure about \eqref{eq:trial}.
Starting directly from this latter enclosure we can test the
error against each stored integer times $10^{-12}$. Use the same
spatial recursion with $n=54$ at fixed $b$. Denote the jets
by $f_1,h_1$, their error by $d_3=2\delta$. Put
\[
 A_2=-2f_1h_1+3Qf_1^2,\quad D_2=-f_1^2,\qquad
 \Delta=d_3[2(|f_1|_1+|h_1|_1+d_3)+(3Q+1)(2|f_1|_1+d_3)].
\]
For each initial coordinate vector of $(p_c,p_c',Z_c,Z_c')$
use the same recursion for positions $p_1,z_1$ with sources
\[
  (1+5\zeta+A_2)p_1+D_2z_1,\qquad (D+5Q\zeta)p_1,
       \qquad \zeta=\Lambda/5 .
\]
In the variable $t$, let the superscript $\#$ replace each
coefficient by the sum of its absolute bounds in $\zeta$.
Use coefficient sums in both variables for $|\cdot|_1$.
The checks give $\Delta<10^{-8}$,
$6+|A_2|_1+|D_2|_1+10^{-8}<14$.
Thus on $|\zeta|\le1$ the source error is bounded by
\[
  \delta_2=T_{53}\big((A_2^\#+6+D+5Q)p_1^\#+D_2^\#z_1^\#\big)
                 +\Delta(|p_1|_1+|z_1|_1).
\]
Comparison with $y''=14y+\delta_2$ from zero data gives
error $4\delta_2$ in values and derivatives. Sum these bounds
over columns. Compose the step matrices into blocks of length
two, truncating before $\zeta^{43}$ after each product.
For factors $P_1,P_2$ with errors $e_1,e_2$, the new error is
\[
  e_1(\|P_2\|+e_2)+\|P_1\|e_2+\|[P_1P_2]_{\ge43}\|,
\]
using maximum row sums of coefficient norms. Evaluate each
block $V$ with the resulting error in every entry. With
$B_1=T_\Lambda^{-1}VT_\Lambda$ the update is
$w\mapsto \e^{-2\rho} B_1 w B_1^t$. There are 56
updates. Apply the two output functionals and include the
tail error. Divide only $E_o$ by $\Lambda$ before taking
real parts. For the denominator of $a_o$ at zero we test $S_o(0)$ directly.

\subsection{Lower bounds from the rounded entries}

We use 128 Chebyshev roots in $(b-2.1)/0.1$ and $n$ Chebyshev
roots on each of the following affine images of $[-1,1]$.
The last column gives the Bernstein ellipse parameter.
\[
 \begin{array}{cccc}
 \text{From}&\text{To}&n&\varrho\\ \hline
 -1/4&-1/4+4\ii&456&1.12\\
 -1/4+4\ii&3+4\ii&104&1.65\\
 3&3+4\ii&64&2.5
 \end{array}
\]
For each order $m$ we use $\cos((2j+1)\pi/(2m))$ in increasing
order of $j=0,\ldots,m-1$. Thus the first row is nearest $b=2.2$.
On each segment $-1$ maps to the first endpoint and $1$ to the
second, so the first sample is nearest the second endpoint.
Each row of \texttt{data/article-grid.txt.gz} starts with
$S_o(0)$, followed on each segment in turn by the $n$ values of
$\re(E_o/\Lambda)$ and then the $n$ values of $\re E_e$.
The $128\times1249$ signed integers are obtained by rounding the
original decimal records to the nearest unit of $10^{-12}$.
The enclosure error is below $10^{-11}$ before rounding.
Rounding adds at most $5\cdot10^{-13}$, giving total error
below $\delta_3=1.05\cdot10^{-11}$. In the accompanying
\texttt{checks/} directory, \texttt{article\_transfer.py}
with \texttt{-{}-rows} tests the total error against $\delta_3$
from Table~\ref{tab:trial}. Separately, \texttt{article\_grid.py}
with \texttt{-{}-raw} checks exact integer agreement and the
interpolation inequalities, assuming the enclosure errors.
The index in \texttt{article/README.md} identifies the inputs and
the outputs of each check.

The three ellipses lie in $\re\Lambda>-1/2$. The parameter
ellipse of radius $2.1$ lies in $|z|<1$.
For analytic modulus bound $M$ the interpolation error is
at most $e(M,n,r)=4Mr^{1-n}/(r-1)$ on the real interval.
Indeed the cosine coefficients of positive index $k$ are
bounded by $2Mr^{-k}$ by integration on the Joukowski circle.
Higher modes alias to signed lower modes or zero, so we can
sum the tail twice. The interpolation operator has norm at
most $2n$ by discrete cosine orthogonality. Interpolating
in the parameter first, then approximating each parameter
sample by a spectral interpolant, gives by \eqref{eq:wholebound}
\[
    e(4\e^{72},128,2.1)+256(e(4\e^{28},n,\varrho)+2n\delta_3)
       <10^{-5}.
\]
For $S_o(0)$ the parentheses reduce to $\delta_3$.

It remains to bound the real interpolating polynomials from
below, for which linear interpolation of the same samples
is convenient. In one variable write $P$ for the cosine
polynomial of degree below $n$ taking values $x_j$ at angles
$(j+1/2)\Delta$, $\Delta=\pi/n$, $0\le j<n$.
Let $L$ interpolate linearly between consecutive angles after
even reflection at $0,\pi$. Write
$(D^2x)_j=x_{j-1}-2x_j+x_{j+1}$, with the two endpoint
entries repeated. On each subinterval the $L^2$ norm of the
Dirichlet Green kernel at a point is at most
$\Delta^{3/2}/\sqrt{48}$, by integration of the two linear
pieces. Thus, including the reflected end intervals,
\[
 \|P-LP\|_\infty\le
 \frac{\Delta^{3/2}}{\sqrt{24}}\|P''\|_{L^2(0,\pi)}
 \le\frac{\pi^2}{4\sqrt{24}}\|D^2x\|_2 .
\]
Indeed $D^2$ multiplies cosine mode $k$ by
$-4\sin^2(k\Delta/2)$, of modulus at least
$(2k\Delta/\pi)^2$, and the continuous squared norm of a
cosine polynomial is $\Delta$ times the discrete one.

In two variables write $1-L_1L_2=(1-L_1)+L_1(1-L_2)$.
Evaluation of a cosine interpolant, also for vector data,
has norm at most $\sqrt2$ from the Euclidean sample norm
by orthogonality and Cauchy--Schwarz. Applying this to the
second differences in the first term and using convexity
in the second gives
\[
 \|P-L_1L_2P\|_\infty\le \|D_1^2x\|_2+\|D_2^2x\|_2 ,
\]
where the norms sum squares over the whole array.
Each of the six arrays (two real parts on each of three
segments) satisfies, in the original units,
\[
      \min x>0.0039,\qquad
      \|D_1^2x\|_2<0.0005,\qquad \|D_2^2x\|_2<0.002 .
\]
Subtracting both difference bounds and $10^{-5}$ from the
sample minimum leaves both real parts above $0.001$ throughout
the segments.
For $S_o(0)$ the minimum exceeds $0.029$ and the difference
norm is below $0.0001$, giving $S_o(0)>0.028$. Conjugation
and the minimum principle on the spectral rectangle complete
the proof of Lemma~\ref{lem:core}.

\section*{Use of AI.}
\addcontentsline{toc}{section}{Use of AI.}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing
and checking mathematical arguments, searching the literature, preparing
and revising the manuscript, and preparing and running reproducible
computational materials. The mathematical conclusions are based on the
arguments presented in the paper. The author takes responsibility for the
manuscript.

\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxivurl}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv~\nolinkurl{#1}}}}

\end{document}